\documentclass[11pt]{article}
\usepackage[a4paper,top=25mm,bottom=26mm,left=25mm,right=25mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Near-Half-Rate Classical Split-State Non-Malleable Codes with Entangled and Commuting-Operator Tampering},pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Classical coding with two noncommunicating quantum laboratories},
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1}
\makeatletter
\renewcommand*\l@section{\vskip .16em\relax\@dottedtocline{1}{1.35em}{2.1em}}
\makeatother
\setlist{leftmargin=*,itemsep=.35em,topsep=.45em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\newcommand{\bits}{\{0,1\}}
\newcommand{\cqc}{C_{\mathrm{qc}}}
\newcommand{\msg}{\mathcal{M}}
\newcommand{\same}{\mathsf{SAME}}
\newcommand{\dummy}{\mathsf{dum}}
\newcommand{\Nalg}{\mathcal N}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\hmin}{H_{\min}}
\newcommand{\dpur}{D_{\mathrm p}}
\newcommand{\pad}{a_{\mathrm{pad}}}
\newcommand{\base}{c_{\mathrm{base}}}
\newcommand{\shift}{\mathsf{sh}}
\newcommand{\keymap}{\mathcal K}
\newcommand{\ein}{\varepsilon_{\mathrm{in}}}
\newcommand{\eout}{\varepsilon_{\mathrm{out}}}
\newcommand{\etag}{\varepsilon_{\mathrm{tag}}}
\newcommand{\etail}{\varepsilon_{\mathrm{tail}}}
\newcommand{\ehash}{\varepsilon_{\mathrm{hash}}}
\newcommand{\esched}{\varepsilon_{\mathrm{sched}}}
\newcommand{\ezero}{\varepsilon_0}
\newcommand{\capH}{H_{\mathrm{cap}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\Enc}{Enc}
\DeclareMathOperator{\Dec}{Dec}
\DeclareMathOperator{\Open}{Open}
\DeclareMathOperator{\Inc}{Inc}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Lin}{Lin}
\DeclareMathOperator{\pref}{pr}
\newcommand{\eblock}{\varepsilon_{\mathrm{block}}}
\newcommand{\tablaw}{{\mathsf p}}
\newcommand{\ad}{\mathsf g}
\newcommand{\pow}[1]{\lfloor #1\rfloor_{\!2}}
\newcommand{\ave}{\operatorname{av}}
\newcommand{\be}{{\beta_0}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\Sim}{Sim}
\newcommand{\Rtot}{R_{\mathrm{tot}}}
\newcommand{\Ht}{L_{\mathrm{tr}}}
\newcommand{\Eevent}{\varepsilon_{\mathrm{ev}}}
\newcommand{\Maddr}{{M_{\rm addr}}}
\newcommand{\Mblk}{{M_{\rm blk}}}
\newcommand{\nuexp}{{\nu_{\rm tr}}}

\title{Near-Half-Rate Classical Split-State\\
Non-Malleable Codes with Entangled\\
and Commuting-Operator Tampering}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\begingroup
\let\titlethanks\thanks
\def\correspondencenote#1 Email: \texttt#2\endnote{%
  \titlethanks{#1 \href{mailto:#2}{#2}.}}
\renewcommand{\thanks}[1]{\correspondencenote#1\endnote}
\maketitle
\endgroup

\begin{abstract}
We construct classical split-state non-malleable codes that approach the
optimal rate of one half against two noncommunicating quantum adversaries.
All three constructions run in polynomial time, have perfect correctness
and produce two $n$-bit shares. For each tampering strategy, one simulator
reproduces the decoded output up to small statistical error for every
message. It may copy the message, reject or output an independently chosen
message. In the tensor-product model, a uniform family tolerates arbitrary
entanglement and achieves rate at least $1/2-1/(2\lceil\log_2 n\rceil)$
and error $2^{-\Omega(n/\mathrm{polylog}\,n)}$. At fixed positive
rate loss, a six-address construction gives error $2^{-\Omega(n)}$ for
states of Schmidt number at most $2^{c n}$, where $c>0$ depends only
on the loss. Against general commuting-operator strategies, for each
fixed rational $0<\xi<1/2$ we achieve rate at least $1/2-\xi$ with
error at most $2^{-n^{c(\xi)}}$, where $c(\xi)>0$.

Near rate one half, the original key need not be close to uniform given the
entire tampered key. We decompose the simulation error into terms, each of which
requires only one short function of the tampered key. For spatial strategies
we use clipped conditional information to analyze the key one block at a
time. For commuting strategies we combine a tree of authentication functions
with rectangular factorizations in tracial standard form. A summable bound on
interference between spectral bands makes the estimates uniform over the algebra.
We also identify limitations of a logarithmic operator comparison and of directed
rank certificates for the associated guessing problem.
\end{abstract}

\clearpage
\tableofcontents
\clearpage

\section{Introduction}

Two devices each hold one share of an encoded message. They may agree on
a tampering strategy in advance, but each device sees only its own share
and the two cannot communicate. Split-state non-malleability asks that
the decoded outcome be statistically close to a mixture of a copy of the
message and an independent outcome, possibly rejection. For classical
devices we can fix the shared randomness and reason about two deterministic
functions. Shared entanglement invalidates this step.

To see why, let each device use one bit of its share to choose a local
measurement on $(|00\rangle+|11\rangle)/\sqrt2$. In Pauli notation, take
$Z,X$ on the left and $(3Z+4X)/5,(3Z-4X)/5$ on the right. The resulting
CHSH expression, the sum of the first three correlators minus the fourth, is
$14/5$. For any deterministic pair of response functions it is at most two,
since either the sum or the difference of the two right responses vanishes.
The same bound holds for any mixture of such functions.

A proof that uses a device's answers on several inputs must therefore account for the
incompatibility of its measurements. Can the rate still approach the classical upper
bound of one half? We answer this question affirmatively by giving a unified proof of
three earlier results. The two spatial constructions and the bounds on rank certificates
appeared in~\cite{PWspatial}, and the commuting-operator construction and its tracial
analysis in~\cite{PWcomm}. The proofs differ in how they recover the data needed to
simulate decoding from a short function of the tampered key.

\subsection{The security experiment}\label{sec:model}
All logarithms are to base two unless otherwise indicated. Given
any message $a\in\msg=\bits^\ell$, the randomized encoder produces
two $n$-bit shares. The deterministic decoder takes two such shares
and outputs an element of $\msg\cup\{\bot\}$, where $\bot$ denotes
rejection. We require perfect correctness, i.e., $\Dec(\Enc(a))=a$
for every choice of encoder coins. The rate is $\ell/(2n)$. All
the models below allow a deterministic function to act on the first
share while leaving the second share unchanged.

Call the left laboratory Alice and the right laboratory Bob. In the spatial
model they share a state $\rho$ on $\mathcal H_L\otimes\mathcal H_R$
independent of the encoding. Each laboratory uses its share to select a
local instrument and returns an $n$-bit string. Since both outputs are
classical, the effects of the instruments determine their joint distribution.
We allow arbitrary local dimensions, including infinite-dimensional
Hilbert spaces. In the latter case the shared state is given by a
trace-class density operator on the tensor product.

More generally, a commuting-operator strategy assigns to each input
pair $x,y\in\bits^n$ the conditional distribution
\[
 \tablaw(u,v\mid x,y)=\omega(A^x_u B^y_v),\qquad u,v\in\bits^n.
\]
Here $A^x$ and $B^y$ are positive operator-valued measures (POVMs).
Each POVM consists of positive effects summing to the identity. Every
effect of $A$ commutes with every effect of $B$. The state $\omega$ is
arbitrary and independent of the encoding. We write $\cqc$ for the class
of all such tables. The laboratories may choose their strategy as a
function of the code and the block length, but cannot communicate. Local
instruments in commuting algebras yield tables of this form. Indeed, in
each branch, commutation lets us group each side's operators with their
adjoints before summing over the private indices.

Spatial strategies are a special case, with effects $A^x_u\otimes I$
and $I\otimes B^y_v$ evaluated in the state $\rho$. Every commuting
table is nonsignalling, as one sees by summing either POVM. We make
no claim for arbitrary nonsignalling correlations.

Let $D_a(\tablaw)$ denote the distribution of the decoder's output
after $\tablaw$ acts on $\Enc(a)$. Given a distribution $S$ on
$\msg\cup\{\bot,\same\}$, write $S[a]$ for the distribution obtained
by replacing $\same$ with $a$. We say that the code is non-malleable
against a class $\mathcal P$ of strategies if
\begin{equation}\label{eq:goal}
 \forall \tablaw\in\mathcal P\ \exists S_{\tablaw}\quad
 \max_{a\in\msg}\TV(D_a(\tablaw),S_{\tablaw}[a])\le\epsilon_{\rm code}.
\end{equation}
Here $\TV$ denotes total variation distance, half the sum of the absolute differences
in probabilities. The same simulator must work for every message. It may depend
on the code, the block length and the strategy. We compare only the classical
decoded output of a single use, excluding the laboratories' residual states. We
impose no efficiency requirement on sampling $S_{\tablaw}$.

\subsection{Main results}\label{sec:results}
For spatial strategies we obtain two tradeoffs. The first allows the rate loss
to decrease with the block length. The second gives exponentially small error
at fixed loss under a bound on the initial entanglement.

\begin{theorem}[Uniform rate loss on tensor products]\label{thm:uniform}
Put $L=\lceil\log n\rceil$, $Z_*=\lceil\log(L+1)\rceil$.
One pair of polynomial-time algorithms takes integer parameters $n,A$
with $8\le A\le L$ and encodes $\ell=n-\lfloor n/A\rfloor$ bits.
Correctness holds for every coin tape. There are absolute $C,c_*>0$
and $n_0$ such that for every $n\ge n_0$ and every allowed $A$, with
$G=(A+Z_*)^2$, arbitrary spatial shared states satisfy
\begin{equation}\label{uniform}
 \epsilon_{\rm code}\le 2^{-c_* n/(L G^C)}.
\end{equation}
There is no dimension or entanglement bound.
\end{theorem}

The rate is $\ell/(2n)\ge 1/2-1/(2A)$. Taking $A=L$ gives a rate
approaching one half and an error exponent of $\Omega(n/L^{1+2C})$. For
a fixed $0<\xi<1/2$, choose an integer $A\ge\max(8,1/(2\xi))$ independent
of the block length. This gives rate at least $1/2-\xi$ with exponent
$\Omega_A(n/[L(1+Z_*)^{2C}])$. In both cases the exponent eventually
exceeds $n^\theta$ for every fixed $\theta<1$.

\begin{theorem}[Linear exponent with bounded Schmidt number]\label{thm:bounded}
Fix $\xi,A$ as above. A polynomial-time code with the same lengths
and perfect correctness for every coin tape has, for all sufficiently
large integers $n$, error at most $2^{-e_A n}$ whenever the initial
state has Schmidt number at most $2^{c_A n}$. Here $c_A,e_A>0$ and
the threshold depend only on $A$.
\end{theorem}

A state has Schmidt number at most $r$ if it lies in the trace-norm closure
of the convex hull of pure states of Schmidt rank at most $r$. Thus the second
theorem allows $\lfloor c_A n\rfloor$ shared Bell pairs. Both theorems allow
unlimited local workspace and shared classical randomness. The coins may
select among admissible strategies. If a classical flag is correlated with the
shared state, we either include all accessible copies of the flag in that state
or require the bound to hold in each selected branch.

For general commuting-operator strategies we fix the rate loss in advance. The
running time is polynomial for each fixed choice of the loss.

\begin{theorem}[General commuting operators]\label{thm:main}
Fix a rational $0<\xi<1/2$. There are a constant $c=c(\xi)>0$
and uniform polynomial-time algorithms $\Enc,\Dec$ with the following
properties for every sufficiently large $n$. The randomized encoder
maps $\ell=\lceil(1-2\xi)n\rceil$ bits to two $n$-bit strings.
The deterministic decoder recovers the message for every choice of
encoder coins. The rate is $\ell/(2n)\ge 1/2-\xi$.
For every $\tablaw\in\cqc$ there is a single distribution $S_{\tablaw}$ as in \eqref{eq:goal}
such that
\[
 \max_{a\in\msg}
 \TV\bigl(\mathcal L(\Dec(\tablaw(\Enc(a)))),S_{\tablaw}[a]\bigr)
 \le 2^{-n^c}.
\]
Here $\tablaw$ samples the two replacement strings on the encoded input.
The guarantee concerns the decoded classical output of one use.
\end{theorem}

The proof yields $c=1/(2\nu)$ for the integer $\nu$ defined in
Section~\ref{sec:parameters}. Since the constants in Theorem~\ref{thm:main}
depend on $\xi$, substituting $\xi=1/\log n$ does not yield
Theorem~\ref{thm:uniform}. Conversely, the spatial proof relies on
approximation by finite-dimensional tensor-product strategies. A general
commuting table need not admit such an approximation.

\paragraph{Why one half is the benchmark.}
The capacity converse of Cheraghchi and Guruswami~\cite{CG} uses only tampering with
a prescribed half of the codeword. For perfectly correct codes, the following counting
argument suffices. Suppose $\ell=n+g$ with $g>0$. Set $\theta=2^{-g}$ and let $X$
be the first share of the encoding of a uniform message. For each $a\in\msg$ let
$E_a$ consist of the first shares that can be completed to a pair decoding to $a$.
Each first share admits at most $2^n$ distinct decoded messages. Averaging under the
actual and uniform laws of the first share, respectively, gives
\[
 2^{-\ell}\sum_a\Pr[X\in E_a]\le\theta,\qquad
 2^{-\ell}\sum_a |E_a|/2^n\le\theta .
\]
If $2\theta<1$, averaging gives a message $a_0$ for which $\Pr[X\in E_{a_0}]+|E_{a_0}|/2^n$
is at most $2\theta$. Fix $x_*\notin E_{a_0}$. The first device replaces its
share by $x_*$ whenever that share lies in $E_{a_0}$. Otherwise it leaves
the share unchanged. The second device always acts as the identity. By
perfect correctness, on input $a_0$ the decoder can never return $a_0$ after
this change. Hence the simulator assigns mass at most $\epsilon_{\rm code}$
to the copy symbol. For a uniform input message, however, the decoder
returns the input with probability at least $1-2\theta$, whereas the
simulator does so with probability at most $\epsilon_{\rm code}+2^{-\ell}$.
Averaging \eqref{eq:goal} over the message gives
\[
  1-2\theta\le 2\epsilon_{\rm code}+2^{-\ell}.
\]
Thus a fixed rate above one half precludes vanishing error
in all three models. In the commuting model, taking the
supremum of the rates attained at fixed positive losses in
Theorem~\ref{thm:main} already gives capacity one half.

\subsection{Related work and scope}\label{sec:context}
Dziembowski, Pietrzak and Wichs introduced non-malleable codes~\cite{DPW}.
Classical split-state strategies with fixed coins are pairs of deterministic
functions, equivalently scalar POVMs with one unit effect per input. After
the additive construction of Aggarwal, Dodis and Lovett~\cite{ADL}, Aggarwal
and Obremski~\cite{AO} achieved constant rate with negligible error. Aggarwal
et al.~\cite{AKOOS} approached $1/3$ with unequal shares and right augmentation,
which includes the right share in the simulation. Li~\cite{Li} achieved constant
rate with exponential error decay. In the two-out-of-two scheme of Wang and
Tan~\cite{WT}, a prescribed $k$-bit secret needs $k+O(\log^6 k)$ bits per share.
Dividing $k$ by the longest share length gives limiting rate one.
Dividing by total length gives one half.

Chattopadhyay and Li~\cite[Section~5]{CLcomm} study bounded classical
communication. Blackthorn~\cite[Theorem~17.1]{Blackthorn} allows bounded
deterministic exchanges followed by two local functions, simulating the
transcript and an unchanged-shares flag. At zero communication the exponent
is $\Omega(n/L^5)$ for a gap of $\lfloor n/L\rfloor$ bits and linear at fixed
fractional loss. Section~17.5 allows reports on the original shares, fixed or
adaptive to earlier reports. Our two-qubit example already lies outside the
convex hull of zero-communication classical strategies. Applying the separate
results on queries of bounded probabilistic rank requires such a bound on decoded
events for arbitrary commuting POVMs.

For spatial strategies Aggarwal, Boddu and Jain~\cite{ABJ} encode sublinear
messages efficiently. Batra, Boddu and Jain~\cite{BBJ} give a rate-one-half
randomness encoder and approach $1/5$ for a uniform classical message. Such
an average guarantee need not imply \eqref{eq:goal}. Their alternating
extraction argument and that of Boddu, Jain and Kapshikar~\cite{BJK} motivate
Sections~\ref{sec:pass} and~\ref{sec:inner}.

Boddu~\cite[Theorem~12 and Corollaries~23--24]{Boddu} approaches $1/5$ with
unequal shares and $1/8$ after balancing. We adapt his uniform-ciphertext
experiment, smoothing and continuation measurement~\cite[Lemma~11 and
Section~4, Lemmas~13--14]{Boddu} and his mean-one comparison~\cite[Section~5,
Lemmas~15--16 and Theorem~17]{Boddu}. For nonce fibers Lemma~\ref{lem:incidence}
takes the role of his permutation estimate~\cite[Lemma~18]{Boddu}. We prove
the required normalization even for an unbounded inverse on the support and
split the signed discrepancy by returned base ciphertext.

Section~\ref{sec:reduction} proves Lin's density result for finite
alphabets~\cite[Definition~3.1 and Theorem~3.2]{Lin}. The approximants can
have diffuse summands. Purification against the full opposite algebra, smoothing
in normalized corners and control of interference give uniform estimates.

\paragraph{Related models.}
Quantum detection and coding~\cite{BergB,BGJR} protect a quantum
output and its reference. Continuous tampering observes a sequence
through rejection~\cite{PWcontinuous}, with reference correlations
across calls for quantum messages~\cite{PWcontinuousQ}. Bounded-depth
coding~\cite{PWdepth} limits circuit depth. Here local computation is
unrestricted and \eqref{eq:goal} concerns one classical output.

\paragraph{Relation to the companion paper.}
For two equal classical shares and arbitrary commuting strategies,
our quantum companion~\cite[Theorem~A]{PWquantum} states perfect
correctness and error $2^{-\Omega_\xi(n)}$ with one simulator for all
messages at each fixed $0<\xi<1/2$. This would remove the resource
restriction in Theorem~\ref{thm:bounded} and improve the exponent in
Theorem~\ref{thm:main}. It gives no uniform control as $\xi$ shrinks,
as required by \eqref{uniform}. Both arguments use a nonce, a signed
comparison and one report per recovery test~\cite[Proposition~23,
(16.3) and Sections~17--19]{PWquantum}. Here we use six addresses
and compare the initial state to a separable state before filtering.
The companion's Theorem~17 bounds unconditional guessing by $q^{-1}$
over a field of order $q$ for arbitrary commuting resources, using
ordered products of up to six queries with $4096$ field coordinates
each. None of our proofs invokes that result or Theorem~A.

\subsection{Why one short report suffices}\label{sec:whyreport}

A support bound explains why we reveal only a function of the tampered key.
Let $X,Y$ be independent uniform strings and let $\pi$ be a fixed-point-free
permutation on $n$-bit strings. Apply this permutation to $X$ alone. For fixed
$y$ the pair $\keymap(X,y),\keymap(\pi(X),y)$ has support of size at most
$2^n$. If the first $k$-bit key were $\eta$-close to uniform given the second
key and $Y$, equality of the two marginal laws and the triangle inequality
would put the pair within $2\eta$ of two independent uniform keys given
$Y$. For each $y$ the latter distribution assigns mass at most $2^{n-2k}$
to the actual support. Hence $1-2^{n-2k}\le 2\eta$. Near rate one half,
this rules out vanishing error for such a comparison.

How can a short report suffice when the decoder uses the whole key?
Two successive projections already show what a report must recover.
Even without commutation,
\[
 e=(I-P_1)e+(I-P_2)P_1e+P_2P_1e.
\]
The square root of the event effect acts on this sum. Squaring the
terms separately would miss interference. We bound the removed norms
by authentication and add them by the triangle inequality. Each term
can use a different short function of the changed key. For a hidden
label $j$, a removed component needs only $(I-P_j)e$, whereas keeping
the label for decoding requires coherent recovery of $|j\rangle P_je$.

Spatial reports can include one block, all masks, the shift and block
hashes. In the commuting case we report the seeds and masks of a schedule
chosen for each spectral piece. The number of schedules multiplies the
cost of comparing measured tests. Recovery costs are summed once across
the partition before we restore coherence, uniformly in the number of bands.

\paragraph{Proof dependencies.}
Lemma~\ref{lem:incidence} supplies the two comparisons in
Section~\ref{sec:sim}. Lemmas~\ref{lem:hash} and~\ref{lem:transfer}
feed both report propositions. Spatially, Lemmas~\ref{lem:step}
and~\ref{lem:chain} and the expansion input in Section~\ref{sec:group}
give Lemma~\ref{lem:list} for both block comparisons. Only the bounded
case of Proposition~\ref{prop:report} uses Lemma~\ref{lem:reindex}.
Proposition~\ref{prop:lin} supplies the tracial realizations and the
final limit. Lemma~\ref{lem:tree} supplies the scheduled equations.
Propositions~\ref{prop:report} and~\ref{prop:short} give the reports
used in Sections~\ref{sec:sim}--\ref{sec:schedules}. Proposition~\ref{prop:event}
and the signed comparison give \eqref{eq:total}. Part~\ref{part:limits}
is not needed for the theorems and concerns only the specified proof methods.

\part{A common code and its information estimates}\label{part:common}
\section{The two shares and the message fibers}\label{sec:code}

The three codes differ in their choice of parameters, authentication rows and key
map. The parameters specify the lengths $d,m,b$ and the list size $D$. A fixed
list of maps $h_i$ expands a base key into $D$ rows of $m$ bits each. The key
map $\keymap$ takes an $n$-bit string $X$ and a $d$-bit seed $Y$. We use the term
seed to describe the role of an input. Whenever we need independence, we derive
it from the sampling rule or prove a separate estimate.

\subsection{Field conventions and lengths}\label{sec:overview}

We add binary strings by XOR. When the extension degree over the binary
field is a power of two, we use a quadratic tower. Start with $\F_2$ and
$\theta=1$. At each step adjoin a root $z$ of $z^2+z=\theta$ and replace
$\theta$ by $\theta z$. The absolute trace of $\theta$ remains one. Indeed,
$\Tr(w^2+w)=0$ implies irreducibility at each step, and the conjugates
$z,z+1$ give $z$ relative trace one. We use the ordered polynomial
bases along the tower. In degree $a$ the absolute trace is given by the
nonzero polynomial $\sum_{i=0}^{a-1}X^{2^i}$ of degree less than $2^a$.
Thus the trace is nonzero, and the trace pairing is nondegenerate since
multiplication by a nonzero element is bijective.

For all other degrees used below, the field order is polynomial in
$n$. We enumerate monic polynomials in coefficient order and take
the first that passes the irreducibility test by trial division.
To see existence, consider the roots of $X^{2^a}-X$ in a splitting
field. For $a\ge2$ the union of the proper subfields has size at
most $\sum_{i=1}^{\lfloor a/2\rfloor}2^i<2^a$, so some element has
full degree. We write $P_w$ for the polynomial whose coefficients
are the consecutive field words of a fixed-length string $w$,
starting with the constant coefficient and padding the final word
with zeros. We specify the field at each use.

Let $\pref_j$ denote projection onto the first $j$ bits in the
specified order. For a seed $z=(a,u)$ consisting of two $m/2$-bit
field elements and for $b\le m/2$, define
\begin{equation}\label{eq:E}
 E(v,z)=\pref_b\bigl(uP_v(a)\bigr).
\end{equation}
For two distinct strings of the same length at most $2n$, the collision
probability under a uniform seed is at most $2^{-b}+2n\,2^{-m/2}$.
Indeed, unless the evaluation point is a root of the nonzero
difference polynomial, the uniform multiplier makes the difference
uniform. We fix the list of row maps before sampling the key or
the message. Any padding used to evaluate a row is internal to that
computation and occupies no space in either share.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Length in bits & Definition\\
\midrule
Base key $w$ & $\ell+5m$ & \eqref{eq:base}\\
Shift and masks & $2m+Db$ & \eqref{eq:tags}\\
Derived key $K$ & $k=\ell+7m+Db$ & \eqref{eq:derived}\\
Base ciphertext $x$ & $\ell+2m$ & \eqref{eq:base}\\
Full ciphertext $C$ & $\ell_C=\ell+2m+Db$ & \eqref{eq:tags}\\
\bottomrule
\end{tabular}
\end{center}

Thus $k,\ell,\ell_C$ denote the key, message and
ciphertext lengths in bits. In each construction we ensure
that $k\le n$, $d+\ell_C\le n$ and $\log(n+D)=o(m)$.
Throughout we take $r=m/128$ in the spectral tests and
$\gamma=2^{-14}$ in the seed density bounds.

The authentication equations serve two purposes. For a tampered input, a single
equation will suffice to test a replacement. For an honest input, we need mixing for
every nonempty combination of equations, even when rows of the tree repeat. A shift
specified by four field elements lets us meet both requirements.

\subsection{Encryption and the posterior distribution of the key}\label{sec:posterior}

The base key $w=(\pad,u,v,j,h,\base)$ consists of an $\ell$-bit
pad and five elements of $\F_{2^m}$. To encrypt a message $a$,
draw a uniform $m$-bit nonce $r_0$ and compute
\begin{equation}\label{eq:base}
\begin{aligned}
 \mathsf{Pad}(r_0)&=\pref_\ell\bigl((ur_0v^i)_{0\le i<\lceil\ell/m\rceil}\bigr),\\
 W&=a+\pad+\mathsf{Pad}(r_0),\\
 \mathsf{tag}&=\base+hP_{(r_0,W)}(j),\qquad
 x=(r_0,W,\mathsf{tag}).
\end{aligned}
\end{equation}
The constant coefficient of $P_{(r_0,W)}$ is $r_0$. To obtain the
full encryption key $J$, append to $w$ a shift $\shift=(A_0,B_0,A_1,B_1)$
of four elements of $\F_{2^{m/2}}$ and masks $c_i\in\bits^b$
for $0\le i<D$. After applying the padding specified by the
construction, split each unshifted row $h_i(w)=(l_i,\tilde l_i)$
into two field elements of equal length. Define
\begin{equation}\label{eq:tags}
\begin{aligned}
 z_i&=(l_i+A_0B_0^i,\ \tilde l_i+A_1 B_1^i),\\
 t_i&=c_i+E(x,z_i),\qquad C=(x,(t_i)_{0\le i<D}).
\end{aligned}
\end{equation}
We take every zeroth power to be one. The key and ciphertext
lengths are $k=\ell+7m+Db$ and $\ell_C=\ell+2m+Db$,
respectively. Write $N_C=2^{\ell_C}$ and $D_C=N_C/2^m$. The
decryption algorithm $\Open(J,C)$ outputs $\bot$ if any tag
equation fails and $W+\pad+\mathsf{Pad}(r_0)$ otherwise. We
call $(J,C)$ valid if all tag equations hold. Here and in Section~\ref{sec:nonce} $J$ is a
generic key. From Section~\ref{sec:interface} onward we distinguish
the honest key $K$ from the returned key $J$.

For each message $a$, a uniform key and an independent uniform nonce yield a uniform
ciphertext. To see this, fix $C$. Its first component specifies $r_0$, and each
choice of $u,v,j,h,\shift$ uniquely determines $\pad,\base,(c_i)_i$ in that order.
Thus every ciphertext has the same number of preimages, and the free coordinates
remain independent and uniform conditional on the ciphertext. Under this posterior,
any other fixed ciphertext is valid with probability at most
\begin{equation}\label{eq:posterior}
 \beta=(2n+1)2^{-m}.
\end{equation}
If $r_0,W$ are unchanged, a different base tag fails the base equation,
and a change confined to the additional tags fails at least one of their
equations. Otherwise the difference polynomial in the base equation is nonzero
and has at most $2n$ roots. Away from those roots, the uniform multiplier
$h$ makes the tag difference uniform. The same bound \eqref{eq:posterior}
holds if the other ciphertext is chosen using $C$ and auxiliary data
conditionally independent of the key given $C$.

\subsection{A second moment over the nonce}\label{sec:nonce}

Fix a message $a$. Let $(\Inc f)(J)$ be the average of $f(C)$ over the nonce
in \eqref{eq:base}--\eqref{eq:tags} with the key $J$ held fixed. Unless
otherwise specified, we take expectations in this subsection with respect to
the uniform distributions on the indicated alphabets.

\begin{lemma}[Message incidence]\label{lem:incidence}
For all sufficiently large $n$, every prescribed $a$ and every
Hilbert-space-valued $f$,
\begin{equation}\label{eq:incidence}
 \E_J\norm{(\Inc f)(J)-\E_C f(C)}^2
 \le\lambda^2\E_C\norm{f(C)}^2,\qquad \lambda^2=2^{-m/3}.
\end{equation}
\end{lemma}

\begin{proof}
The Fourier expansion in the tag vector is
\[
 f(x,t)=\sum_{\omega} f_\omega(x)\chi_\omega(t),
 \qquad f_\omega(x)=\E_t f(x,t)\chi_\omega(t).
\]
By Parseval, $\sum_\omega\E_x\norm{f_\omega(x)}^2
=\E_C\norm{f(C)}^2$. Averaging over the masks $c_i$
eliminates cross terms between distinct frequencies. To evaluate the second moment for a single frequency,
we draw two independent nonces and use the \emph{same} key for both.

Fix $\omega\ne0$. By nondegeneracy of the trace pairing, each character
of a truncated word lifts to a field character. The resulting coefficients
$d_i\in\F_{2^{m/2}}$ are not all zero. Distinct nonces give distinct base
ciphertexts $x,y$. Once we condition on the base key and the nonces, both
ciphertexts are fixed and the shift is still uniform. Averaging the character
product over $A_1$ leaves a contribution only if
\[
 \sum_i d_i B_1^i (P_x+P_y)(l_i+A_0B_0^i)=0.
\]
Fix $i$ with $d_i\ne0$. Unless $B_0=0$ or the evaluation point is a root of
the difference polynomial, the coefficient of $B_1^i$ is nonzero, even if
other rows coincide with this one. The probability of these exceptions is at
most $(1+2n)2^{-m/2}$ over $A_0,B_0$. The root bound in $B_1$ contributes at
most $D2^{-m/2}$ more. All remaining phases have modulus one. Since each base
ciphertext is marginally uniform even conditional on the nonces being distinct,
Cauchy--Schwarz bounds the off-diagonal contribution by
\[
 (1+2n+D)2^{-m/2}\,\E_x\norm{f_\omega(x)}^2 .
\]
Equal nonces contribute $2^{-m}$ times the same mean square.

For $\omega=0$ we first expand in characters of the base tag. Averaging
over $\base$ makes distinct modes orthogonal. At any nonzero frequency,
averaging over $h,j$ as in \eqref{eq:posterior} bounds the off-diagonal
factor by $2n\,2^{-m}$. The diagonal factor is again $2^{-m}$. At zero
tag frequency we expand in characters of $W$ and use orthogonality
in $\pad$. Extend each nonzero word frequency by zeros in the padded
positions. Its phase on $\mathsf{Pad}(r_0)$ is
\[
 (-1)^{\Tr(r_0u\sum_i e_i v^i)}
\]
where the coefficients $e_i$ are not all zero by nondegeneracy
of the trace pairing. For all but at most $2n$ values of $v$, the
frequency in $r_0$ is uniform as $u$ varies. Writing $b(r_0)$ for
the coefficient at this mode, we obtain by Parseval
\[
 \E_{a_0}\norm{\E_{r_0} b(r_0)(-1)^{\Tr(r_0a_0)}}^2
 =2^{-m}\E_{r_0}\norm{b(r_0)}^2 .
\]
By Jensen's inequality the exceptional values of $v$ contribute at most $2n\,2^{-m}$
times the same mean square. The zero word frequency contributes exactly the mean that
we subtract. Thus each nonconstant mode has factor at most $2^{-m/3}$ for sufficiently
large $n$. Summing over the orthogonal modes proves the lemma.
\end{proof}

\paragraph{Operator moment.}
The first use is normalization. The second, the bilinear estimate
\eqref{eq:bilinear}, will also use the pointwise bound \eqref{fiber}.
Let $(Q_C)_C$
be a POVM with $Q_C\le K_0 I/N_C$ and set
\[
 H_J=D_C\sum_{C:\Open(J,C)=a}Q_C .
\]
Each fiber consists of the $2^m$ distinct ciphertexts obtained by varying the nonce.
Since $C$ is uniform, $\E_J H_J=I$, and the lemma gives
\begin{equation}\label{eq:moment}
 \E_J(H_J-I)^2\le\lambda^2 K_0 I .
\end{equation}
Indeed, substitute $f(C)=N_C Q_C e$ into \eqref{eq:incidence}
for an arbitrary unit vector $e$. Then $(\Inc f)(J)=H_J e$ and
$N_C\sum_C Q_C^2\le K_0 I$. Testing on vectors preserves the order of the
operators and avoids a factor of the ambient dimension.

\subsection{Encoding and decoding}\label{sec:algorithm}
All three key maps have the form
\begin{equation}\label{eq:derived}
 S=S(X,Y)\in\bits^s,\qquad K=\keymap(X,Y)=\Lin(X,S)\in\bits^k.
\end{equation}
Write $\Ext_j$ for extraction of $j$ bits. The components depend on
the loss regime and the allowed initial state.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Theorem & Regime & Lengths & Rows & Key and final map\\
\midrule
\ref{thm:uniform} & Spatial, $8\le A\le L$ & \S\ref{sec:outer} & Lemma~\ref{lem:list}
 & \eqref{treekey}, \S\ref{sec:poly}\\
\ref{thm:bounded} & Schmidt number $\le2^{c_A n}$, fixed $A$ & \S\ref{sec:outer} & Lemma~\ref{lem:list}
 & \eqref{sixkey}, \S\ref{sec:poly}\\
\ref{thm:main} & Commuting, fixed rational $\xi$ & \S\ref{sec:parameters} & Lemma~\ref{lem:tree}
 & \eqref{eq:key}, \S\ref{sec:seeded}\\
\bottomrule
\end{tabular}
\end{center}

\begin{description}[style=nextline]
\item[Encoding $a\in\msg$.]
Sample $X\in\bits^n$, $Y\in\bits^d$ and $r_0\in\bits^m$ independently and
uniformly. Compute $\keymap(X,Y)$ as in \eqref{eq:derived} and parse it as
$w,\shift,(c_i)_i$ in that order. With inputs $a,r_0$, evaluate \eqref{eq:base}
and then \eqref{eq:tags}. Output the two shares
\[
 X,\qquad (Y,C,0^{n-d-\ell_C}).
\]
\item[Decoding.]
Parse the first share as $X$ and read $Y,C$ from the second share, ignoring
the trailing padding. Output $\Open(\keymap(X,Y),C)$.
\end{description}
The encoder and decoder use the same field representations and row maps.
On an honest encoding all tag equations hold, and adding back $\pad$ and
$\mathsf{Pad}(r_0)$ recovers $a$, including when some field elements are zero.
The encoder uses exactly $n+d+m$ independent fair bits.

Before allocating space, the algorithms check the length, field size,
divisibility and space constraints by integer comparisons. If the parameters
are infeasible at a small block length, the encoder places the message in
the left share and fills all remaining positions in both shares with zeros.
The decoder reads the left prefix. This convention uses no randomness and
ensures perfect correctness at every length. The error bounds apply for
all sufficiently large lengths. The spectral tests, reports, communication
protocols and simulator are used only in the analysis.

\subsection{Key privacy given a short report}\label{sec:interface}
Consider first an experiment with independent uniform inputs $X,Y$ and no
ciphertext. The local instruments output $X',Y'$ of the respective input
lengths, leaving a register $E_0$ on the right. Define
\[
 F=\ind_{\{(X,Y)=(X',Y')\}},\qquad K=\keymap(X,Y),\quad
 J=\keymap(X',Y').
\]
Fix a function $f$ with range of size at most $2^Q$. The report is
$R_f=f(J)$ when $F=0$ and a fixed symbol when $F=1$. Thus $Q$ is
the bit budget for a report on changed inputs. Write $B=(Y,Y',E_0)$.
The key proof has three outputs. Only the first uses trace distance
$\Delta$, half the trace norm. With $U_k$ uniform on $k$-bit words,
the first two are fixed-report privacy and a pointwise fiber bound,
\begin{align}
 \Delta\bigl(\rho_{KFR_f B},U_k\otimes\rho_{FR_f B}\bigr)
 &\le\ein \qquad\text{for every fixed } f,\label{report}\\
 \Pr_X[\keymap(X,y)=k']&\le2^{s-k}
                 \qquad\text{for every fixed } y,k'.\label{fiber}
\end{align}
The choice of function may depend on the strategy, code, message and event
under consideration. We fix its values on the entire key space before running
the experiment. The estimate applies to each report separately and gives
no joint guarantee for several reports. The third output is a deterministic
protocol of worst-case cost $q_*$ that determines both local equality
flags and, if either input changes, computes and transmits $S'=S(X',Y')$.
Each leaf of the protocol is a rectangle. At a leaf with changed inputs,
$J=\Lin(X',S')$ is therefore a known function of $X'$.

Section~\ref{sec:sim} first averages Bob's operation over a uniform ciphertext,
then recovers the joint law by a continuation measurement. For a prescribed
message, \eqref{eq:moment} controls the effect of weighting by fiber incidence.

\section{From commuting tables to finite tracial algebras}\label{sec:reduction}

Fix the input and output alphabets. We compare finite tables in the metric
\[
 d_{\mathrm{tab}}(\tablaw,\tablaw')=\max_{x,y}
 \TV\bigl(\tablaw(\cdot,\cdot\mid x,y),\tablaw'(\cdot,\cdot\mid x,y)\bigr).
\]
If there are $N_{\rm in}$ input pairs, the sum of the absolute
entrywise differences lies between $2d_{\mathrm{tab}}$ and
$2N_{\rm in}d_{\mathrm{tab}}$. Hence this metric induces the topology
used in Lin's density theorem. We state the result with Bob acting
by left multiplication on the tracial space.

\begin{proposition}[Tracial density, Lin~{\cite[Definition~3.1 and Theorem~3.2]{Lin}}]\label{prop:lin}
Every $\tablaw\in\cqc$ is a limit in $d_{\mathrm{tab}}$ of tables
\begin{equation}\label{eq:trtable}
 \tablaw_*(u,v\mid x,y)=\tau(T^* b^y_v T a^x_u).
\end{equation}
Here $(\Nalg,\tau)$ is a von Neumann algebra with a faithful
normal tracial state, $T\in\Nalg$ is positive and bounded with
$\tau(T^*T)=1$, and $a^x,b^y$ are POVMs in $\Nalg$.
\end{proposition}

Only the trace is finite. The algebra may contain a nonatomic commutative
summand. We exchange the roles in~\cite[Definition~3.1]{Lin} so that Bob acts
on the left and $T$ is Lin's multiplier $\sigma$. Since
$\ip{T}{bT}_{L^2(\tau)}=\tau(bTT^*)$, cutting off the density truncates the
square of the multiplier. Its norm may grow along the sequence. We adapt the
modular reduction of Haagerup, Junge and Xu~\cite{HJX}, using separate
translation coordinates before compressing to a cyclic subspace.

\subsection{Two commuting crossed products}\label{sec:clocks}
\noindent\emph{Proof of Proposition~\ref{prop:lin}, first step.}

To pass from strong operator convergence on bounded sets to convergence
of the table entries, we first put the strategy in a representation in
which its state is normal. The given state may be singular. Restrict
it to the unital $C^*$-algebra generated by the finitely many effects
and take the cyclic GNS representation $(\mathcal H,\psi)$. This
preserves the table and gives a normal vector state on the generated
von Neumann algebra. The cyclic space is separable. By the bicommutant
theorem the von Neumann algebras $\mathcal A,\mathcal B$ generated by
the two families of effects commute. Choose a faithful normal state
on each algebra, for example by restricting a trace-class density
with trivial kernel on $\mathcal H$. We require neither faithfulness
nor modular invariance of the strategy state.

Give $\Gamma=\mathbb Z[1/2]$ the discrete topology.
On $\ell^2(\Gamma\times\Gamma,\mathcal H)$
the two multipliers act at
coordinate $(s,t)$ by
\[
 \pi_A(a)(s,t)=\sigma^A_{-s}(a),\qquad
 \pi_B(b)(s,t)=\sigma^B_{-t}(b),
\]
where the modular groups are those of the two chosen states. Adjoin
the translations $(\lambda(g)f)(s)=f(s-g)$ on the first coordinate
for Alice and the corresponding translations on the second coordinate
for Bob. This realizes the two regular modular crossed products with
multiplicity. The multipliers commute pointwise, the translations
commute with each other, and each translation fixes the other side's
multiplier. The last property would generally fail with a single
translation coordinate. The vector supported at $(0,0)$ with value $\psi$
reproduces the original table on the embedded effects.

\paragraph{The modular action.}
Consider one of the two crossed products and suppress the embedding. Denote
the chosen faithful normal state by $\phi$ and let $\widehat\phi$ be the
composition of $\phi$ with the zeroth Fourier coefficient map. Compression at
coordinate zero realizes this map as a normal bimodular expectation onto the
original algebra. It is faithful since all diagonal compressions are modular
translates of the zeroth one and a positive operator with vanishing diagonal
compressions is zero. We claim that the modular group of $\widehat\phi$
restricts to $\sigma^\phi$ on the original algebra and fixes the translations.
This action extends normally, as the modular unitaries in the faithful
GNS representation of $\phi$ act in each regular coordinate. For analytic
monomials $a\lambda(g)$ and $b\lambda(h)$ both sides of the KMS identity vanish
unless $h=-g$. In the remaining case the identity reads
\[
 \phi(a\sigma_g^\phi(b))
 =\phi(\sigma_g^\phi(b)\sigma_{-i}^\phi(a))
 =\phi(b\sigma_{-g}^\phi(\sigma_{-i}^\phi(a))).
\]
Applying analytic smearing to the weakly dense Fourier algebra
and invoking KMS uniqueness proves the claim.

\paragraph{A finite fixed-point algebra.}
Let $\delta=2^{-j}$ and $u=\lambda(\delta)$. By Borel functional
calculus choose $b=\arg(u)$ with values in $[0,2\pi)$. Both
$u$ and $b$ belong to the centralizer of $\widehat\phi$.
Since $\sigma_\delta^{\widehat\phi}=\Ad(u)$ on the original
algebra and on the translations, the group
\[
 \alpha_t=\Ad(e^{-itb/\delta})\sigma_t^{\widehat\phi}
\]
has period $\delta$. Averaging over one period gives a normal unital positive
conditional expectation $E_j$ onto the fixed-point algebra $\Nalg_j$.
Set $c_j=e^{-b/\delta}$, which has a bounded inverse for each $j$. For
$x\in\Nalg_j$ the identity $\sigma_t^{\widehat\phi}(x)=c_j^{-it}x c_j^{it}$
gives an entire extension in $t$. Applying the KMS identity at
$-i$ to $c_j x$ yields, for $x,y\in\Nalg_j$,
\[
 \widehat\phi(c_jxy)=\widehat\phi(yxc_j)=\widehat\phi(c_jyx).
\]
Consequently $\widehat\phi(c_j\,\cdot\,)/\widehat\phi(c_j)$ restricts
to a faithful normal tracial state on $\Nalg_j$. The argument
requires no uniform bound on the inverse of $c_j$.

\paragraph{Convergence on the original effects.}
Write $\norm{z}_{\widehat\phi}^2=\widehat\phi(z^*z)$.
For each embedded $x$ and fixed integer $k$,
\[
 \norm{[u^k,x]}_{\widehat\phi}
 =\norm{\sigma_{k\delta}^\phi(x)-x}_{\phi}\longrightarrow0.
\]
The law of $u$ is Haar for every $j$, since all its nonzero integer moments
vanish. Given an accuracy, we may therefore choose one trigonometric
polynomial $p$ approximating the argument function in Haar $L^2$
simultaneously for all indices. For $f=b-p(u)$ we have
\[
 \norm{xf}_{\widehat\phi}\le\norm{x}\norm{f}_{\widehat\phi},
 \qquad
 \norm{fx}_{\widehat\phi}=\norm{f}_{\widehat\phi}\norm{x}_\phi.
\]
For the second identity, take the zeroth Fourier coefficient of $x^*f^*fx$ and
use that the zeroth coefficient of $f^*f$ is $\norm{f}_{\widehat\phi}^2 I$.
Applying the commutator estimate first to the polynomial and then letting
the approximation error tend to zero gives $\norm{[b,x]}_{\widehat\phi}\to0$.
Integrating the derivative of the inner conjugation and using invariance
under centralizer unitaries gives, for $0\le t\le\delta$,
\[
 \norm{\alpha_t(x)-x}_{\widehat\phi}
 \le \norm{\sigma_t^\phi(x)-x}_\phi
       +(t/\delta)\norm{[b,x]}_{\widehat\phi}.
\]
The right-hand side tends to zero uniformly on this interval. The period
averages therefore converge to $x$ in the state norm. To obtain strong
convergence, set $d_j=E_j(x)-x$. These differences are uniformly bounded.
Every ultraweak cluster point of $d_j^*d_j$ is positive and has expectation
zero in the fixed faithful normal state, hence vanishes. Testing against
normal vector functionals now gives strong convergence.

Apply each conditional expectation to the POVMs on its own side. The operators remain
positive, sum to the identity for each input and commute across the two sides. Uniform
boundedness gives strong convergence of the products and hence convergence of every table
entry. We need finite traces only on the two individual algebras. We use neither a trace
nor a conditional expectation on the algebra they generate jointly.

\subsection{Realizing a table by mutual commutants}\label{sec:commutants}

\begin{proof}[Proof of Proposition~\ref{prop:lin}, second step]
Commutation alone still leaves a problem for purification. On tracial
$L^2(M_2)$ let Bob act by all left multiplications and Alice by diagonal
right multiplications. The identity and the flip matrix are unit vectors
with the same density on Bob's algebra. No diagonal right unitary carries
one vector to the other. Thus the unitary relating two purifications may lie
in Bob's commutant but outside Alice's original algebra.

Fix one approximating table and again denote the Hilbert space by
$\mathcal H$. Let $\Nalg$ be Bob's finite von Neumann algebra, $\tau$ its
faithful normal tracial state and $\psi$ the unit vector realizing the
table. Let $e$ project onto the cyclic subspace $\overline{\Nalg\psi}$,
which reduces $\Nalg$. The compressions $eAe$ of Alice's effects
form POVMs on this subspace and commute with the restricted action
of Bob's algebra. The table is unchanged because
\[
 \ip{\psi}{AB\psi}=\ip{\psi}{eAeB\psi}\qquad(B\in\Nalg).
\]
Although compression can change products of two of Alice's effects, each probability
used by the decoder involves only one effect from each side.

Under the tracial predual identification $\Nalg_*=L^1(\Nalg,\tau)$,
the vector state on $\Nalg$ has a density $h\ge0$ with $\tau(h)=1$.
The map $x\psi\mapsto x\sqrt h$ is an isometry since both squared
norms equal $\tau(hx^*x)$. It identifies $e\mathcal H$ with
$\overline{\Nalg\sqrt h}\subseteq L^2(\Nalg,\tau)$ and intertwines
Bob's action with left multiplication. Its range is reducing. On the
orthogonal complement extend each of Alice's transported POVMs by assigning
probability one to a fixed outcome for that input.

Each extended effect commutes with all left multiplications. To
identify the commutant, take a bounded operator $D$ in it and set
$v=D1$. Then $D(x)=xv$ on $\Nalg$. For each spectral projection $p$
of $vv^*$ we have $\tau(pvv^*)=\norm{pv}_2^2\le\norm{D}^2\tau(p)$.
Taking the projection above $\norm{D}^2$ shows that it
vanishes, so $v\in\Nalg$. Hence the commutant consists of right
multiplications. Conjugating by the antiunitary $J_\tau(x)=x^*$
gives the reverse identity. In particular,
\[
 L_b(x)=bx,\quad R_a(x)=xa,\quad
 R_a=J_\tau L_{a^*}J_\tau,\quad R_aR_b=R_{ba}.
\]
The approximating table now takes the form
\[
 \tablaw_j(u,v\mid x,y)=\tau(T^* b^y_v T a^x_u),\qquad
 T=\sqrt h,\qquad \tau(T^*T)=1,
\]
for POVMs $a^x,b^y$ in $\Nalg$. Alice's operators compose in the opposite
order. From now on we construct instruments from these effects and use
the full left and right algebras for conditioning.

For sufficiently large $M$ define the bounded unit vector
\[
 T_{M,j}=\frac{T\ind_{[0,M]}(T)}{\norm{T\ind_{[0,M]}(T)}_2}.
\]
This vector converges to $T$ in $L^2$ as $M\to\infty$. By Cauchy--Schwarz,
each table entry changes by at most $2\norm{T_{M,j}-T}_2$. The finite
arrays we form from the truncated vector and bounded operators have bounded
entries. Our estimates will be uniform in these bounds and in the algebra,
so we can remove both approximation indices in Section~\ref{sec:limit}.
\end{proof}

\section{Entropy and hashing}\label{sec:entropy}

The calculations below apply to both models. For finite-dimensional
spatial systems we use the ordinary matrix trace. For \eqref{eq:trtable}
we use $\tau$ and its matrix amplifications. This choice affects
the entropy bounds. For example, a density of trace one relative
to a normalized trace may have negative entropy.

\subsection{Classical labels and traces}

Let $\tr$ denote the given faithful normal finite trace. We use the
ordinary unnormalized matrix trace on additional registers and sum over
classical blocks. For $p=1,2$ we write $\norm{x}_p^p=\tr(\abs{x}^p)$,
reserving $\norm{x}$ for the operator norm. A state is represented
by a positive density of trace one and a substate by a positive
density of trace at most one. A classical-quantum state is a direct
sum of positive blocks whose traces give the classical marginal. Set
$\Delta(A,B)=\tfrac12\norm{A-B}_1$. For equal masses this is the largest
absolute discrepancy on an effect $0\le D\le I$. All spectral projections
below are defined by Borel functional calculus.

For bounded densities we use the entropy conventions
\[
 S(A)=-\tr(A\log A),\qquad H(W\mid B)=S(WB)-S(B).
\]
A normalized density supported on a projection of trace $q$ has
entropy at most $\log q$ by Jensen's inequality for its spectral
measure, and at least $-\log\norm{A}$. The chain rule follows by
subtraction. For conditioning on classical data we use the following
tracial relative entropy argument of Araki and Petz~\cite{Araki,Petz}.
Writing $D(A\Vert B)=\tr A(\log A-\log B)$, we have
\[
 D\Bigl(\sum_i A_i\Big\Vert\sum_i B_i\Bigr)
 \le\sum_i D(A_i\Vert B_i)
\]
for any finite family of positive pairs. Suppose first that all entries
are invertible and denote their respective sums by $A,B$. On tracial $L^2$,
the isometry $Vx=(x A^{-1/2} A_i^{1/2})_i$ satisfies
\[
 V^*\Bigl(\bigoplus_i L_{B_i}R_{A_i^{-1}}\Bigr)V=L_BR_{A^{-1}}.
\]
Indeed, $V^*(y_i)_i=\sum_i y_i A_i^{1/2}A^{-1/2}$. The Schur complement
gives the compression inequality $(V^*TV)^{-1}\le V^*T^{-1}V$ for
$T>0$. Applying this inequality to $T+sI$ and integrating the resolvent
representation yields Jensen's inequality for the compression of
$-\log$. Evaluate the resulting inequality at $\sqrt A$. Since
$V\sqrt A=(\sqrt{A_i})_i$ and the left and right multipliers commute,
we obtain the desired relative entropy bound. For singular pairs, add
$\epsilon I$ to each entry and let $\epsilon$ decrease to zero. The
entropy terms converge by continuity of $t\log t$ at zero. For the
mixed terms, subtract the logarithm from a constant upper bound and
apply monotone convergence. The terms due to the added densities are
$O(\epsilon(1+\abs{\log\epsilon}))$ for a fixed finite trace.

For classical $W$ with blocks $A_w$, it follows that $H(W\mid B)=-\sum_w D(A_w\Vert\sum_v A_v)$
is concave. In particular, discarding or coarsening a classical conditioning
label can only increase the conditional entropy. Operator monotonicity of
the logarithm gives the lower bound zero. The conditional entropy is at
most $H(W)\le\log\abs{W}$, where $\abs{W}$ denotes the alphabet size. To
see this, apply nonnegativity of relative entropy to each normalized nonzero
block and the marginal. For states, nonnegativity follows from scalar Jensen
applied to $-\log$ in the vector $\sqrt A$ for the operator $L_BR_{A^{-1}}$,
followed by regularization. This also gives concavity of $S$. Pinching by
two complementary projections cannot decrease $S$ since it averages the state
with its conjugate by the corresponding reflection.

For a binary mixture, the chain rule bounds the gain over the
average conditional entropy between zero and the entropy of
the mixing flag. Thus for two normalized classical-quantum
states at distance $e$ with $\abs{W}=d$,
\begin{equation}\label{eq:continuity}
 \abs{H(W\mid B)_1-H(W\mid B)_2}
 \le e\log d+(1+e)h_2\bigl(e/(1+e)\bigr)
 \le e\log d+4\sqrt e .
\end{equation}
Indeed, add the negative part of the difference to the first state and the positive
part to the second. After division by $1+e$ both sides describe the same mixture.
Apply the preceding bounds to its two decompositions and use $h_2(x)\le2\sqrt x$
for $x\le1/2$, where $h_2$ denotes binary entropy.

In the spatial setting the conditioning inequality also follows from
strong subadditivity~\cite{LR}. Unless we explicitly condition on an
event, we compare equal-mass substates in a direct sum of total trace
at most one using their unnormalized trace distance.

\subsection{Hashing against a tracial register}\label{sec:hash}

Tomamichel, Schaffner, Smith and Renner~\cite[Lemma~2]{TSSR} analyze almost
two-universal hashing with quantum side information. Berta, Furrer and
Scholz~\cite[Proposition~21]{BFS} treat two-universal hashing with side
information in a von Neumann algebra. Here we need to track the excess collision
probability for a subnormalized family in a finite tracial corner. The ideal
state pairs a uniform output with the actual marginal and preserves its mass.
The density witnessing the entropy bound may be different.

For positive blocks $A_w$ of total trace at most one, we
write $\hmin(W\mid B)\ge h$ if $A_w\le 2^{-h}R$ for every
$w$ with a single density $R$ of trace one. Let $U_j$
denote the uniform distribution on $j$ bits.

\begin{lemma}\label{lem:hash}
Suppose a random function $f$ to $l$ bits has collision probability
at most $2^{-l}+\epsilon_{\mathrm{col}}$ on any two distinct words.
If $\hmin(W\mid B)\ge h$ and $G=\sum_w A_w$, then
\begin{equation}\label{eq:hash}
 \E_f\Delta\bigl((f(W),B),U_l\otimes G\bigr)
 \le \tfrac12\sqrt{2^l(2^{-h}+\epsilon_{\mathrm{col}})}.
\end{equation}
\end{lemma}

\begin{proof}
Set $T=G+\epsilon I$ for $\epsilon>0$. For self-adjoint $D$, test
against its sign and insert quarter powers to obtain
\[
 \norm{D}_1^2\le \tr(T)\,\tr(DT^{-1/2}DT^{-1/2}).
\]
Indeed, in the Hilbert--Schmidt Cauchy--Schwarz inequality the first
factor $T^{1/4}\operatorname{sign}(D)T^{1/4}$ has squared $L^2$ norm
at most $\tr T$. The coefficients $a_{wv}=\tr(A_wT^{-1/2}A_vT^{-1/2})$
are nonnegative and sum to $\tr(G^2T^{-1})\le1$. Their diagonal sum
is at most $2^{-h}$. To see this, test the inequalities defining the
common entropy witness against the corresponding effects of the sub-POVM
$(T^{-1/2}A_wT^{-1/2})_w$ and sum over the labels.

For each output bin form the centered block
\[
 D_{f,z}=\sum_{w:f(w)=z}A_w-2^{-l}G.
\]
If $B$ contains a classical tag $t$, we therefore subtract $2^{-l}G_t$
in its block, where $G_t=\sum_w A_{w,t}$. This marginal can differ
from the entropy witness. Summing the quadratic forms over the bins
gives the coefficient $\ind_{\{f(w)=f(v)\}}-2^{-l}$ of $a_{wv}$.
By the diagonal estimate and the collision hypothesis, the expected
sum is at most $2^{-h}+\epsilon_{\mathrm{col}}$. Cauchy--Schwarz
over bins and hash functions now gives the claim on letting
$\epsilon\downarrow0$, since $\tr I<\infty$.
\end{proof}

In a matrix algebra we may invert directly on $\supp G$.
Then the coefficients $a_{wv}$ sum to exactly $\tr G$. The
following example illustrates why the centering uses the
marginal. At tag zero take the four rank-one projections of
weight $1/4$ in $\mathbb C^2$ onto the vectors
\[
 (1,0),\quad (3/5,4/5),\quad (1,1)/\sqrt2,\quad (3/5,-4/5).
\]
At tag one take the complementary projections with the same weights. With half the ordinary matrix
trace, each tag has probability $1/2$, while the two marginal blocks are
\[
 G_0=\begin{pmatrix}111/200&1/8\\1/8&89/200\end{pmatrix},
 \qquad G_1=I-G_0.
\]
For a one-bit hash, even an empty bin at tag zero has centered
off-diagonal entry $-1/16$. Subtracting a scalar matrix would
give zero in this position. Section~\ref{sec:checks} evaluates
the weighted quadratic form for this example.

\subsection{Two lists of one-bit hashes}\label{sec:onelists}
Besides \eqref{eq:E} we need the following lists. Order both
lexicographically and keep repetitions.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Words & List size & Collision excess at most\\
\midrule
Ordered group of $t$ bits & $O(t^2)$ & $2^{-400}$\\
Tracial child of $s$ bits & $O(s\,\mathrm{polylog}(s+2))$ & $\gamma^{40}$\\
\bottomrule
\end{tabular}
\end{center}
For groups take every $\Tr(uP_w(a))$ in the smallest binary field of
order at least $2^{400}(t+1)$, varying $a,u$ independently. For children
first evaluate $P_w$ throughout the smallest binary field of order
$q\ge8(s+1)\gamma^{-40}$. Use the $\log q$ output bits as coefficients
over the smallest binary field of order $q'\ge8(1+\log q)\gamma^{-40}$.
Evaluate at all points, multiply by every field element and take absolute
trace, giving $q(q')^2$ entries. The polynomial root bounds give failure
probabilities at most $2^{-400}$ and $s/q+(\log q)/q'$, respectively,
before multiplication. On distinct evaluations the trace of the
difference is balanced over the multiplier.

\subsection{From conditional tails to the original bins}\label{sec:rowtool}
We give the common steps in Lemmas~\ref{lem:list} and~\ref{lem:tree}.
Use $\tr I_B=1$. In dimension $q$ this multiplies ordinary densities
by $q$, leaving conditional entropies and ratios of spectral values
unchanged. Write $M_{\rm mass}$ for the initial mass and normalize it.

\paragraph{Descent.}
At each descent form the word marginals, retain a spectral part of each
marginal block and normalize by their total retained fraction. Each cut
decreases its own block in operator order. Summation preserves order, so
multiplying the current ensemble by $M_{\rm mass}$ and all retained
fractions gives blocks dominated by the corresponding original marginals.
In particular, after at most $j$ cuts of fraction at least $\delta$,
an initial register cap $2I$ gives a current cap $2^\chi I$ for
$\chi\ge\log(2/M_{\rm mass})+j\log(1/\delta)$. A last cut at
$2^{-d_j N}$ on words of length $N$ gives the word cap
$2^{\chi-d_j N}I$, also valid at the root under the initial word bound.

\paragraph{One bit per group.}
At the stopping node let $R$ include $B$ and all earlier words.
For a normalized word--register density $A$ put $F=I_W\otimes A_R$.
Right multiplication by $A$ and left multiplication by $F$ commute
on tracial $L^2$. Their law at $\sqrt A$ is
\[
 \Pr[p\in U,f\in V]=\norm{\ind_V(F)\sqrt A\,\ind_U(A)}_2^2.
\]
Both entries are positive almost surely since $A\le F$. For
$Z=\log(f/p)$ we have $\E Z=H(W\mid R)_A$ by the marginal logarithmic
integrals and $\E 2^Z=\tr(F\supp A)$. Indeed, restricting to
$p\ge\epsilon$ cancels the two square roots and gives
$\tr(F\ind_{[\epsilon,\infty)}(A))$, then use monotone convergence.

Let $e=\Pr[Z<\theta]$, $U_h=\ind_{(2^{-h-1},2^{-h}]}(A)$ and
$V_h=\ind_{[2^{\theta-h-1},\infty)}(F)$. Orthogonal right supports give
$T=\sum_{h\in\mathbb Z}V_h\sqrt A\,U_h$ in $L^2$ with $\norm T_2\le1$.
Only pairs with $f/p<2^\theta$ are discarded, so
$\norm{T-\sqrt A}_2^2\le e$. Use
$TT^*-A=(T-\sqrt A)T^*+\sqrt A(T-\sqrt A)^*$ and orthogonality to get
\[
 \norm{TT^*-A}_1\le2\sqrt e,\qquad
 TT^*=\sum_h V_h A U_h V_h\le\sum_h 2^{-h} V_h\le 2^{2-\theta} F .
\]
The geometric sum runs over $2^{-h}\le2^{1-\theta}f$ at spectral value
$f$. Products of the partial sums with their adjoints converge in $L^1$,
preserving order. The substate is classical on $W$ and $A_R$ witnesses
min-entropy at least $\theta-2$.

If a prior projection changed the state by at most $\rho$ in $\Delta$,
apply \eqref{eq:hash} and restore both output and comparison marginal.
With mean tail $\bar e$ and common collision excess $\epsilon_{\rm col}$
the mean bit distance is at most
$z_*=2\rho+2\sqrt{\bar e}+\sqrt{2(4\,2^{-\theta}+\epsilon_{\rm col})}$.
By \eqref{eq:continuity} and concavity the mean entropy loss is at most
$z_*+4\sqrt{z_*}$. For a fixed common hash, conditioning on earlier
bits of a segment in place of all earlier words can only raise entropy.
The chain rule and averaging over hashes and disjoint $m$-bit segments
therefore give one row of conditional entropy at least $(1-\gamma/4)m$
if this loss is at most $\gamma/4$.

\paragraph{Return to the original bins.}
For that row pinch on the projections above $2^{-m+\gamma m}$ of the
\emph{original} bin sums, controlled by the bin label. Their total trace
is at most $2^{(1-\gamma)m}$. With at most $J_*$ cuts, original light
mass below $\delta^{J_*+1}M_{\rm mass}$ would imply failure probability
at most $\delta$ at the stopping node by domination. Pinching can only raise
joint entropy. The support traces are at most $2^{(1-\gamma)m}$ and $2^m$.
The flag costs at most one bit and $S(B)\ge-\chi$ before pinching. Hence $H(\text{row}\mid B)\le
1+(1-\gamma)m+\delta m+\chi$. Whenever this contradicts the row
bound, the claimed original mass follows. A fixed XOR permutes the bins.

\section{Seed transfer with quantum side information}\label{sec:pass}

Finite-dimensional precedents for the next two estimates include the
alternating extraction and interactive communication lemmas of Boddu, Jain
and Kapshikar~\cite[Lemmas~1--2]{BJK}, also stated by Batra, Boddu and
Jain~\cite[Facts~14--15]{BBJ}. When we apply the transfer estimate, the
honest seed must be nearly uniform given the receiver's system and the
source must have high entropy given the sender's system. These roles
interchange when the direction of transfer reverses.
We keep the full algebra of the opposite laboratory in both comparisons
and allow a separate smoothing error for the source.

After the noncommunicating instruments have acted, the auxiliary protocol
for \eqref{report} exchanges copies of selected classical labels. In finite
spatial systems we dilate the instruments to isometries, give Alice an idle
purifying register and discard the extra registers at the end. Rectangular
matrices over $\Nalg$ cover both this case ($\Nalg=\mathbb C$) and
\eqref{eq:trtable}, where type I tensor factors need not exist.

\subsection{Rectangular factors and conditioning}\label{sec:factors}

In alternating extraction, the parties take turns sending the seed. To iterate
the estimate we must bound the error on the actual state after transmission,
retaining every register of the opposite laboratory.

Represent a vector with $b'$ indices for Bob and $a'$ indices
for Alice by a rectangular matrix $T\in M_{b',a'}(\Nalg)$ with
$\norm{T}_2^2=\sum_{i,j}\tau(T_{ij}^*T_{ij})$. Bob acts by left multiplication
and Alice by right multiplication, using the opposite algebra. Their densities
are $TT^*$ and $T^*T$, respectively, with the ordinary matrix trace over
$\tau$. A label defined by Alice's column projections $D_z$ induces blocks
$TD_zT^*$ on Bob's side. Similarly, Bob's row projections $E_w$ induce blocks
$T^*E_wT$ on Alice's side. In both cases we condition on the full matrix
algebra of the opposite laboratory. Local isometries can append indices
while keeping their inputs. Bob's instrument appends rows $\sqrt{B_v}T$
and Alice's appends columns $T\sqrt{A_u}$. The squared norm of the block
at a pair of outcomes is their joint probability.

For normalized densities $D,D'$, define the purification distance $\dpur(D,D')$
to be the infimum of $\norm{X-Y}_2$ over rectangular factors of the same shape
satisfying $XX^*=D$ and $YY^*=D'$. We allow padding by zero columns. For the
opposite algebra take adjoints. We may compute the distance for classical
direct sums blockwise. Indeed, for each label put the corresponding rows
of both factors in a separate copy of the column space. This preserves the
block densities and the sum of the squared distances.

\paragraph{Alignment.}
If $XX^*=D$, polar decomposition gives $X=\sqrt D\,V$ with
$VV^*=\supp D$. The following identity completes the partial isometry
to a unitary on enlarged spaces. In the second matrix the row and
column block sizes occur in opposite orders.
\[
 \begin{bmatrix}\sqrt D&0\end{bmatrix}
 \begin{bmatrix}V&I-VV^*\\ I-V^*V&-V^*\end{bmatrix}
 =\begin{bmatrix}X&0\end{bmatrix}.
\]
Thus any two factors of the same density are related by a unitary on the
padded column space. For prescribed factors of $D,D'$, align each with the
corresponding factor in a pair approaching the infimum. The resulting distance
is at most $\dpur(D,D')$ plus an arbitrarily small tolerance. Aligning the two
copies of a common middle factor gives the triangle inequality. The argument
imposes no restriction on the supports or on the center.

The two distances satisfy $\Delta\le\dpur\le\sqrt{2\Delta}$. For the first bound
expand $XX^*-YY^*$ as a sum of two terms, each containing a difference of factors,
and apply Cauchy--Schwarz. For the second, take the positive square roots $A,B$. Test
$A^2-B^2$ against the sign of $A-B$ and use cyclicity to obtain
\[
 \norm{A^2-B^2}_1\ge\tr\bigl(\abs{A-B}(A+B)\bigr)
 \ge \tr\bigl((A-B)^2\bigr).
\]
The last inequality follows by testing $A+B\ge\pm(A-B)$ on the positive and negative parts
separately. The square roots themselves are admissible factors.

Unitary changes of basis and zero padding preserve $\dpur$, since every factor
has zero rows on a zero summand. A channel $D\mapsto\sum_i V_i D V_i^*$ with
$\sum_i V_i^* V_i=I$ contracts $\dpur$. Indeed, concatenating the matrices
$V_i X$ horizontally gives a factor of the output and preserves the squared
distance between the chosen factors. This covers classical processing,
copying and discarding dephased labels, and the finite register operations
below. If two unit arrays differ by $u$ in $L^2$, reading a label on one
side and retaining the other gives marginals at $\dpur$-distance at most
$u$. The projected arrays supply the required factors.

\paragraph{Copying a classical label.}
Let $e(Z\mid B)$ denote the $\dpur$-distance from the joint state of a classical
label $Z$ and a register $B$ to the product of a uniform $Z$ and the actual
marginal on $B$. Taking a prefix with equal-sized fibers cannot increase
$e$. When transmitting a label coherently, the sender keeps a local copy.
If Alice sends the label with projections $D_z$, the new array is obtained
by stacking $TD_z$ over $z$. Orthogonality makes Bob's new marginal block
diagonal. Alice's marginal is the pinching of $T^*T$ by $D_z$. If Bob retains
a classical label, the same pinching acts within each of its blocks. Thus
sending a label from the conditioning side preserves an upper bound on $e$
and a lower bound on min-entropy. A local isometry preserving the label leaves
the corresponding blocks on the other side unchanged.

Suppose Alice retains a label with projections $P_w$ commuting with the outgoing
projections $D_z$. Bob's $(z,z')$ block for label $w$ is
\[
 TD_zP_wD_{z'}T^*=\ind_{\{z=z'\}}TP_wD_zT^* .
\]
The sum of the diagonal blocks is $TP_wT^*$. Thus the message gives a classical
refinement. Sending $q$ bits lowers the min-entropy by at most $q$ bits, as seen
by tensoring the old witness with a uniform message register. All labels copied
by a given sender belong to compatible classical registers.

\paragraph{Smooth refinement without a reply.}
Suppose $Z$ has $h$
bits, $e(Z\mid\mathrm{Bob})\le u$ and Alice sends at most $q$ bits with no
reply. We may defer Bob's intervening operations. For each value of $Z$,
concatenate the square roots of the refined blocks horizontally to factor
the original block. Align a factor of the uniform comparison block with this
factor, padding by zero columns if necessary. Partition the aligned columns
according to the same message values, assigning any extra columns to one
group. The resulting Gram matrices refine the uniform comparison block. The
total squared discrepancy between the factors is unchanged. Thus, up to an
arbitrarily small tolerance, the new state lies within distance $u$ of a
state with $\hmin(Z\mid\mathrm{Bob},\text{messages})\ge h-q$. Reinstating
Bob's operations contracts the distance. We let the alignment tolerance
tend to zero at the end of each finite comparison.

Conditioning on a transcript of probability $a>0$ recorded
by both laboratories costs at most $\log(1/a)$ further bits
of min-entropy. Compress the witness on the conditioning side
to the transcript block, divide the actual state by $a$ and
complete the compressed witness to trace one.

\paragraph{Extension through intervening channels in matrices.}
For matrices, $\dpur$ equals the minimum Euclidean distance between
unit purifications on a common enlarged space. Alignment follows by
matching Schmidt vectors. Thus any perturbation of a marginal lifts to
a perturbation of a prescribed extension. Purify the extension, align
the new marginal factor on the entire purifying register and trace
out the unused part. This also proves the smooth message bound in the
presence of intervening channels by dephasing the copied labels and
applying the block estimate at each transmission.

\subsection{The transfer estimate}\label{sec:transfer}
A map $\Phi_j(W,S)$ has strong error at most $\eta$ at entropy $h$ if the
following holds for every admissible source with $\hmin(W\mid B)\ge h$.
For an independent uniform seed $S$, the joint state of the $j$-bit
output and $S,B$ is within $\eta$ in $\Delta$ of the product of
a uniform output and the actual $S,B$ marginal. We may also use a
strong error bound stated directly in $\dpur$.

\begin{lemma}[Transfer of a seed]\label{lem:transfer}
Suppose Alice holds an $s$-bit seed $S$ with
$e(S\mid\mathrm{Bob})\le u$. Bob holds a word $W$ whose joint
state with Alice is within $\dpur$-distance $v$ of one satisfying
$\hmin(W\mid\mathrm{Alice})\ge h$. Let $\ezero$ bound the strong
error in $\dpur$ at entropy $h$, for instance
$\ezero\ge\sqrt{2\eta}$ given the preceding trace estimate.
When Alice sends $S$ and Bob forms $\Phi_j(W,S)$,
\begin{equation}\label{pass}
 e(\Phi_j(W,S)\mid\mathrm{Alice})\le2u+2v+\ezero .
\end{equation}
This holds for either direction of transmission and for the final
map $\Lin$ with its own entropy threshold.
\end{lemma}

\begin{proof}
Let $T$ be the actual array immediately before transmission. Write $D_z$ for Alice's
seed projections and $E_w$ for Bob's word projections, and set $l=2^s$. On the
common row indices $(z,\mathrm{Bob})$ compare the two arrays
\[
 X=\begin{bmatrix}TD_1\\ \vdots\\ TD_l\end{bmatrix},
 \qquad Y=\diag_z(T/\sqrt l).
\]
Enumerate the seeds from $1$ to $l$. The row densities
are $\diag_z(TD_zT^*)$ and $\diag_z(TT^*/l)$, so
their purification distance is at most $u$. After
padding we can therefore align the arrays by a column
unitary to within $u$ in $L^2$ up to arbitrarily small
tolerance. Bob's output projections
\[
 \diag_z\Bigl(\sum_{w:\Phi_j(w,z)=a} E_w\Bigr)
\]
act on rows, so they commute with this change of column coordinates.
The output states conditioned on the full column algebra are within
$u$ in $\dpur$, and so are their uniform replacements. Conjugating
every output block by the same column unitary preserves the
distance to the corresponding uniform replacement.

Before alignment, the column block of the ideal array
$Y$ corresponding to output $a$ is
\[
 \diag_z\Bigl(l^{-1}\sum_{w:\Phi_j(w,z)=a}T^*E_wT\Bigr).
\]
This is precisely seeded extraction on the original $W,\mathrm{Alice}$ marginal
with an independent uniform seed revealed. Replacing the source by its smoothed
version costs at most $v$ for the output and again for its uniform comparison. The
strong error contributes $\ezero$. The triangle inequality gives \eqref{pass}. For
the reverse transmission apply the same argument to $T^*$.
\end{proof}

In \eqref{pass}, $u$ measures seed privacy against the receiver and $v$
smooths the source against the sender. At the next step use the actual
post-transmission array, with all copies in place. Alignment changes
coordinates only for the estimate being proved.

\subsection{Advice and initial conditioning}\label{sec:advice}
In the two-source advice generators of Boddu, Jain and
Kapshikar~\cite{BJK} and Batra, Boddu and Jain~\cite[Algorithm~1]{BBJ},
the advice consists of the two prefixes and the code symbols they
select. Here the sum of the prefixes selects a common evaluation
point for two polynomials. All three codes use $4p$ bits of
advice. Over the field of $p$-bit words define
\[
 x_0=\pref_p X,\quad y_0=\pref_p Y,\quad r_* =x_0+y_0,\qquad
 \ad=(x_0,y_0,P_X(r_*),P_Y(r_*)).
\]

Primes denote the tampered inputs, which may coincide with the
originals. Start with independent coherent uniform inputs, represented
by constant amplitudes on the column and row indices. Apply the local
instruments controlled by the inputs, retaining both input and output
labels. Each subsequent computation appends its value and keeps its
arguments. At the end, read the specified labels, dephase Bob's input
and output and discard the auxiliary registers. This recovers the
original experiment. Indeed, for fixed $X,X',Y,Y'$ every appended label
is deterministic and the block on Bob's side is unchanged. We use the
following exchanges only to analyze this state.

\paragraph{Fixing the advice.}
The parties first exchange their local equality flags, then the original
and tampered prefixes, and finally the evaluations defining $\ad,\ad'$.
Each direction uses $4p+1$ bits. The event that $F=0$ and the advice strings
agree has probability at most $2n\,2^{-p}$. Indeed, agreement requires each
prefix to equal its primed counterpart. If $X\ne X'$, the nonzero polynomial
$P_X+P_{X'}$ must vanish at $x_0+y_0$. Before we impose Bob's consistency
conditions, $y_0$ is uniform given $X,X'$ by independence and nonsignalling.
The root bound and the symmetric argument for a change on Bob's side give the
claim. We include these collisions in the error, together with transcripts
of probability below $2^{-32p}$. Since there are at most $2^{8p+2}$
transcripts, the latter contribute at most $2^{2-24p}$.

\paragraph{Initialization under a fixed transcript.}
Fix a remaining transcript and normalize the corresponding state. Bob sends
$\pref_s Y,\pref_sY'$. Alice computes $Z_0=\Ext_j(X,\pref_sY)$ and, when
needed, $Z'_0$. We take $j$ equal to $256s$ for the spatial binary tree,
$s$ for the six-address map and $4s$ for the serial tracial computation.
In the spatial formulas we abbreviate $Z_0$ to $Z$. Conditioning on
the transcript can bias the prefix, so we apply the seeded estimate
before enforcing Bob's consistency conditions.

For a fixed transcript, consistency factors into a predicate on
$X,X'$ and a predicate on $Y,Y'$. At input $x$ let $L_x$ be the
sum of Alice's consistent effects. Before Bob acts, the substate
selected by Alice's predicate gives him blocks
\[
 2^{-n}T L_x T^*\le 2^{-n}TT^*.
\]
Apply the seeded estimate to this substate with a fresh uniform $s$-bit
prefix. Including the prefix, the $\Delta$-error is at most $\eta_{\rm init}$.
Bob now prepares a coherent uniform suffix, applies his operation controlled
by $Y$, filters on his consistency predicate and dephases $\pref_sY'$.
This trace-nonincreasing map on the conditioning register produces
exactly the unnormalized $Z_0,\mathrm{Bob}$ marginal. Indeed, Alice holds
copies of both prefixes. Tracing out her indices removes the cross terms
between distinct prefix pairs while preserving Bob's coherences within
each pair. The fixed transcript contributes only constant labels. Before
filtering, the two states have the same marginal on Bob's side, so they
pass the filter with the same probability. Every retained transcript has
mass at least $2^{-32p}$. Normalization therefore multiplies $\Delta$
by at most $2^{32p}$. Converting to $\dpur$ gives
\begin{equation}\label{eq:init}
 e(Z_0\mid\mathrm{Bob})\le
 \sqrt{2\cdot 2^{32p}\eta_{\rm init}} .
\end{equation}
For a spatial isometry we obtain the same estimate by taking
the marginal on the right after the left filter. Equivalently,
give Alice's consistency bit to Bob before he acts and apply
the strong estimate with min-entropy at least $n-1$. In either
argument the prefix is uniform when we apply the estimate.
The constructions below verify $\eta_{\rm init}$ and their entropy costs.

\paragraph{Final transfer.}\label{par:finaltransfer}
In every construction Bob sends $S'$ on changed inputs before he
receives the last honest argument for $S$. Suppose he obtains $S$
with error $u_S$ against Alice. She sends $f(\Lin(X',S'))$ before
receiving $S$, using a constant on equality. This acts by a channel
on the conditioning side for $S$, but costs up to $Q$ bits of entropy
of $X$ given Bob. If the remaining entropy meets the threshold for
$\Lin$, \eqref{pass} gives $e(K\mid\mathrm{Bob})\le2u_S+\ezero$.
Discarding auxiliary data and averaging $\Delta$ over transcripts
adds at most $2n\,2^{-p}+2^{2-24p}$ for discarded mass.

\part{Spatial strategies}\label{part:spatial}
\section{Clipped conditional information}\label{sec:cutoffs}

The spatial proofs use matrices and inverses on supports until the limit
in Section~\ref{sec:spatiallimit}. Lemma~\ref{lem:list} needs a short list
working for every ensemble under a scalar cap, though the good row can vary.
Joint entropy alone might concentrate all uncertainty in the first of four
groups. To hash each group to one bit, we interleave two lists preserving
each child order. Only predecessors from the other list add conditioning.
We quantify its cost, then relate the conditional information of a group
of four to the variance of the four information vectors.

\subsection{Two comparisons of conditional information}\label{sec:steps}
For a $t$-bit classical word $W$ and a side register $R$, let $D$ denote their joint
state and put $F=I_W\otimes D_R$. Choose eigenpairs $(p_i,e_i),(f_j,g_j)$ of $D,F$
with positive eigenvalues within the classical blocks. Define
\[
 \Pr(i,j)=p_i|\ip{g_j}{e_i}|^2,\qquad Z_W=\log(f_j/p_i).
\]
This is the first law of Nussbaum and Szko{\l}a~\cite{NS}, here with
unnormalized $F$. It is the matrix form of Section~\ref{sec:rowtool}.
Thus $\E Z_W=H(W|R)$ and $\E 2^{Z_W}\le\tr F=2^t$. Also
$\E 2^{-Z_W}=\tr DF^{-1}D\le\tr D=1$ since $D\le F$ makes
$D^{1/2}F^{-1}D^{1/2}$ a contraction. For a common purification $\psi$
put $\ell(W|R)=(\log F-\log D)\psi$, extending by identities and setting
logarithms to zero on kernels. Then $\norm{\ell(W|R)}^2=\E Z_W^2$.
Only these full vectors telescope along a chain, by cancellation on
the same registers. The spectral laws need no joint realization.

Telescoping alone gives no control on how far the vectors move under additional
conditioning. A natural dimension-free bound on the squared distance fails for
general relative operators (Section~\ref{sec:operator}). We clip at several
thresholds and then use hashing to recover additivity. Set
\[
 z=\max(0,\min(1,Z_W/t)),\qquad
 h(q)=\E\min(z,q),\quad w(q)=\E\min(z,q)^2,\quad 0\le q\le1.
\]
In the matrix of $\sqrt D$ multiply the $(g_j,e_i)$ entry $\sqrt{p_i}\ip{g_j}{e_i}$
by $\min(z,q)$. Write the resulting amplitude as $X\sqrt D$ and set
$x(q)=X\psi$ on the common purification. The identification is isometric
in Hilbert--Schmidt norm, since a left action annihilating $\sqrt D$ also
annihilates $\psi$. Let $e(r)$ be the vector obtained with the multiplier
$\ind[Z_W>rt]$ and set $P(r)=\norm{e(r)}^2$. Then
\[
 \norm{x(q)}^2=w(q),\quad x(q)=\int_0^q e(r)\,dr,\quad
 h(q)=\int_0^q P(r)\,dr,\quad w(q)=\int_0^q2rP(r)\,dr.
\]
Each tail beyond $[0,t]$ at distance $s$ has probability at most $2^{-s}$. Integrating
the tails bounds each expected squared overshoot by $2/(\ln2)^2<5$. At $q=1$ the
clipped vector and mean thus differ from $\ell/t$ and $H(W|R)/t$, respectively,
by at most $4/t$. The same estimate holds at level $q$ for an alphabet of size
at most $2^{qt}$ by the corresponding upper tail bound.

\begin{lemma}[Conditioning and coarsening]\label{lem:step}
For $t\ge2^{100}$ put $\delta_t=2^{16}t^{-1/4}$. Use primes either
for adding a conditioning register or for applying a deterministic
function to $W$ with at most $2^t$ values, keeping the normalization $t$.
Then
\begin{equation}\label{step}
 \int_0^1\bigl(\norm{e(r)-e'(r)}^2-P(r)+P'(r)\bigr)_+\,dr
 \le\delta_t.
\end{equation}
Consequently, for $g=h(q)-h'(q)$,
\begin{equation}\label{clip}
 \begin{aligned}
 g&\ge-\delta_t,\qquad \norm{x(q)-x'(q)}^2\le q(g+\delta_t),\\
 -2q\delta_t&\le w(q)-w'(q)\le2q(g+\delta_t).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
\emph{Additional register $S$.}
On amplitudes with columns supported on $\supp D$ define $\mathcal D$ by
$Y\mapsto FYD^{-1}$. Its spectral distribution in the vector $\sqrt D$ is the
law of $2^{Z_W}$. For the support projection $P_D$, the map
\[
 T(X\sqrt D)=((XP_D)\otimes I_S)\sqrt{D'}
\]
is an isometry by partial trace and sends $\sqrt D$ to $\sqrt{D'}$. Moreover,
$T^*\mathcal D'T\le\mathcal D$. Indeed, for $X=XP_D$ we can only increase
the squared Hilbert--Schmidt norm on the finer space by dropping the right
support projection. The resulting expression is $\tr X^*FX$. This isometry
realizes the left actions on the common purification.

Replace the step function by $Q_a(x)=x/(x+a)$ with $a=2^{rt}$. The quadratic
functional $\norm y^2+a^{-1}\norm{\mathcal D^{1/2}(v-y)}^2$ has minimum
$\ip v{Q_a(\mathcal D)v}$ attained at $y=Q_a(\mathcal D)v$. In the finer
space, the preceding compression inequality bounds the value at $Ty$ by the
original minimum. Its excess over the finer minimum dominates the squared
distance to the finer minimizer. Taking $v=\sqrt D$ gives the comparison for
the smoothed steps. At each spectral pair the smoothing error is at most
$2^{-|rt-Z_W|}$. Its integral is at most $4/t$, which also bounds the integrated
squared error. Since all four vectors have norm at most one, Cauchy--Schwarz
gives~\eqref{step} on returning to the sharp steps.

\emph{Function of the word.}
Let $A_i$ be the original blocks, $B_j=\sum_{i:U(i)=j}A_i$ the blocks after
coarsening and $F_0=\sum A_i$ the marginal. For each unit eigenvector $g$ of $F_0$
with eigenvalue $f>0$ and each $i$, the coordinates of the original amplitude
and the two step amplitudes, after taking adjoints, are
\[
 \sqrt{A_i}g,\quad \sqrt{A_i}\ind[A_i<f2^{-rt}]g,\quad
 \sqrt{A_i}\ind[B_{U(i)}<f2^{-rt}]g .
\]
Indeed, the left action on $\sqrt{B_j}$ acts on every $\sqrt{A_i}$ in the
corresponding bin. Taking adjoints preserves real inner products. Stack
the three families of coordinates into vectors $v,e,e'$. Summing within
each bin gives $\Re\ip{e'}v=\norm{e'}^2$ and hence
\[
 \norm{e-e'}^2=P-P'+2\Re\ip{e'}{v-e}.
\]
The last inner product can have either sign. To bound it, round each $f\in(a/2,a]$ up
to the dyadic endpoint $a$ in both tests. This shifts each threshold by at most $1/t$
and changes each vector by at most $1/t$ in integrated squared norm. By Cauchy--Schwarz
the resulting error in the last term is at most $4/\sqrt t$.

Set $h_*=\lceil4\log t\rceil$ and $\lambda=a2^{-rt}$. In $v-e$,
the contribution of the band $\lambda\le A_i<2^{h_*}\lambda$ to the
integrated squared norm is at most $h_*/t$. On the remaining part
we may insert $P_i=\ind[A_i\ge2^{h_*}\lambda]$ on the $e'$ side
of the inner product. The projection $L=\ind[B_{U(i)}<\lambda]$
is constant throughout the $f$-band. Since $A_i\le B_{U(i)}$,
we have $\norm{\sqrt{A_i}L}_{\rm op}^2\le\lambda$. Summing
$\norm{P_i\sqrt{A_i}Lg}^2$ over an orthonormal basis of this band
therefore gives at most $\lambda\rank P_i$. For an eigenvalue
$p$ of $A_i$, the sum of $\lambda$ over the dyadic values $a$
satisfying $2^{h_*}\lambda\le p$ is at most $2^{1-h_*}p$. Summing
over $i$ and applying Cauchy--Schwarz bounds the total error by
$4/\sqrt t+2\sqrt{h_*/t}+2\sqrt{2^{1-h_*}}\le\delta_t$.

Integrate~\eqref{step} up to $q$ and apply Cauchy--Schwarz. The integral of the
negative part of $P-P'$ is at most $\delta_t$, so the integral of its positive part
up to $q$ is at most $g+\delta_t$. This proves~\eqref{clip}.
\end{proof}

\subsection{Recovering the clipped mean by hashing}\label{sec:hashmean}
\paragraph{Hash mean estimate.}
Let $U$ be a random hash to $b=\lfloor qt\rfloor$ bits with
collision probability at most $2^{-b}$ on distinct inputs. A uniform
binary matrix is one example. We claim that
\begin{equation}\label{hashmean}
 \E_U h_{U(W)}(q)\ge h(q)-16/t.
\end{equation}
We use these hashes only in the proof. The collision bound implies that the
expected block of the bin containing $i$ is at most $A_i+2^{-b}F_0$. Operator
concavity and monotonicity of the logarithm therefore give
\[
 \E_U H(U(W)|R)\ge
 \sum_i\tr A_i\bigl(\log F_0-\log(A_i+2^{-b}F_0)\bigr).
\]
Both properties of the logarithm follow by integrating the order reversal and convexity of inversion.
The latter follows from the variational formula for $\ip v{M^{-1}v}$. For singular operators,
first regularize by a positive scalar and then pass to the supports.

To compare the right-hand side with the clipped mean, we use the following estimate in natural units.
For positive $A,B$ with eigenpairs $(p,e),(s,g)$ and invertible sum,
\[
 \tr A\ln(A+B)\le
 \sum_{p>0,s}p|\ip e g|^2\ln(p+s)+2\tr A .
\]
In the resolvent integral we obtain a lower bound on $\tr A(v+A+B)^{-1}$
by retaining only the part $A_{\rm lo}$ with $p\le v$ in the numerator.
Dropping $A_{\rm hi}$ from the denominator increases the trace by at most
$\rank A_{\rm hi}$. Indeed, the difference of inverses is positive, has at
most this rank and has norm at most $1/v$. Dropping $A_{\rm lo}$ as well
increases the trace by at most $\tr A_{\rm lo}^2/v^2$. To see this, put
$C=(v+B)^{-1}$. The difference of inverses is bounded by $CA_{\rm lo}C$
and $\tr A_{\rm lo}CA_{\rm lo}C\le\norm C_{\rm op}^2\tr A_{\rm lo}^2$.
Each of the two errors integrates to $\tr A$. The remaining scalar kernel
is $\ind[v\ge p]/(v+s)$. Subtracting this kernel from $1/(1+v)$ and
integrating gives $\ln(p+s)$, as claimed. For $A=A_i,B=2^{-b}F_0$ the
scalar log difference in bits is at least $\min(Z_W,b)-1$. Accounting
for the penalty $2/\ln2$, the negative tail, rounding and the $4/t$
clipping error for the output gives~\eqref{hashmean}.

\subsection{A moment just below two}\label{sec:chain}
Set $\eps=2^{-224}$, $\be=2-\eps$ and $\kappa_0=\be\eps/2$.
Let $\nu$ have density $\kappa_0 q^{-1-\eps}$ on $(0,1)$ and an atom of
mass $\be/2$ at $1$. It has infinite mass near zero, but $\int q\,d\nu\le2$
and $\int\min(z,q)^2\,d\nu=z^\be$ on $[0,1]$. Write $W=\int w(q)\,d\nu$.
We claim that adding a conditioning register gives
\begin{equation}\label{hardy}
 \int\norm{x(q)-x'(q)}^2\,d\nu
 \le (16/\eps)(W-W'+4\delta_t),\qquad W'\le W+2\delta_t.
\end{equation}
To prove this, set $b(r)=\norm{e(r)-e'(r)}$ and $B(q)=\int_0^q b(r)\,dr$.
Integration by parts followed by Cauchy--Schwarz gives
\[
 \int_0^1 q^{-1-\eps} B(q)^2\,dq
 \le \frac2\eps\int_0^1 q^{-\eps}B(q)b(q)\,dq
 \le\frac4{\eps^2}\int_0^1 r^{1-\eps} b(r)^2\,dr ,
\]
where the final bound on the first integral follows by dividing out its square
root after Cauchy--Schwarz. The boundary term at zero vanishes since $b\le2$. For
the atom use $B(1)^2\le\eps^{-1}\int r^{1-\eps}b(r)^2\,dr$. Now apply~\eqref{step}
and the identity $W=\be\int_0^1r^{1-\eps}P(r)\,dr$. Taking $\eps$ strictly
positive avoids a logarithmic loss when summing over scales.

Consider a chain of $l$ words of $t$ bits each. Let $y_i(q)$ be the clipped vector of the
corresponding word given its predecessors and the common register, and write $h_i,w_i$
for its moments. For the concatenation use normalization $lt$ and denote its moments
by $H,V$. Writing $\ave$ for the arithmetic mean over $i$, set
\[
 \begin{aligned}
 g(q)&=H(q)-\ave_i h_i(q),& W_y&=\int\ave_i w_i(q)\,d\nu,\\
 \bar V(q)&=\ave_i\norm{y_i(q)-\ave_j y_j(q)}^2,&W_P&=\int V(q)\,d\nu .
 \end{aligned}
\]
The next lemma controls both the variance along the chain and the norm of its mean.
\begin{lemma}[Variance along a chain]\label{lem:chain}
Let $t\ge2^{100}$ and use $\delta_t$ from Lemma~\ref{lem:step}.
Then $g(q)\ge-4\delta_t$, $W_y-W_P\ge-16\delta_t$ and
\begin{align}
 \bar V(q)&\le128q(g(q)+64\delta_t)+2(\ave_i w_i(q)-V(q))+128q\delta_t,
\label{variance}\\
 \int\bar V\,d\nu&\le256(W_y-W_P+2^{10}\delta_t).\label{chain}
\end{align}
If the full normalized log vector of the union has squared norm at
most $D^2$, then for $0<\rho<1$,
\begin{equation}\label{mean}
 \int\norm{\ave_i y_i(q)}^2\,d\nu
 \le(1+\rho)D^\be+(256/\rho)(\eps W_y+32\delta_t).
\end{equation}
\end{lemma}
\begin{proof}
Hash each word to $\lfloor qt\rfloor$ bits. Let $u_i$ be the full normalized
log vector of hash $i$ given the preceding \emph{hashes}, and $v_i$ the
corresponding vector given the preceding \emph{words}. Denote the vector of
the hash tuple by $U$. The full vectors telescope, so $\ave_i u_i=U$ exactly.
When $qt<1$ all these vectors vanish. Otherwise each lies within $4/t$ of its
clipped vector, has norm at most $q+4/t$ and changes in squared norm by at
most $24q/t$ under clipping. This also holds for $U$. In both cases the entropy
rate differs from the clipped mean by at most $4/t$.

Let $h_v,h_u$ denote the average full entropy rates of the two
chains. The entropy rate of the hash tuple is $h_u$. By~\eqref{clip},
\eqref{hashmean} and strong subadditivity,
\[
 \ave_i h_i-2\delta_t\le\E h_v\le\E h_u\le H+2\delta_t .
\]
The last inequality uses the comparison for a function of the entire concatenation.
In particular, $g\ge-4\delta_t$. Applying~\eqref{clip} to the individual
hashes, to the extra conditioning and to the tuple yields
\[
 \begin{aligned}
 \E\ave_i\norm{y_i-v_i}^2&\le8q\delta_t,&
 \E\ave_i\norm{v_i-u_i}^2&\le2q(g+12\delta_t),\\
 \E\ave_i\norm{u_i}^2&\le\ave_i w_i+2q(g+12\delta_t),&
 \E\norm U^2&\ge V-2q(g+12\delta_t).
 \end{aligned}
\]
For instance, $\E(h_u-h_v)\le g+4\delta_t$ before clipping. For the third estimate,
compare $u_i$ first with the hash conditioned on all previous words and then with
the word itself, using the lower bound on $h_v$. The squared triangle inequality
lets us return to the full vectors. For $qt<1$ use $\norm{y_i}\le q$. Projecting
onto the orthogonal complement of the constant tuples gives
\[
 \bar V\le 2\E\ave_i\norm{y_i-u_i}^2+
 2\E(\ave_i\norm{u_i}^2-\norm U^2),
\]
which proves~\eqref{variance}. Direct integration of $q\min(z,q)$ yields
\[
 \int qg(q)\,d\nu=
 \frac{\eps(W_y-W_P)+\be g(1)}{2(\be-1)} .
\]
By the entropy chain rule, $|g(1)|\le8/t$. Subtract the atom
\emph{before} dividing by $\eps$. The continuous part of the integral
equals $\eps(W_y-W_P+\be g(1))/(2(\be-1))$ and is bounded below
by $-4\delta_t\kappa_0/(1-\eps)$. Hence $W_y-W_P\ge-16\delta_t$.
Integrating~\eqref{variance} now gives~\eqref{chain}.

To prove~\eqref{mean}, observe that $\E\norm U^2\le D^2+4q\delta_t$ by the
squared norm comparison for functions of the concatenation, since clipping
can only decrease the full second moment. We also have
\[
 \E\ave_i\norm{y_i-u_i}^2\le8q(g+16\delta_t),\qquad
 g(q)\le\ave_i\E(z_i-q)_++8/t
\]
by the estimates above and the entropy chain rule. Apply the squared
triangle inequality with coefficients $1+\rho,1+1/\rho$ and take
the minimum of the resulting bound and $q^2$. Integrate using
$\int q(z-q)_+\,d\nu=\eps z^\be/(2(\be-1))$ and $\int\min(q,D)^2\,d\nu\le D^\be$,
the latter valid even for $D>1$. The small coefficient $\eps$ of $W_y$
will allow the output entropy to approach one.
\end{proof}

\section{Constructing authentication rows from ordered groups}\label{sec:group}
We derive finite interleavings from continuous expansion and find them by
a stabilizing search. The elementary alternative in Section~\ref{sec:operator}
gives error $2^{-n/2^{O((\log\log n)^2)}}$ at $A=L$. The fixed power in
\eqref{uniform} uses a bounded list of matchings.

\subsection{Increasing partial matchings}
We seek a polynomial-time construction of at most $C_0$ increasing partial matchings
between two ordered copies of $[M]$, for an absolute integer $C_0\ge2$. After identifying
corresponding positions, we require that every family of vectors satisfy
\begin{equation}\label{expander}
 \sum_{(i,j)\ {\rm edges}}\norm{z_i-z_j}^2
 \ge C_0^{-1}\sum_i\norm{z_i-\bar z}^2.
\end{equation}
\paragraph{Expansion input.}
We use the expansion theorem of Bourgain and Yehudayoff~\cite{BY}, announced
at STOC~\cite{BYstoc}. In the authors' version, Theorem~0 and its finite
consequence appear on pp.~1--2. See also Lemma~1.1, the construction and
Theorem~1.2 on pp.~3--5. The expanding family consists of the increasing
fractional linear maps induced by a finite set of rational matrices near
the identity and their inverses, together with two translations and the
identity. Restrict both inputs and outputs to $[0,1]$. For every measurable
set of measure at most $1/2$, the union of its images has measure at least
$1+h_0$ times that of the set, for an absolute $h_0>0$.

Partition $[0,1]$ into $M$ equal cells. For each map, intersect a source
cell with the domain and join it to each target cell that overlaps the image
in positive length. Endpoints have measure zero. Applying expansion to a
union of cells gives at least $(1+h_0)|S|$ neighbors whenever $|S|\le M/2$.
The maps and their inverses have bounded derivatives on the relevant
intervals, so for each map the degrees on both sides are bounded by an
absolute constant $\Delta_0$. Monotonicity rules out crossings between
edges with distinct endpoints. Remove duplicates deterministically and
greedily color the edges of each map using at most $2\Delta_0-1$ colors.
Each color class is a strictly increasing partial matching. All endpoint
comparisons are rational and take polynomial time in $M$.

Identify corresponding positions in the two copies. At least $h_0|S|$ directed edges
leave $S$. Let $D_0$ bound the total degree, counting both ends. For any nonnegative
scalar function supported on at most half the positions, integrate the cut inequality
over the level sets of $z_i^2$ and apply Cauchy--Schwarz to get
\[
 h_0\sum_i z_i^2\le\sum_{(i,j)}|z_i^2-z_j^2|
 \le\Big(2D_0\sum_i z_i^2\sum_{(i,j)}(z_i-z_j)^2\Big)^{1/2}.
\]
Apply this inequality to the positive and negative parts of the deviation
from a median. Their combined edge energy is at most the original energy,
and the mean minimizes the sum of squared deviations. Summing over real
coordinates gives the claim if $C_0$ is at least the number of colors
and at least $2D_0/h_0^2$. Enlarging the constant to cover small sizes
proves~\eqref{expander} uniformly in the input length.

\paragraph{Finite search and stabilization.}
The algorithm need not know the expansion constants. Enumerate,
in order of description length, finite lists of rational partial
fractional linear maps together with an integer $C_0\ge2$, using
at most $\lfloor\log n\rfloor$ bits. Reject invalid intervals and
poles. Construct the matchings as above and check their number
and monotonicity. Test~\eqref{expander} for every dyadic $M\le2n$
by checking positive semidefiniteness of the edge Laplacian minus
$(I-\mathbf1\mathbf1^{\mathsf T}/M)/C_0$. Exact rational elimination takes
polynomial bit time. Use the first description passing all tests, or the
small-length convention below if none passes. The construction above gives
a fixed description that passes at every size. Each earlier description
that fails at some tested size is eventually excluded, so the choice
stabilizes. The same algorithm works for every $A$.

\subsection{Interleaving two ordered lists}
Each child has $2M$ groups of $t$ bits. Pair adjacent groups to form packets.
Choose uniformly from the list of matchings augmented by one identity matching.
In each gap between matches, including the initial and final gaps, list the
unmatched packets in order, left child before right child. Interleave each
matched pair of packets as $L_1,R_1,L_2,R_2$. Now partition the list into
consecutive groups of four. A match may start halfway through a group of four,
but each corresponding left-right pair stays together. In the identity matching
all four stay together. Both child orders are preserved.

Let the original vectors $x_i$ have mean $\bar x$ and mean squared norm
$W$. Write $D_g(x)$ for the average squared distance of a vector from
the mean of its new group of four. We claim that
\begin{equation}\label{group}
 \E_g D_g(x)\ge c_0(W-\norm{\bar x}^2),\qquad
 c_0=1/(2^{12}C_0^3).
\end{equation}
Let $z_i$ be the mean of the four vectors in position $i$ under the identity matching.
The original variance is $D_{\rm id}$ plus the variance of $z_i$. For each edge
use the path $z_i,L_{1,i},R_{1,j},z_j$. The squared distance between its endpoints
is at most three times the sum of the squared edge lengths. Summed over all edges,
each outer term contributes at most $4MC_0D_{\rm id}$. In a given matching the
middle terms sum to at most $8MD_g$ since the two vectors share a new group mean.
Thus~\eqref{expander} bounds the variance of $z_i$ by $24C_0^2D_{\rm id}+24C_0\sum_g D_g$.
Averaging over the matchings proves~\eqref{group}.

Now regard $x_i$ as functions of $q$ in the vector-valued space $L^2(\nu)$. Each vector
is conditioned on the preceding groups of its child and on a common register. Interleaving
adds the preceding groups of the other child to the conditioning. Write $y_i$ for the
resulting vectors, $W'$ for their mean squared norm and $W_P$ for the mean $\be$-moment
of the parent groups given the preceding groups of four. Use the cost of
added conditioning in \eqref{hardy} and the integrated within-group
variance in \eqref{chain} to obtain
\begin{equation}\label{drop}
 \begin{aligned}
 W-W'&\ge-2\delta_t,\qquad W'-W_P\ge-16\delta_t,\\
 D_g(x)&\le2\ave_i\norm{x_i-y_i}^2+2D_g(y)
 \le (2^{12}/\eps)(W-W_P+2^{12}\delta_t).
 \end{aligned}
\end{equation}
Indeed, the preceding groups of four together with the earlier members of the
current group give precisely the conditioning in $y_i$.

For an initial entropy rate $0<d_0\le1/2$ set
\[
 \begin{aligned}
 u&=\lceil\log(1/d_0)\rceil+100+\lceil\log(1/c_0)\rceil,&
 t_0&=2^{40u},&\eta&=2^{-10u},\\
 c&=c_0\,2^{-240},&a&=2^{-100}c,&J_0&=\lceil4u/a\rceil .
 \end{aligned}
\]
Suppose the full normalized log vector of each
child has squared norm at most $D^2$. By convexity and the mean-vector
estimate \eqref{mean} with $\rho=2^{-100}$, we have
$\norm{\bar x}^2\le(1+2^{-100})D^\be+2^{-116}W+2^{113}\delta_t$.
For $t\ge t_0$ we deduce the recurrence
\begin{equation}\label{rec}
 \E_g W_P\le(1-c)W+c(1+2^{-96})D^\be+2^{-120}c d_0^2 .
\end{equation}
Indeed,~\eqref{group} and~\eqref{drop} first give a coefficient of $c_0\eps/2^{12}=16c$
on the variance. By nonnegativity we may reduce it to $2c$. Substituting the bound on the
mean then allows a coefficient of $c$ on $W-(1+2^{-96})D^\be$ whenever this difference
is nonnegative. In the other case use $W_P\le W+18\delta_t$ directly. The error terms
are absorbed since $2^{120}\delta_{t_0}\le2^{-120}cd_0^2$.

\subsection{A short list on a block}\label{sec:list}
Pad an $R$-bit block to the least power of two $R_0\ge R$ and recursively
bisect it to depth $J_0$. For each node enumerate the following plans on its
subtree. At the leaves take consecutive groups of $t_0$ bits. At each height
use a single matching for all nodes at that height. After merging, a node at
depth $j$ and remaining height $h=J_0-j$ contains $R_0/(2^jt_0 4^h)$ groups.
For each plan apply the same one-bit hash to every group at the top of the
subtree, enumerating the first list of Section~\ref{sec:onelists}. Split the
resulting string into consecutive $m$-bit rows, where $m$ is a power of two at
most $R/(t_0 4^{J_0})$. This ensures the required divisibilities. In particular,
each child has an even number of groups at every merge. If a parent receives
$4M$ groups from its children, each child contributes $2M$ groups and the merge
produces $M$ groups. The total number of rows is at most
\begin{equation}\label{listcount}
 (R/m)\,2^{O(J_0+u)}.
\end{equation}
Indeed, there are fewer than $2^{J_0+1}$ nodes, at most $(C_0+1)^{J_0}$
plans per node, at most $2^{2(402+40u+2J_0)}$ pairs of field
elements per plan and fewer than $2R/m$ segments per output. The
entire list is independent of the block contents.

\begin{lemma}[Spectral mass in a row]\label{lem:list}
Fix $0<d_0\le1/2$ and use the preceding dyadic row construction
with $R_0=2^{\lceil\log R\rceil}$, its parameters $t_0,J_0,\eta$,
and a dyadic $m\le R/(t_0 4^{J_0})$. Let $\gamma=2^{-14}$.
Suppose positive matrices $A_w$ on a
$q$-dimensional space, indexed by $R$-bit words, satisfy
\begin{equation}\label{caps}
 \sum_w A_w\le 2I/q,\quad A_w\le2^{-d_0R_0}I/q,\quad
 2^{-m/2^{80}}\le M=\sum_w\tr A_w\le1.
\end{equation}
Assume
\[
 \begin{aligned}
 m+(J_0+1)\log(1/\eta)+3&\le2^{-100}d_0R_0/2^{J_0},\\
 (J_0+1)\log(1/\eta)+3&\le2^{-100}m.
 \end{aligned}
\]
For some row, sum the original matrices in bins of its value. Their
total mass at eigenvalues at most $2^{-m+\gamma m}/q$ is at least
$\eta^{J_0+1}M$. Fixed XOR translations of the rows are permitted.
\end{lemma}
\begin{proof}
Use Section~\ref{sec:rowtool} with $M_{\rm mass}=M$, $\delta=\eta$ and
$d_j=d_0(1+a)^j$. At depth $j$ examine \emph{all} proper descendants.
Move to any descendant of depth $k$ and length $s$ whose marginal
word blocks have mass at least $\eta$ at eigenvalues $\le2^{-d_ks}/q$
in ordinary trace, retaining this part. For length $N$ at depth $j$
the register and word caps are $2^\chi I/q$ and $2^{\chi-d_jN}I/q$,
with $\chi=\log(2/M_{\rm mass})+J_0\log(1/\eta)$. By the size hypotheses
$\chi\le2^{-78}m$ and $\chi/s\le2^{-100}d_0$ for every descendant. Summing
bounds on the word blocks rules out a visit to a node with $d_j\ge2$. Since
$d_{J_0}\ge d_0\exp(2u)\ge2$, the process stops before depth $J_0$.

At the stopping node, consider any descendant of depth
$k>j$ and length $s$. The conditional information of its
entire word given the register satisfies
\begin{equation}\label{desc}
 \E Z^2/s^2\le d_k^2(1+2^{-85}).
\end{equation}
Except on a set of probability at most $\eta$, the stopping rule and the
register bound give $Z\le d_ks+\chi$. On the exceptional set, the positive part
contributes at most $2\eta s^2+10$ to the second moment, since $Z_+\le s+(Z-s)_+$.
The negative part contributes at most five by the tail estimate. Now
use $s\ge t_0$ and the definitions of $\eta,\chi$.

Choose a plan from the leaves up, independently at each height. Reordering the groups
within a child leaves the full log norm of its entire word unchanged. Thus~\eqref{desc}
allows us to take $D=(1+2^{-85})^{1/2}d_{k+1}$ in~\eqref{rec} at depth $k$. Linearity
of expectation allows the same matching at each node of a given height. Starting
with moment at most one and writing $h=J_0-j$, we obtain
\begin{equation}\label{top}
 \begin{aligned}
 \E W_{\rm top}
 &\le4(1-c)^h+2^{-120}d_0^2+
 (1+2^{-84})d_j^\be\sum_{i=1}^h c(1-c)^{i-1}(1+a)^{2i}\\
 &\le(1+2^{-82})d_j^\be .
 \end{aligned}
\end{equation}
Here $(1+a)^h\ge d_{J_0}/2$ implies $h\ge u/a$, and the infinite
geometric sum is $c(1+a)^2/(1-(1-c)(1+a)^2)\le1+8a/c$.

Fix a plan attaining this bound. Choose a top group uniformly, denote its
length by $t$ and condition on the preceding groups and the register. The
bound on each word block gives joint entropy at least $\log q+d_jN-\chi$
at this node. The register entropy is at most $\log q$, so the chain
rule gives $\E z\ge d_j-\chi/N-4/t\ge(1-2^{-98})d_j$. For $v\ge0$ the
function $v^\be$ lies above its tangent at one. The gap is at least
$1/8$ for $v\le1/2$ since the second derivative exceeds one on $(0,1]$.
Apply the tangent bound to $v=z/d_j$ in~\eqref{top}. Since $d_j<2$, the
average probability of $Z<d_jt/2$ is at most $2^{-76}$.

Apply Section~\ref{sec:rowtool} with $\theta=d_jt/2$, no prior
projection and the first list. Since $d_0t/2\ge512$, we have
\[
 z_*\le 2\sqrt{2^{-76}}+
 \sqrt{2(4\,2^{-d_0t/2}+2^{-400})}\le3\cdot2^{-38}.
\]
Thus $z_*+4\sqrt{z_*}<2^{-16}=\gamma/4$. Averaging over the common
hash and disjoint segments gives the required row entropy. Since
$1+\eta m+\chi<3\gamma m/4$, the original-bin argument with $J_*=J_0$
gives light mass at least $\eta^{J_0+1}M$.
\end{proof}

\section{Spatial parameters and polynomial extraction}\label{sec:outer}
\subsection{Parameters for the two spatial constructions}
Write $\pow x$ for the largest power of two at most $x$. In both
constructions take $\ell=n-\lfloor n/A\rfloor$ and first select
the matching description as in Section~\ref{sec:group}. The
following table gives the two choices of scale.
\[
 \begin{array}{c|cc}
 &G&s\\ \hline
 \text{Theorem~\ref{thm:uniform}}&(A+Z_*)^2&\pow{d/(2^{40}L)}\\
 \text{Theorem~\ref{thm:bounded}}&(A+C_0)^2&d/2^{100}
 \end{array}
\]
Choose $G$ from the table. The first line below then determines $d_0$ and hence
the constants in Section~\ref{sec:group}. In the second line, compute $s$ from
$d$ using the table before setting the prefix length.
\[
 \begin{aligned}
 Q&=\lfloor n/(2^{1024}G^3)\rfloor,& R&=\pow{Q/8},&
 \alpha&=1/(2^{1054}G^4),&d_0&=\alpha/4,\\
 m&=\pow{R/(2^{10J_0}t_0)},& r&=m/128,&d&=m/2^{14},&p&=s/2^{12}.
 \end{aligned}
\]
Here $Q$ is the report budget, $R$ the block length, $d$ the length of
the stored seed and $s$ the short seed length. Divide the $(\ell+5m)$-bit
base key into $R$-bit blocks and pad the last block with zeros. Apply
every row of Lemma~\ref{lem:list} to each block, for a total of $D$
rows. Order them by block, node, plan, hash and segment, visiting left
children first and breaking ties lexicographically. Set
\[
 b=\pow{\min(\alpha m/2^{12},\alpha n/(64D))},\qquad
 k=\ell+7m+Db,\qquad \ell_C=\ell+2m+Db .
\]
To check the size hypotheses of the lemma for large block lengths, note that
$u=1168+\lceil\log(G^4)\rceil+\lceil\log(C_0^3)\rceil$, $J_0=2^{354}C_0^3u$
and $R\ge Q/16\ge n/(2^{1029}G^3)$. The division defining $m$ is eventually
exact and gives $\log(R/m)=10J_0+40u$. Thus the ratio of the block
length to the row length absorbs the factor $2^{J_0+100}/d_0$, and $m$
eventually dominates $(J_0+1)10u+3$. It follows that
\begin{equation}\label{lengths}
 n/m,\ D,\ n/b\ \le 2^{O(u)}.
\end{equation}
For $D$, multiply~\eqref{listcount} by the number of blocks, at most
$1+n/R$. For $n/b$, take twice the larger of $2^{12}n/(\alpha m)$
and $64D/\alpha$. In the first family, uniformly for $8\le A\le L$,
these ratios are bounded by fixed powers of $G$ up to absolute
factors, and $2^{66}Ln/m\le n/p<2^{67}Ln/m$. In the second family
$J_0,D$ are bounded in terms of $A$ alone, and $Q,R,m,d,s,p,b$ are all
$\Theta_A(n)$. In both families $\log n=o(\min(p,b))$.

Check integrality, divisibility, fields and space (including the suffix)
before allocation, comparing exponents before forming large powers. The
fallback in Section~\ref{sec:algorithm} guarantees correctness alone.
Since $C_0\ge2$ and $u\ge1168$, $10J_0>2^{370}$, so $m\ge1$ already
requires $\log n>2^{370}$. The estimates above and the suffix bound below
ensure only finitely many lengths need the fallback. By \eqref{lengths}
list generation, evaluation, field arithmetic and binary transposition
take polynomial bit time. Searches use only fields of polynomial order.

\subsection{The spatial key guarantee}\label{sec:key}
\begin{proposition}[Spatial short reports]\label{prop:report}
For all sufficiently large $n$, consider the instrument experiment
of Section~\ref{sec:interface} on finite spatial systems, with
arbitrary local instruments and the full right workspace $E_0$.
For the first parameter choice use \eqref{treekey} and allow any
shared state. For the second use \eqref{sixkey} under the resource
hypothesis of Theorem~\ref{thm:bounded}. Then for every fixed
$Q$-bit report, \eqref{report} holds with $\ein=2^{-p/4}$.
The pointwise fiber bound \eqref{fiber} holds for both maps, and the
protocol for $S'$ including the flags has $q_*\le d/2^{20}$.
\end{proposition}
We first prove the common suffix and fiber estimates. The two seed
proofs use the same initialization and final transfer of
Section~\ref{sec:advice}, with different costs. The pre-report column
bounds the entropy deficit of either input, including the transcript.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Seed proof & Initial $j$ & Pre-report deficit & Error $u_S$\\
\midrule
\S\ref{sec:tree} & $256s$ & $32p+8p+2+2^{13}s(2+\log(8p))$ & $\mathrm{poly}(p)\ezero$\\
\S\ref{sec:bounded} & $s$ & $32p+8p+2+6\Maddr+63H+32s$ & $15\ezero$\\
\bottomrule
\end{tabular}
\end{center}
Here $\Maddr,H$ in the second row are defined in Section~\ref{sec:query}.

\subsection{Polynomial evaluations and seed growth}\label{sec:poly}
Let the seed length $a$ and output length $j\ge a$ be powers of two.
Define $\Ext_j(w,z)=P_w(z)$ in the $j$-bit field, embedding $z$ by zero
extension. Suppose the $N$-bit source has min-entropy at least $N-f$
given a quantum register and put $l=\lfloor N/(2j)\rfloor\ge1$. For an
independent uniform seed, the trace distance of the output from uniform
given both the register and the seed is at most
\begin{equation}\label{short}
 (2l)2^{f/(2l)-a/2}.
\end{equation}
For comparison, Cheng and Wu~\cite[proof of Theorem~6.4, (6.5)--(6.8)]{CW}
obtain $2^{f/(2l)}\sqrt{3l/2^a}$ for $2^a\ge l$ when their inner map
returns its seed and ignores a dummy input. We prove \eqref{short} directly.

Fix a joint test. At each seed subtract from every effect its average over a
uniform output. The centered effects are Hermitian contractions. Let $B_x$ be
their average over seeds at the corresponding evaluations of $x$. For uniform $x$,
any set of at most $2l$ distinct evaluations is independent and uniform by the
Vandermonde minor on the initial coefficients. In the expansion of $\E_x B_x^{2l}$,
an ordered tuple with a singleton contributes zero, since we can average the
singleton factor in place. Every remaining tuple uses at most $l$ distinct
seeds. Encoding the partition and its labels gives at most $(2l)^{2l}2^{al}$
such tuples, so the moment has norm at most $(2l)^{2l}2^{-al}$. For the actual
blocks $D_x$, Jensen's inequality in the spectral decomposition bounds the
absolute bias raised to the power $2l$ by $\sum_x\tr D_x B_x^{2l}$. Substituting
$D_x\le2^{f-N}R$ proves~\eqref{short}. If $f\le la/2$ and $a\ge s$, the error is
at most $2^{-s/5}$ for all sufficiently large block lengths.

\paragraph{The final map.}
We construct $\Lin$ for sources of entropy deficit at most $2Q$. Start with
an independent uniform $s$-bit seed. While the current seed length satisfies
$a<8Q$, read the next $256Q$ input bits and use $\Ext_{2a}$ to double the
seed length. Each block has deficit at most $2Q$ even given all other input
bits and the original register. Indeed, tensor the domination witness with
the uniform state on all other bits. Here $\lfloor256Q/(4a)\rfloor a/2\ge2Q$.
At each step retain the unused suffix, the original public seed and the
register, discarding the previous derived seed. The first call is strong
in the public seed. Before each later call replace the current seed by
an independent uniform seed and apply~\eqref{short} to the unchanged
suffix marginal. The errors add by contraction.

Put $k_0=\max(0,\lceil\log(8Q/s)\rceil)$ and $h=s2^{k_0}\in[8Q,16Q)$. Given
the resulting $h$-bit seed $z$, read $k$ bits $x$ and then $h$ bits $y$
from the suffix. Output $x+M_z y$, where the binary transpose is defined
by $M_z^{\mathsf T}v=zP_v(z)$ in the fixed $h$-bit field coordinates.
Each map has full rank. For uniform $z$, any fixed nonzero frequency
lies in the row space with probability at most $n2^{-h}$. Indeed, it must
have the form $(v,zP_v(z),0)$ with $v\ne0$, and the factor $z$ makes the
polynomial nonconstant. The basis need not be self-dual.

For a suffix of length $N'$ write $G_0=\sum_xD_x$ for its register marginal,
indexing the blocks by the entire suffix. Equip Hermitian blocks with the
squared norm $\tr BG_0^{-1/2}BG_0^{-1/2}$. As in~\eqref{eq:hash}, the sum of
the squared block norms is at most $2^{2Q-N'}$. By Parseval the unnormalized
Walsh coefficients have total squared norm at most $2^{2Q}$. For a fixed
seed the nonconstant output coefficients are precisely the input coefficients
indexed by nonzero vectors in the row space. The trace bound in~\eqref{eq:hash},
Cauchy--Schwarz and Parseval on the output now give average distance at most
$\tfrac12\sqrt{n2^{2Q-h}}$. Including the errors from seed doubling gives
strong error at most $2^{-s/6}$. For each fixed initial seed the consumed
prefix determines the final matrix. On a uniform input, the $k$ free bits
then make the output uniform. A union bound over the $2^s$ initial seeds
gives~\eqref{fiber} even when the seed depends on the input.

\paragraph{Space for the suffix.}
We must verify $256Qk_0+k+h\le n$ and $d+\ell_C\le n$. In the uniform
family $k_0=O(1+\log G+Z_*)$ and $A(1+\log G+Z_*)/G^3$ tends to zero
uniformly in $A$. Thus both $256Qk_0+16Q$ and $7m+Db$ are $o(n/A)$. In the
bounded family put $v=\lceil\log(A+C_0)\rceil$. We have $u\le1200+12v$ and
$J_0\le2^{356+3v}u$. Together with $Q/R\le16$ these bounds give
\[
 k_0\le10J_0+40u+122,\qquad A(256k_0+16)<2^{1020}G^3 .
\]
Indeed, $s=m/2^{114}$, $A\le2^v$, $G\ge2^{2v-2}$, $v\ge4$ and
$1200+12v\le2^{12+v}$. It follows that $256Qk_0+16Q<n/(16A)$. We
also have $7m+Db<n/(16A)$ since $m\le Q/8$ and $Db\le\alpha n/64$.
The remaining slack covers the rounding in $\ell$.

\paragraph{Common independent-seed and initial errors.}
Take $\ezero=2^{-s/16}$. For $a\ge s$ and $f\le la/2$ the short
map has $\Delta$-error at most $2^{-s/5}$ by \eqref{short}. For
$\Lin$ at deficit $2Q$ we obtained $2^{-s/6}$. Both give $\dpur$
at most $\sqrt{2\cdot2^{-s/6}}\le\ezero$. Use the first estimate
as $\eta_{\rm init}$ in \eqref{eq:init}. Since $p=s/4096$, the
first word has error at most $\sqrt{2\cdot2^{32p-s/5}}\le\ezero$
for either choice of $j$ and all sufficiently large lengths.

\section{A binary advice tree with one pool per level}\label{sec:tree}
Sending a fresh seed for each advice bit would exceed the
communication budget. Instead, Alice computes all rows at a given
height from a single pool. To justify this reuse, we analyze
one row marginal at a time. The proof may order the temporary
transmissions differently for different rows.

\subsection{The tree and the invariant}

Use $j=256s$ at initialization in Section~\ref{sec:advice}. For the uniform
family replace each bit $g$ of $\ad$ by the pair $(g,1-g)$ to obtain $8p$
leaf labels. Rows and pools both have length $256s$. Initialize the pool as
$U=\Ext_{256s}(Y,\pref_s Z)$ and compute the leaves by
\[
 \begin{aligned}
 V&=\Ext_s(X,\pref_s U),& T_0&=\Ext_s(U,V),\\
 B&=\Ext_s(X,T_0),& T_1&=\Ext_s(U,B),&
 \mathrm{leaf}(g)&=\Ext_{256s}(X,T_g).
 \end{aligned}
\]
At each of the next $\log(8p)$ levels, merge consecutive pairs of
rows $A,B$ using the current pool according to
\[
 D=\Ext_s(U,\pref_s A),\quad E=\Ext_s(B,D),\quad T=\Ext_s(U,E),
 \quad \mathrm{row}=\Ext_{256s}(X,T).
\]
After each level except the last, update the common pool by setting
$V=\Ext_s(X,\pref_s U)$ and $U_{\rm next}=\Ext_{256s}(Y,V)$.
From the final row $Z_f$ derive the key by
\begin{equation}\label{treekey}
 S=\Ext_s(Y,\pref_s Z_f),\qquad \keymap(X,Y)=\Lin(X,S).
\end{equation}
Once Alice has the pool for a level she can compute all its rows locally.
Thus the $O(p)$ row computations require only $O(s(1+\log p))$ bits of
communication to compute and transmit $S$ on any input pair.

\paragraph{The invariant.}
Alice sends $\pref_s Z$ and Bob computes $U$. Alice then sends $\pref_s Z'$ so that
Bob can compute $U'$. By~\eqref{pass} the initial pool $U$ has error at most $3\ezero$
given Alice's system. On $F=1$ we omit the primed steps. On $F=0$ the retained
transcripts have distinct advice strings, so doubling gives a position with honest
and primed labels $(1,0)$. Designate this leaf and all its ancestors. At each level we
maintain the following three conditions, each up to error $u_*$.
\begin{enumerate}
\item $U$ is uniform given Alice's system.
\item Each honest incoming row is individually uniform given Bob's system.
\item On $F=0$ the designated incoming row is uniform given Bob's system even
when Bob holds a copy of the corresponding primed row.
\end{enumerate}
At the leaves we need only the first condition on entry. The extra copy in the third condition
is used to test a marginal and never enters the common protocol.

The row conditions come from the non-malleable independence preserving
merger of Chattopadhyay and Li~\cite{CLmerger}. Li~\cite[Definition~4.1
and Theorem~4.2]{LiMerger} uses a seed pair independent of both matrices.
Here Bob keeps a quantum register and one pool serves the level. The
invariant controls individual row marginals, which we must recover
after each temporary exchange.

\paragraph{Common update and recovery of the marginal.}
Bob sends $\pref_s U$ for Alice to compute $V$, then the rest of $U$ and
all of $U'$. Alice sends $V$, Bob computes the next pool and only then
does Alice send $V'$. Two applications of \eqref{pass} give pool error
$4u_*+3\ezero$.

Once both pools have been sent, Alice's retained labels, earlier data
and pools determine every temporary message for a row. Tracing out Alice
removes cross terms between labels, leaving fixed copies within each
block. Bob can use fresh reversible work registers and discard these
copies to recover the common marginal, keeping the designated partner.
This would fail for further private data at Bob, hence the separate
pool estimate.

\subsection{Order of transmission at the leaves}
Bob sends the honest pool prefix and then the primed prefix. Alice
computes $V,V'$ and sends $V$. Bob computes $T_0$. Continue as follows,
finishing the pool transmissions after Alice computes the leaf.
\begin{center}
\begin{tabular}{@{}lp{.75\linewidth}@{}}
\toprule
Leaf & Order after $T_0$\\
\midrule
Ordinary & For bit one Bob sends $T_0$, Alice computes and sends $B$,
and Bob computes $T_1$. For either bit Alice sends $V'$ after Bob
computes $T_g$ and before he sends it.\\
Designated & Alice sends $V'$ and Bob computes $T'_0$. He sends $T_0$
for Alice to compute $B$, then $T'_0$ for her to compute the primed
zero leaf before he receives $B$. Bob receives $B$ and computes $T_1$.
Alice sends that primed leaf before receiving $T_1$.\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Order of transmission at a merge}
Bob sends both pool prefixes. Alice computes $V,V'$ but holds them
back. Write $A_s=\pref_s A$ and $A'_s=\pref_s A'$.
\begin{center}
\begin{tabular}{@{}lp{.74\linewidth}@{}}
\toprule
Merge & Order up to the computation of $T$\\
\midrule
Ordinary & Alice sends $A_s$. Bob computes and sends $D$.
Alice computes and sends $E$. Bob computes $T$.\\
Left designated & Alice sends $A'_s$ alone, discarding the rest of
the extra copy for this marginal. Bob computes and sends $D'$ before
receiving $A_s$, then computes $D$. Alice sends $E'$ computed from
$B',D'$ before receiving $D$. Bob sends $T'$ before receiving $E$
and then computes $T$.\\
Right designated & Alice sends $A_s$. Bob computes $D$ before Alice
sends $A'_s,B'$. He computes $D',E',T'$ locally, sends $D$ and then
$T'$ before receiving $E$, and computes $T$.\\
\bottomrule
\end{tabular}
\end{center}
Thus in the left case Bob has $E'$ at the transfer producing $E$.
In all cases Alice sends $V,V'$ and, if designated, the primed merged
row before receiving $T$. She computes the row and Bob finishes sending
the pools.

For the right child only the entropy of $B$ just before Bob sends $D$
may use an early copy of $B'$. The invariant allows this copy at entry.
Leave it idle, charging $2s$ for the two prefixes. The intervening maps
preserve Alice's classical controls, so tracing her out gives the same
blocks as copying late. The estimate for $D$ uses the actual later
transmission and never assumes $A$ uniform given $B'$.

\subsection{Entropy loss and accumulated error}
For either input the table in Section~\ref{sec:key} charges the initial
transcript, both pools per level and temporary messages for one row. Since
$\log(8p)\le L+3$ and $s\le d/(2^{40}L)$,
\[
 32p+8p+2+2^{13}s(2+\log(8p))\le2^{-20}d .
\]
This also covers the shorter protocol for $S'$. At $N=n,d$ and $j\le256s$
we have $l\ge N/(1024s)$ in \eqref{short}. A pool used at $j=s$ has
$l=128$ and loses at most $8s$ bits to Alice, including both prefixes
and $D,D',T'$ or the corresponding leaf messages. Before Bob sends $D$,
$B$ loses at most $4s$ bits, with the designated $B'$ already accounted
for at entry. For each outgoing message extend the smooth comparison
as in Section~\ref{sec:factors}, dephase and charge its length. On each
return apply the conditioning party's channel to both marginals. The
distance stays at most $u_*$ by contraction, without fixing an output.

Along the path from any leaf to the root we apply~\eqref{pass} at most eight
times per level. Each application increases the maximum error $w$ to at most
$4w+\ezero$. Thus $2^{20}(u_*+\ezero)$ suffices at the next level. Starting
from $3\ezero$, the error at the root is at most a polynomial in $p$ times
$\ezero$. On $F=0$ Alice sends the primed final prefix. Bob computes
and sends $S'$ before receiving the honest prefix. Thus $u_S$ is
at most twice the root error plus $\ezero$. After the report the
deficit of $X$ is at most $2Q$. The final transfer in
Section~\ref{sec:advice} gives \eqref{report} with $\ein=2^{-p/4}$
since $p=s/4096$ and $\log n=o(p)$. The shorter deterministic protocol
has $q_*\le2^{-20}d$. This establishes the uniform row of the table
in Section~\ref{sec:key}.

\section{Six addresses and a reindexing bound}\label{sec:query}
Fix $A$ and use the second regime in Section~\ref{sec:outer}. The right
seed selects six addresses in the left input. The sixth uses the third
as a variable slope. If reindexing never decreases pair rank, address
coincidences force a common set for many slopes and ultimately a field
automorphism.

\subsection{Encoding the advice}
In this section and the next we use the local notation
{\small
\[
 \Maddr=2^{40}s,\qquad q=2^\Maddr,\qquad H=64\Maddr,\qquad
 (w_1,\ldots,w_6)=(32,16,8,4,2,1),\qquad\delta=2^{-28}.
\]
}
Embed $\Maddr$-bit addresses in $\F_{2^H}$ by extending their coordinate vectors. For each
advice string $\ad$ from Section~\ref{sec:advice}, we need an element $c(\ad)\in\F_q$
whose Frobenius orbit is disjoint from those of all other labels. The conjugates of
the trace-one tower element $\theta$ of degree $\Maddr$ form a normal basis. Indeed, for the
squaring map $B$ we have $(B+I)^\Maddr=0$ and $(B+I)^{\Maddr-1}\theta=\sum_{i=0}^{\Maddr-1}B^i\theta=1$
since $\Maddr$ is a power of two. In any nontrivial linear dependence among the vectors
$(B+I)^i\theta$, $0\le i<\Maddr$, apply the power that brings the lowest nonzero
term to the last vector. All higher terms vanish, a contradiction. A triangular
change of basis gives the claim for the conjugates.

In this normal basis, encode the advice by writing $1110$, followed by $0b$ for each
successive bit $b$ of $\ad$, and then padding with zeros to length $\Maddr$. There is
room since $5+8p\le \Maddr$. Squaring cyclically shifts the coordinates. The unique cyclic
run of three ones forces any shift matching two encodings to align their initial
positions. The orbits are therefore disjoint and exclude zero and one, whose coordinate
vectors are constant. Basis conversion takes polynomial time.

Read $t=(i,j,\kappa)$ from the $3\Maddr$ bits of $Y$ immediately following
$\pref_sY$. Define the ordered tuple of addresses by
\begin{equation}\label{addr}
 f_c(t)=(i,j,\kappa,i+j,i+cj,i+\kappa j).
\end{equation}
Interpret the first $252H$ bits $x$ of $X$ as $63$ polynomials of degree
at most three, each specified by four $H$-bit coefficients. The lengths fit
since $s+3\Maddr<d$ and $252H<n$. Assign position $l$ its own $w_l$ polynomials.
Let $U=L_{c,t}x$ be the ordered string of $63H$ bits obtained by evaluating
each polynomial at its assigned address. For a fixed label and queries
$t_1,\ldots,t_a$ the resulting stacked binary matrix has rank
\begin{equation}\label{rank}
 H\sum_{l=1}^6 w_l\min\bigl(4,|\{f_c(t_i)_l:1\le i\le a\}|\bigr).
\end{equation}
Indeed, distinct evaluation points give Vandermonde minors for each polynomial. Restrict scalars to
the binary field and sum the ranks over the disjoint coefficient blocks. For two queries the rank falls
short of $126H$ by $H$ times the total weight of the coincident addresses.

Use $j=s$ for the initialization in Section~\ref{sec:advice}. On both the
original and the tampered inputs, compute the key by
\begin{equation}\label{sixkey}
 \begin{aligned}
 Z&=\Ext_s(X,\pref_sY),& T&=\Ext_{8s}(Y,Z)=(a_0,b_0),\\
 V&=\pref_s(b_0 P_U(a_0)),& S&=\Ext_s(Y,V),\qquad
 \keymap(X,Y)=\Lin(X,S).
 \end{aligned}
\end{equation}
Each of the two field elements in $T$ has $4s$ bits. Only the short hash $V$ of
the long answer enters the next extraction. We will bound the entropy of $U$ from
below even when the conditioning laboratory holds $U'$.

\subsection{Reindexing the queries over a product of fields}
\begin{lemma}[Reindexing]\label{lem:reindex}
Suppose $c,c'$ come from different advice strings. Consider a set of
pairs $(t,u)$ of honest and changed queries, with at most one $u$
per $t$. For each two distinct members suppose the honest stacked
rank is at most the changed stacked rank. For all sufficiently large
$q$ the set has size less than $q^{3-\delta}$.
\end{lemma}
\begin{proof}
\emph{Selection of fibers.}
If two queries have the same $u$, their tampered rank is $63H$. Distinct
honest queries $t$ have rank at least $64H$ since their first three
addresses determine $t$. Thus $t\mapsto u$ is injective. A coincidence
at tampered position $l$ forces an honest coincidence at some position
$\le l$. Otherwise the total weight of the honest coincidences would be at
most $\sum_{i>l}w_i=w_l-1$, contradicting~\eqref{rank}.

Call a query regular if $j\ne0$ and $\kappa\notin\{0,1,c\}$, with $c'$ in place of
the honest coefficient on the tampered side. By injectivity we lose at most $8q^2$
pairs on removing irregular queries. On the regular domain a prescribed address has
at most $q^2$ preimages, and prescribed values at two distinct positions have at
most $q$. Indeed, if one of them specifies $\kappa$, the other equation leaves at
most $q$ choices. Otherwise, for each allowed $\kappa$ the four slopes $0,1,c,\kappa$
and the vertical direction given by $j$ are distinct.

Suppose the asserted size bound fails. After the deletion the density relative
to $q^3$ is at least $q^{-\delta}/2$. Process the six positions in order. At
each earlier position we maintain a bijection between the surviving tampered
and honest address values. At density $d_1$ discard the tampered $l$-fibers
of size below $d_1q^2/2$, losing at most half the pairs. We claim that the
honest value at position $l$ is constant on each surviving fiber. Given two
members of the fiber, choose a third whose honest value at each earlier position
differs from both of theirs. By the earlier bijections, each forbidden value
imposes a second constraint on the tampered query. In total this excludes at
most $2(l-1)q$ members, whereas the fiber has more than $12q$. Comparing each
of the two members with the third forces both to agree with it at position
$l$. At most $2/d_1$ surviving fibers can correspond to any one honest value,
by the bound of $q^2$ on its fiber size. Keeping the largest fiber for each
honest value extends the bijections and leaves density at least $d_1^2/4$. After
$l$ steps the density is at least $2^{-(3\cdot2^l-2)}q^{-2^l\delta}$, which
justifies the fiber size estimate throughout for large $q$.

Use the growth factor $\Lambda=q^{256\delta}=q^{2^{-20}}\ge64$. After
six steps the density is at least $1/\Lambda$. At each position pair the honest and
tampered values in $\F_q\times\F_q$, with componentwise arithmetic. Denote
the six sets of pairs by $A_1,B_1,Z_1,C_1,D_1,E_1$ and put $G_1=(c,c')$. Each
coordinate projection is injective on each set, so each set has size at most
$q$. We obtain at least $q^3/\Lambda$ distinct triples satisfying
\begin{equation}\label{triples}
 (a,b,z)\in A_1\times B_1\times Z_1,\qquad
 a+b\in C_1,\quad a+G_1 b\in D_1,\quad a+zb\in E_1 .
\end{equation}
Indeed, the first three positions determine the query. Regularity makes each $z$ a unit.

\paragraph{A common set for many slopes.}
Make a bipartite graph by retaining as edges the pairs $(a,b)$ that occur in at least
$q/(2\Lambda)$ triples. This removes at most $q^3/(2\Lambda)$ triples and leaves at least $q^2/(2\Lambda)$
edges. Delete left vertices of degree less than $q/\Lambda^3$, retaining at least $q^2/\Lambda^3$
edges. Pad the right side to $q$ vertices with isolated vertices, choose a uniform right
vertex and let $S_0$ be its neighborhood. Then $\E|S_0|\ge q/\Lambda^3$. Call an ordered pair
on the left bad if it has fewer than $q/\Lambda^{14}$ common neighbors. Let $B_0$ count the bad
pairs in $S_0$. Its expectation is at most $q^2/\Lambda^{14}$. Applying the two expectation
bounds to the difference below gives a choice satisfying
\[
 |S_0|-\Lambda^6 B_0/q\ge q/\Lambda^4,\qquad B_0\le q|S_0|/\Lambda^6\le |S_0|^2/\Lambda^2.
\]
Delete vertices with more than $|S_0|/4$ bad partners in the neighborhood. The
remaining set $S$ has size at least $q/\Lambda^5$. For any $a,d\in S$, at least half the
vertices of $S_0$ are good partners of both endpoints. Each such intermediate vertex
allows at least $(q/\Lambda^{14})^2$ choices for the two right vertices. Hence at least
$q^3/\Lambda^{33}$ walks of length four join $a,d$. The four successive edge sums lie in
$C_1$ and sum to $a+d$. Fix one endpoint pair for each possible sum. The four edge sums
recover the chosen endpoints from their sum, and then recover the walk one vertex at
a time. There are at most $q^4$ lists, so $|S+S|\le \Lambda^{33}q$.

Let $B_2$ be the set of right vertices having at least $q/\Lambda^9$ neighbors in $S$. There
are at least $q^2/\Lambda^8$ incident edges before this restriction and at least $q^2/\Lambda^9$
afterwards. Fix one representation for each $s_1+b\in S+B_2$. As $a$ ranges over
the neighbors of $b$ in the retained graph, we get at least $q/\Lambda^9$ distinct pairs
$(s_1+a,a+b)$ in $(S+S)\times C_1$. Their sum recovers the represented element, so
$|S+B_2|\le \Lambda^{42}q$. In characteristic two, Ruzsa's triangle inequality
\begin{equation}\label{tri}
 |P+R|\,|T|\le|P+T|\,|T+R|
\end{equation}
follows by choosing one representation of each $p+r$ and mapping it
together with $t$ to $(p+t,t+r)$. This map is injective. Taking $S$
as the middle set gives $|B_2+B_2|\le \Lambda^{89}q$.

The remaining edges support at least $q^3/\Lambda^{11}$ triples. Discarding
slopes incident to fewer than $q^2/\Lambda^{12}$ edges leaves at least
$q/\Lambda^{12}$ distinct values of $z$. Call their set $\mathcal L$. For
every $l\in\mathcal L\cup\{1,G_1\}$ there is a set of at most $q$
values containing $a+l b$ on at least $q^2/\Lambda^{12}$ retained edges. Fix
a representation of each $s_1+l b_1$. For each such edge form the triple
$(s_1+a,a+l b,l(b+b_1))$. Its sum recovers the target, and the fixed
representation then determines the edge since $l$ is a unit. Counting these
triples gives $|S+l B_2|\le \Lambda^{33+89+12}q=\Lambda^{134}q$. Apply~\eqref{tri} with
middle set $l B_2$ and use $|B_2|\ge q/\Lambda^9$ to obtain
\begin{equation}\label{dilates}
 |S+l S|\le \Lambda^{185}q\qquad(l\in\mathcal L\cup\{1,G_1\}).
\end{equation}

\paragraph{Recovering the field.}
Say that $l$ has cost at most $e$ if $|S+l S|\le \Lambda^e q$. Scaling
shows that a unit and its inverse have the same cost. Multiplying
an element of cost $e_2$ by a unit of cost $e_1$ gives cost at most
$e_1+e_2+5$ by~\eqref{tri}, taking the unit multiple of $S$ as the
middle set. Addition gives cost at most $e_1+e_2+200$. Indeed, a maximal
disjoint family of translates of $S$ with centers in $l S$ has at most
$\Lambda^{e+5}$ members. By maximality the centers plus $S+S$ cover $l S$.
Applying this covering to both summands reduces the addition bound to
$|5S|\le \Lambda^{190}q$, where $5S$ denotes the fivefold sumset.

We use the minimal-growth argument of Petridis~\cite{Petridis}. Choose
a nonempty $X_0\subseteq S$ minimizing $h=|X_0+S|/|X_0|\le \Lambda^{38}$.
Then $|X_0+S+T|\le h|X_0+T|$ for every finite $T$. To see this, add the
translates $X_0+t$ one at a time. Pull the intersection with the preceding
union back to a set $Y\subseteq X_0$. In the enlarged sumset the earlier
translates already cover $Y+S+t$. Thus the enlarged translate adds at
most $|X_0+S|-|Y+S|\le h(|X_0|-|Y|)$ new elements, even for empty overlap.
Iteration gives $|5S|\le|X_0+5S|\le h^5|X_0|$, as required.

No pair $l$ with exactly one zero coordinate can have cost at most
$4000$. Indeed, the coordinate in which the multiplier vanishes
determines $s_1$ from $s_1+l s_2$ by injectivity of the corresponding
projection of $S$. The other coordinate then determines $s_2$. The sumset
therefore has size $|S|^2\ge q^2/\Lambda^{10}>\Lambda^{4000}q$.

Consider the ratios $(x+y)/(v+w)$ with $x,y,v,w\in\mathcal L$ and $v\ne w$.
Injectivity of both projections makes each denominator a unit, so each
ratio has cost at most $2(2\cdot185+200)+5=1145$. Every first coordinate
$t$ occurs. Indeed, $|\mathcal L|^2\ge q^2/\Lambda^{24}>q$ forces a collision of
$x+tv$ in the first coordinate, and the two values of $v$ must differ. Two
ratios with the same first coordinate and different second coordinates would
sum to a nonzero singular element of cost at most $2490$. Thus the ratios
form the graph of a function $\phi$ on $\F_q$. The graph contains $(0,0)$ and
$(1,1)$ and has no other point with a zero coordinate.

Compare the sum of two ratios with the unique ratio having the same first
coordinate. Their difference has cost at most $3\cdot1145+400=3835<4000$ and
first coordinate zero, so it vanishes. For a product of nonzero ratios the
corresponding cost is at most $3\cdot1145+205$. Products involving zero are
immediate. Hence $\phi$ is a field automorphism. Similarly, adding $G_1$
to the ratio with first coordinate $c$ costs at most $185+1145+200$, so
$\phi(c)=c'$. Every automorphism is a power of Frobenius, since the $\Maddr$
distinct conjugates of $\theta$ exhaust the roots of its minimal polynomial.
This contradicts the disjointness of the two advice orbits.
\end{proof}

\section{Conditional entropy with a bounded shared state}\label{sec:bounded}
\subsection{A guessing game before filtering}
\begin{lemma}[Guessing before the two consistency tests]\label{lem:guess}
Fix distinct advice strings before sampling independent uniform $x,t$ of
Section~\ref{sec:query}. Without communication Alice outputs $x'$ and
Bob a query $u$ in the same $q^3$-element alphabet as $t$. Both may
retain local systems and generate remaining independent bits locally.
Bob then receives $U'=L_{c',u}x'$ and guesses $U=L_{c,t}x$ using
$t,u,U'$ and his workspace. Under the initial domination \eqref{dom},
success is at most $2^{-31s}$ and the joint cq bound \eqref{entropy}
holds. The same conclusions hold under Theorem~\ref{thm:bounded} with
$c_A$ specified below.
\end{lemma}
\begin{proof}

Suppose first that the initial state is a product. For fixed $t$, Bob's
choice of $u$ is independent of $(x,x')$. Given $t,u$, his local state and
final measurement define a stochastic response to each supplied word. Since
success is linear in the response probabilities, we can fix a best answer
for each word and then a best query $u(t)$. This gives a deterministic table
with at least the original success probability. The argument optimizes one
marginal at a time and requires no joint measurement.

Consider two rows of this table that violate the rank condition of
Lemma~\ref{lem:reindex}. The probability that both are correct is at most
$2^{-H}$. Indeed, if the honest and changed ranks are $R,R'$, there are at
most $2^{R'}$ possible pairs of supplied words and hence at most as many
pairs of guesses. For uniform $x$, each point in the honest image has
probability $2^{-R}$, regardless of how $x'$ depends on $x$. By~\eqref{rank}
the rank gap is at least $H$. A union bound over pairs shows that, except
with probability at most $q^6 2^{-H}$, the set of correct rows satisfies the
hypotheses of the reindexing lemma. The success probability is the expected
fraction of correct rows. Averaging also over the product states in a
separable decomposition gives
\begin{equation}\label{sep}
 p_{\rm sep}\le q^{-\delta}+q^6 2^{-H}
 =2^{-4096s}+2^{-58\Maddr}\le 2^{1-4096s}.
\end{equation}

Now suppose that the shared state satisfies
\begin{equation}\label{dom}
 \rho\le2^{2048s}\sigma\qquad\text{for some separable density }\sigma.
\end{equation}
Fix the strategy, including the transmission of $U'$ and Bob's final
guessing POVM. Its success probability is $\tr E\rho$ for an effect
$0\le E\le I$. Applying~\eqref{dom} to this effect and then optimizing
gives $p_0\le2^{1-2048s}\le2^{-31s}$. Positivity is essential here.
The same comparison need not hold for the signed discrepancy in
Section~\ref{sec:signed}.

For a unit vector with Schmidt decomposition
$\psi=\sum_{j=1}^{r_1}\sqrt{\lambda_j}\,e_j\otimes f_j$, Cauchy--Schwarz
gives, for every $v$,
\[
 |\ip v\psi|^2\le r_1\sum_j\lambda_j|\ip v{e_j\otimes f_j}|^2 .
\]
Thus $|\psi\rangle\langle\psi|$ is bounded above by $r_1$ times the separable
state obtained by dephasing in the Schmidt basis. The same estimate applies
termwise to mixtures, and the success bound passes to trace-norm limits. In
Theorem~\ref{thm:bounded} we may therefore take
\[
 \kappa_*=\frac{1}{2^{1029+10J_0+40u}G^3},\qquad
 c_A=2^{-103}\kappa_* .
\]
Indeed, $m\ge\kappa_* n$ and $s=m/2^{114}$ imply $c_A n\le2048s$. The
restriction concerns only the initial shared state. When we compute Bob's
guessing probability, we trace out the idle purifying register held by Alice.

In finite dimensions the optimal probability of guessing a classical label with blocks
$D_i$ is $\max_{\sum M_i=I,\,M_i\ge0}\sum_i\tr M_iD_i=\min_{T\ge D_i\ \forall i}\tr T$
by semidefinite duality. The uniform POVM and a sufficiently large scalar matrix are
strictly feasible on the two sides. We rescale the dual solution and pad the witness
to trace one to obtain
\begin{equation}\label{entropy}
 \hmin(U\mid\mathrm{Bob},t,u,U')\ge31s.
\end{equation}
This is a joint cq bound averaged over the labels, with no pointwise
requirement on $t,u$.
\end{proof}
A dimension-free bound $2^{-31s}$ on unrestricted success would remove
the resource restriction for this code.

\subsection{Imposing advice consistency}
For a retained transcript of Section~\ref{sec:advice}, apply
Lemma~\ref{lem:guess} with both consistency tests deferred. Sending Alice copies of
$t,u$ dephases these labels in Bob's marginal. Bob can generate his other
input bits coherently given $t$ and keep both $u$ and his workspace. Tracing
out Alice removes cross terms between distinct values of her retained input
and output labels. We thus obtain exactly the marginal in~\eqref{entropy}.
On $F=1$ we use a fictitious changed advice string distinct from the honest
one and discard the supplied word before filtering.

With the received strings fixed, Alice's test selects a subsum of positive
operators in each honest block. Bob's test acts by a trace-nonincreasing map
on the conditioning system, including his coherent registers. The same map
sends the witness in~\eqref{entropy} to an operator of trace at most one,
which we can pad to trace one. We lose at most $32p$ bits of min-entropy by
normalizing \emph{once}, after both tests.

\subsection{A constant number of seed transfers}
The advice fixes $\pref_p Y$, so we analyze the initial prefix before
Bob's consistency test. On a retained normalized transcript only the
subsequent honest transfers require a nearly uniform seed given the
receiver's workspace just before transmission. We impose no such
requirement on the primed seeds.
\begin{enumerate}
 \item Bob sends the two $s$-bit prefixes of $Y,Y'$, and Alice forms $Z,Z'$ as
 in~\eqref{sixkey}. By Section~\ref{sec:advice}, $e(Z\mid\mathrm{Bob})\le \ezero$.
 Bob also sends $t,u$ before receiving $Z$. This acts by a channel on the
 conditioning system and lets Alice compute $U,U'$ locally.
 \item Alice sends $Z$. Bob computes $T$ with error at most $3\ezero$
 against Alice by~\eqref{pass}. Alice then sends $Z',U'$ so that Bob can
 compute $T',V'$. Sending these values preserves the bound for $T$.

 Just before Bob sends $T$, the min-entropy of $U$ given Bob is at least
 $31s-32p-2s$. For this marginal alone, we may copy $U'$ early and leave
 it idle because both parties retain the labels and query copies. Bob
 already holds this word in~\eqref{entropy}. The two $Z$ messages cost
 $2s$ bits. Sending the prefixes and computing locally act by channels
 on Bob's system.
 \item Bob sends $T$. For an independent uniform $T$, the hash defining $V$ has
 collision excess at most $2n\,2^{-4s}$. By~\eqref{eq:hash} the error is at most
 \[
 \tfrac12\sqrt{2^s(2^{-29s+32p}+2n\,2^{-4s})}.
 \]
 For sufficiently large inputs the corresponding purification
 distance is at most $\ezero$. Alignment as in~\eqref{pass} gives
 $e(V\mid\mathrm{Bob})\le7\ezero$ even with $V'$ in Bob's possession.
 Bob computes and sends $S'$ before receiving $V$.
 \item Alice sends $V$, and Bob computes $S$ with error at most $15\ezero$
 against Alice. With the final transfer of Section~\ref{sec:advice}
 the bound for $K$ against Bob including the report is $31\ezero$.
 On equality omit the primed steps.
\end{enumerate}
We retain the registers in the guessing bound until Bob sends the hash seed.
No Schmidt number bound is needed thereafter.

It remains to check the entropy requirements. Before the report, the deficit
of either input is at most
\[
 32p+8p+2+6\Maddr+63H+32s<2^{52}s<2^{-20}d .
\]
Indeed, $(6+63\cdot64)2^{40}+33<2^{52}$. For $N=n,d$ the short extractions
output at most $8s$ bits, so $l\ge N/(32s)$ and the deficit is at most
$ls/2$. After the report $X$ has deficit at most $2Q$. The protocol
computing and sending $S'$ with flags uses the same lengths even on
rare transcripts, so $q_*\le2^{-20}d$. Including the discarded masses,
\[
 64\ezero+2n\,2^{-p}+2^{2-24p}\le2^{-p/4}
\]
eventually. Together with the uniform row in Section~\ref{sec:tree}
and the common fiber bound in Section~\ref{sec:poly}, this completes
Proposition~\ref{prop:report}. Only \eqref{dom} before filtering
requires a restriction on the initial shared state.

\part{General commuting strategies}\label{part:comm}
\section{A tree of short functions in a tracial algebra}\label{sec:extract}

Fix a rational rate loss $0<\xi<1/2$. We work with the bounded-vector approximation
\eqref{eq:trtable}. The bounds are independent of the algebra, its center, the
operator norm of the representing vector and the spectral multiplicities. We now
change parameters. In particular, $\Ht$ denotes a fixed tree height, while
$L=\lceil\log n\rceil$ retains its meaning from Theorem~\ref{thm:uniform}.

\subsection{Parameters for a fixed loss}\label{sec:parameters}
Set $\ell=\lceil(1-2\xi)n\rceil$ and $Q=\lfloor\xi n\rfloor$.

Hold $\xi$ fixed as $n$ grows. Write $\nuexp$ for the integer $\nu$
of Section~\ref{sec:results}, distinct from the measure in
Section~\ref{sec:chain}. Choose
\[
\begin{aligned}
 \gamma&=2^{-14}, & \alpha&=\xi/100,& d_0&=\alpha/8,\\
 \kappa&=d_0\gamma^{16}, &\eta_0&=\kappa^4,&
 \Ht&=\lceil2/\kappa\rceil,\\
 \nuexp&=100(\Ht+3),& m&=P^{100},& b&=P^4,\\
 r&=m/128,& d&=P^{36},&
 n_0&=\lceil n/m^{\Ht}\rceil m^{\Ht},\\
 p&=P^4,& t&=P^8=p^2,&s&=P^{24}=p^6,\qquad H=4s.
\end{aligned}
\]
Here $P$ is the least power of two such that $P^\nuexp\ge n$. The right seed, test
seeds and short tags have lengths $d$, $m$ and $b$, respectively. Since
$n>(P/2)^\nuexp$ for large inputs, $\log n=O(\log P)$, $m^{\Ht}/n=O(P^{-300})$ and
$n_0=n+o(n)$. The shortest blocks have length $n_0/m^{\Ht}=\Omega(P^{300})$.
The length threshold can be large even at fixed loss.

The recomputed key may be correlated with the register that produces the
replacement ciphertext. The tree must supply an authentication equation
whose seed has high min-entropy on a substantial substate. We select this
substate by a spectral projection in each seed bin. The projection may vary
with the bin, and the spectrum may be diffuse.

\subsection{A common function on each set of siblings}\label{sec:trtree}

Pad the input to $n_0$ bits. At each of the $\Ht$ levels split every node into
$m$ consecutive children of equal length. At an internal node take the second
list of Section~\ref{sec:onelists} for this child length. Each entry defines a
function $h_i$ by applying the same one-bit hash to all $m$ children and
concatenating the bits in order. Enumerate the functions by depth, then by parent
from left to right, then by list position, with indices from $0$ to $D-1$. At
each level the child lengths, counted once per parent, sum to $n_0/m$. Hence
\begin{equation}\label{eq:size}
 D=O\bigl((n/m)\,\mathrm{polylog}(n+2)\bigr),\qquad Db=o(n).
\end{equation}

\begin{lemma}[Tracial tree lemma]\label{lem:tree}
Fix $\xi$ as in Theorem~\ref{thm:main} and suppose $\tr I=1$.
For all sufficiently large $n$, use the parameters of
Section~\ref{sec:parameters}. Let an ensemble $A_w$ on root words have
mass $M\in[2^{-P},1]$ and satisfy
\[
 \sum_w A_w\le2I,\qquad A_w\le 2^{-d_0 n_0}I .
\]
Allow a prescribed XOR shift on each output $h_i$.
For some $i$, writing $A[z]$ for its shifted bin sums, the
spectral parts at values at most
\begin{equation}\label{eq:light}
 2^{-m+\gamma m}
\end{equation}
have total trace at least $\eta_0^{\Ht+1}M$.
\end{lemma}

\begin{proof}
\emph{Descent.}
Use Section~\ref{sec:rowtool} with $M_{\rm mass}=M$, $\delta=\eta_0$.
At a node of depth $j$ and length $s$ inspect only its children of
length $l=s/m$. Descend one level if some child's marginal word blocks
have total mass at least $\eta_0$ at values at most $2^{-d_{j+1}l}$,
retaining these spectral parts. With
$d_j=d_0+j\kappa$ and $a=P+1+j\log(1/\eta_0)$ the register and word
caps are $2^a I$ and $2^{a-d_js}I$. Depth $\Ht$ would give mass at most
$2^{a+(1-d_{\Ht})s}<1$, since $d_{\Ht}\ge2+d_0$ and $a=o(s)$.
Thus we stop at an internal node.

\emph{Entropy at the stopping node.}
Write the children of this node as $W_1,\ldots,W_m$. By the word bound,
the chain rule and $S(B)\le0$,
\begin{equation}\label{eq:chain}
 \sum_{i=1}^m H(W_i\mid B,W_{<i})\ge d_jml-a.
\end{equation}
Fix a child and put $R=(B,W_{<i})$. Let $P_w$ be the spectral projection
above $2^{-d_{j+1}l}$ of the marginal block for word $w$ on $B$. Summing the
traces of these blocks gives $\sum_w\tr P_w\le2^{d_{j+1}l}$. Project the
joint density of $W_i,R$ by the corresponding controlled projection, acting
trivially on the earlier words, and normalize the result to obtain $A$. By
the stopping rule this succeeds with probability at least $1-\eta_0$.

The square root of the original density in tracial $L^2$ and its normalized
projection are unit vectors whose squared overlap equals the success
probability. Restricting their vector states to left multiplication bounds
$\Delta$ by the vector-state distance, at most $\sqrt{\eta_0}$. Since each
projection commutes with its child marginal, $A_B\le 2^a I/(1-\eta_0)$. Put
$F=I_{W_i}\otimes A_R$ and $Q_A=\supp(A)$. Bounding $Q_A$ by the controlled
projection and tracing out the earlier words in the pairing gives
\begin{equation}\label{eq:support}
 \tr(Q_A F)\le\sum_w\tr(P_w A_B)\le 2^{d_{j+1}l+a}/(1-\eta_0).
\end{equation}

\emph{Lower tail after projection.}
For the joint spectral law of Section~\ref{sec:rowtool} we have
$\E Z=H(W_i\mid R)_A$ and $\E 2^Z=\tr(Q_A F)$.
Set $B_0=d_{j+1}l+a+\log(1/(1-\eta_0))$. By \eqref{eq:support}, $\log\E 2^Z\le B_0$.
Integrating the resulting upper tail bound gives $\E(Z-B_0)_+\le1/\ln 2<2$. Thus a large
lower tail forces a loss in entropy. For $\theta=d_0 l/2$ and $e_i=\Pr[Z<\theta]$,
\[
 H(W_i\mid R)_A\le B_0+2-e_i(B_0-\theta).
\]
Undoing the projection costs at most $\sqrt{\eta_0}\,l+4\eta_0^{1/4}$ in
conditional entropy by \eqref{eq:continuity}. Averaging over $i$ and using
\eqref{eq:chain}, $a=o(l)$ and $B_0-\theta\ge d_0l/2$, we obtain
\begin{equation}\label{eq:tailmean}
 \frac1m\sum_i e_i
 \le \frac{2}{d_0}\bigl(\kappa+\sqrt{\eta_0}+o(1)\bigr)
 \le 5\gamma^{16}.
\end{equation}

\emph{Returning to the root.}
Apply Section~\ref{sec:rowtool} with $\rho=\sqrt{\eta_0}$,
$\theta=d_0l/2$ and the second list. By \eqref{eq:tailmean},
\[
 z_*\le2\sqrt{\eta_0}+2\sqrt{5\gamma^{16}}
       +\sqrt{2(4\cdot2^{-d_0l/2}+\gamma^{40})}\le8\gamma^8.
\]
Thus $z_*+4\sqrt{z_*}<\gamma/4$ and one common entry gives the
row entropy bound. With $J_*=\Ht$ and $\chi=a=o(m)$, we have
$1+\eta_0m+a<3\gamma m/4$. Pinching on the original bins gives
light mass at least $\eta_0^{\Ht+1}M$.
\end{proof}

\section{A serial key computation in tracial standard form}\label{sec:inner}

The same $P$ that determines the authentication rows leaves room for
the transcript and report in the key computation.

Let $X,Y$ be independent uniform strings of lengths $n,d$. Alice and Bob
share a tracial vector as in Section~\ref{sec:commutants} and output $X',Y'$
of the respective lengths. We realize their POVMs by the square-root
instruments with classical outputs, taking $E_0$ to contain Bob's entire
algebra and the finite registers of his realization. For $x,x',y,y'$ his
unnormalized block is
\[
 2^{-n-d}\sqrt{b^y_{y'}}\,T a^x_{x'} T^*\sqrt{b^y_{y'}} .
\]

Use $F,K,J,R_f,B$ as in Section~\ref{sec:interface}.
\begin{proposition}[Tracial short reports]\label{prop:short}
Fix $\xi$ as in Theorem~\ref{thm:main}. For all sufficiently large
$n$ the map \eqref{eq:key} satisfies \eqref{report} with
$\ein=2^{-P^3}$ in the bounded tracial realization above for
every fixed report function taking at most $2^{\lfloor\xi n\rfloor}$ values.
For every $y,k'$ the same map satisfies \eqref{fiber}. On
$X',Y'$ the $s$-bit seed $S'$ in $J=\Lin(X',S')$
can be computed and sent with $q_*=O(ps)=o(m)$ bits, including
the equality flags.
\end{proposition}

\subsection{Seeded maps}\label{sec:seeded}

\paragraph{Extraction with an independent seed.}
With the lengths in Section~\ref{sec:parameters}, $\Ext_j$ uses an
$s$-bit seed to map inputs of length at most $n$ to $j\le n$ bits. For
one output bit we use $\Tr(uP_w(a))$ with two $t$-bit field elements
$a,u$. The root bound gives collision excess at most $n2^{-t}$. To
obtain several bits from a short seed we reuse seed positions via the
weak designs of Raz, Reingold and Vadhan~\cite{RRV}. We reconstruct
earlier bits from truth tables as in the quantum analysis of Trevisan's
extractor by De, Portmann, Vidick and Renner~\cite[Section~4]{DPVR}. For
our application the overlap sum at each index must be strictly below
$j$, the one-bit bound must hold in the tracial algebra, and the final
map must be onto for every seed.

Choose $g=\nuexp$, so $(2t)^{g+1}\ge n$. When $R$ output sets remain to be
chosen, take the first $\lceil R/2^g\rceil$ distinct graphs of polynomials
of degree at most $g$ on a fresh square grid over the field of
\emph{order} $2t$, in coefficient order. For large inputs $2t>g$, so two
graphs meet in at most $g$ positions. Reading the seed along a graph in
evaluation-point order gives the $2t$ bits used by the one-bit map over
$\F_{2^t}$. Repeat on disjoint grids until all sets have been chosen.
Since $R$ decreases geometrically, the total number of seed positions is
$O(2^g(1+\log n)t^2)\le s$ for large inputs. We ignore any unused
positions. Only preceding sets on the same grid can meet $S_i$, so
\[
 \sum_{v<i}2^{\abs{S_i\cap S_v}}
 \le j-R+2^g(\lceil R/2^g\rceil-1)<j .
\]

Suppose $\hmin(W\mid B)\ge j+t$. With an independent uniform seed the
output has $\Delta$-error at most $2^{-t/3}$ given $B$ and the seed. To see
this, replace the output bits by independent uniform bits in reverse order.
At step $i$, fix the seed outside the current set and reveal the truth
tables of the earlier bits as functions of their seed positions in $S_i$.
These tables depend only on the source and the fixed outside bits. By the
overlap bound they take fewer than $j$ bits to describe, and together with
the inside seed they determine the earlier outputs.
The inside seed is still uniform and independent of these tables and
the source. A $q$-bit classical refinement costs at most $q$ bits
by Section~\ref{sec:factors}, leaving at least $t$ bits of min-entropy.
Apply \eqref{eq:hash} to bit $i$, keep the seed,
reconstruct the earlier bits and discard the tables. Summing the errors
gives $n\sqrt{2(n+1)2^{-t}}\le2^{-t/3}$, also for substates.

\paragraph{Surjectivity at every seed.}
For each seed the output is binary linear in the input. To obtain $\Lin$
from the final $\Ext_k$ on $n$ bits, replace each deficient matrix by the
first $k$ coordinate rows. On uniform input the output of a deficient
matrix is at distance at least $1/2$ from uniform, since its image contains
at most half the output alphabet. As $k+t\le n$ for large inputs, the
strong error bound limits the fraction of such seeds to $2\cdot2^{-t/3}$.
Thus $\Lin$ has error at most $3\cdot2^{-t/3}$ under the same entropy
hypothesis. Surjectivity gives equally sized fibers at every fixed seed.
Even if the seed depends on $X$, a union bound over the $2^s$ choices
therefore gives \eqref{fiber}.

Consequently Lemma~\ref{lem:transfer} applies at min-entropy $j+t$ with
\[
 \ezero=2^{-t/8},\qquad
 \sqrt{6\cdot2^{-t/3}}\le\ezero
\]
for all sufficiently large inputs, including $j=k$ for the final map.
Alignment serves only to estimate the current error. Unused registers,
including earlier copies, retain their coordinates for the next comparison.

\subsection{The key map}\label{sec:keymap}
Start with the advice $\ad$ of Section~\ref{sec:advice}, taking $p=P^4$.
Replace each bit $g$ of $\ad$ by $(g,1-g)$ to obtain $g_1,\ldots,g_{8p}$.
Evaluate the following expressions in order, repeating the middle four
lines for $i=1,\ldots,8p$.
\begin{equation}\label{eq:key}
\begin{aligned}
 Z_0&=\Ext_H(X,\pref_s Y),\\
 A_i&=\Ext_s(Y,\pref_s Z_{i-1}),\\
 C_i&=\Ext_s(Z_{i-1},A_i),\\
 W_i&=\begin{cases}
         A_i,& g_i=0,\\
         \Ext_s(Y,C_i),&g_i=1,
       \end{cases}\\
 Z_i&=\Ext_H(X,W_i),\\
 S&=\Ext_s(Y,\pref_s Z_{8p}),\\
 K&=\keymap(X,Y)=\Lin(X,S).
\end{aligned}
\end{equation}
Successive selectors $(g,1-g)$ implement the flip-flop of Batra,
Boddu and Jain~\cite[Algorithms~2--3]{BBJ} on the evolving word.
Here $C_i$ is internal, unrelated to the ciphertext. Primes denote
evaluation on $X',Y'$. The auxiliary protocol exchanges the advice
prefixes and evaluations, then the short arguments of \eqref{eq:key}.
Computing and sending $S'$ including flags thus costs $O(ps)=o(m)$ bits.

\subsection{Privacy through the alternating computation}\label{sec:rounds}

For Proposition~\ref{prop:short} take $j=H$ in Section~\ref{sec:advice}.
Before Bob's filter the left blocks are bounded by $2^{-n}TT^*$,
so $\eta_{\rm init}\le2^{-t/3}$ and \eqref{eq:init} gives
$e(Z_0\mid\mathrm{Bob})\le\sqrt{2\cdot2^{32p-t/3}}\le\ezero$.
Until separation the two words may be highly correlated.

\paragraph{One round.}
On $F=0$ the retained advice strings differ. Doubling each bit ensures
that some position has $(g_i,g'_i)=(1,0)$. We call the first such position
the separation. On $F=1$ we need only the honest computation. At the start
of a round write $Z,Z'$ for the old words and $u=e(Z\mid\mathrm{Bob})$.
All distances below include the entire opposite laboratory at the
indicated time.

Alice sends $\pref_sZ$. By \eqref{pass} we have
$e(A_i\mid\mathrm{Alice})\le2u+\ezero$. If $g_i=0$, Bob sets $W_i=A_i$.
Suppose $g_i=1$. At separation Alice also sends $\pref_s Z'$. This acts by
a channel on the conditioning system for $A_i$ and preserves the bound. Bob
sends back $A_i$, from which Alice computes $C_i$. Just before Bob's reply
Alice has sent at most two prefixes since she last received a message.
Smooth refinement gives at least $H-2s$ bits of min-entropy for $Z$ given
Bob, with smoothing error $u$. Another transfer gives
\[
 e(C_i\mid\mathrm{Bob})\le 2(2u+\ezero)+2u+\ezero=6u+3\ezero.
\]
Bob may send a locally computed value before receiving $C_i$. Alice then
sends $C_i$ and Bob computes $W_i$, giving
$e(W_i\mid\mathrm{Alice})\le
12u+7\ezero$. The same bound holds when $g_i=0$.

\paragraph{Order of the primed computation.}
The information available to Bob changes at separation.
\begin{center}
\begin{tabular}{@{}lp{.73\linewidth}@{}}
\toprule
Round & Transmissions relative to the honest computation\\
\midrule
Before separation & Only after Bob computes $W_i$ does Alice send
the old word $Z'$. Bob computes $W'_i$ from $Z',Y'$, sends $W_i$
for Alice to compute $Z_i$, then sends $W'_i$ for $Z'_i$.\\
At separation & Since $(g_i,g'_i)=(1,0)$, Bob uses retained $Y'$ and
only the primed prefix to form $W'_i=A'_i=\Ext_s(Y',\pref_s Z')$.
He receives neither the rest of $Z'$ nor $C'_i$. He sends $W'_i$
after Alice computes $C_i$ but before she sends it. Once he computes
$W_i$, Alice computes and sends $Z'_i$ before receiving $W_i$.\\
After separation & Bob starts with $Z'$ and immediately sends $W'_i$.
Once Bob computes $W_i$, Alice again sends $Z'_i$ before receiving $W_i$.\\
\bottomrule
\end{tabular}
\end{center}
Omit primed steps on $F=1$. Extra sends from the conditioning side
preserve $W_i$'s bound until release, and a later $W'_i$ preserves
$Z_i$'s bound against Bob. By \eqref{pass},
\[
 e(Z_i\mid\mathrm{Bob})\le24u+15\ezero .
\]

\paragraph{Final report and entropy costs.}
On $F=0$ Bob now computes and sends $S'$. Alice sends the final
honest prefix, giving $u_S\le2e(Z_{8p}\mid\mathrm{Bob})+\ezero$
where the word error is taken before this exchange. The final
transfer of Section~\ref{sec:advice} gives at most four times this
word error plus $3\ezero$ for $K$ including the report.

Before communication $X,Y$ have min-entropies $n,d$ against the
opposite laboratories. For example, summing over Alice's outcomes at
fixed $X$ leaves Bob with $TT^*$ before his own operations. Including
the cost of conditioning on the transcript, the loss for either input
before the report is at most
\[
 4p+1+32p+2s+8p(12s)+3s=O(ps)=o(d).
\]
Since $ps=P^{28}$ and $d=P^{36}$, we retain at least $H+t$ bits for each
short extraction. The total loss including the report is at most $\xi n+o(d)$
for $X$, and $n-\xi n-k-t=\xi n-o(n)$ by \eqref{eq:size}. The intermediate
extraction from the old word is justified by $H-2s\ge s+t$. This verifies all
entropy hypotheses in \eqref{pass}.

Starting at $\ezero$, the recurrence gives at most $40^i\ezero$
after round $i$. Including discarded mass gives total error at most
\[
 2n\,2^{-p}+2^{2-24p}+7\cdot40^{8p}2^{-t/8}\le2^{-P^3}.
\]
This proves \eqref{report} and completes Proposition~\ref{prop:short}.

By \eqref{eq:size}, $d+\ell_C\le n$, $\ell+5m\le n_0$ and $k+t\le n$
eventually. For fixed $\xi$ the lists, grids, degrees and matrices have
polynomial size. Field operations, small-field searches, evaluation,
binary elimination and integer size tests take polynomial bit time.
For an infeasible size or grid use Section~\ref{sec:algorithm}'s direct
storage. Decoding uses no spectral choices or simulator.

\part{From key privacy to one simulator}\label{part:security}
\section{The reference experiment and its normalization}\label{sec:sim}

Use Proposition~\ref{prop:report} on finite spatial systems or
Proposition~\ref{prop:short} on bounded tracial realizations. Spatially,
purifying with an idle register at Alice and using square-root instruments
preserves the table. Only the original density bears the Schmidt restriction.
On an array $\psi$, write $A\psi,B\psi$ for the commuting column and row
actions, respectively, corresponding to $A\otimes I,I\otimes B$ spatially.

Following Boddu~\cite[Sections~4--5]{Boddu}, we reorder and reweight Bob's
measurement. We prove the comparison for nonce fibers, allowing spectrum
accumulating at zero.

\subsection{A message-independent law}\label{sec:reference}

Fix a table. Insert the prescribed padding on the right and discard the
returned padding, so that the replacement is $X',(Y',C')$. With probability
$\zeta=2^{-d}$, replace the right operation by one that returns a uniform
$Y'$ and a fixed ciphertext, say $0^{\ell_C}$, leaving the left marginal
unchanged. Every returned seed now has positive probability, and each
actual output law changes by at most $\zeta$. We use the mixed table until
the final comparison.

\paragraph{Simulator.}
Sample $X,Y,C$ independently and uniformly on their respective alphabets
and apply the mixed table. With $F$ as in Section~\ref{sec:interface} and
$J=\keymap(X',Y')$, output
\[
 \begin{cases}
  \same,& F=1,\ C'=C,\\
  \bot,& F=1,\ C'\ne C,\\
  \Open(J,C'),& F=0.
 \end{cases}
\]
Write $\Sim(\tablaw)$ for the resulting law, with $\tablaw$ denoting
the original table. The simulator uses neither the message nor the
event to be tested. It suffices to compare the two laws on arbitrary
sets of messages, since taking complements covers every event that
contains rejection.

\paragraph{Continuity at fixed length.}\label{par:continuity}
In the metric of Section~\ref{sec:reduction}, $D_a$ and $\Sim$ are both
$1$-Lipschitz uniformly in $a$. Each uses one table sample, keeping only the
left marginal in the uniform-replacement branch. Averaging over coins,
postprocessing and substituting $a$ for $\same$ contract total variation.
Thus a simultaneous bound $\varepsilon_n$ for $\tablaw_*$ implies
\begin{equation}\label{eq:tablelimit}
 \max_a\TV(D_a(\tablaw),\Sim(\tablaw)[a])
 \le\varepsilon_n+2d_{\mathrm{tab}}(\tablaw,\tablaw_*).
\end{equation}

\paragraph{Sampling the returned seed first.}
In either realization let $B^{y,C}_{y',o}$ be the right effects of the
mixed table, where $o=(x',t')=C'$. Define
\[
 G^y_{y'}=\E_C\sum_o B^{y,C}_{y',o}\ge 2^{-2d}I,\qquad
 R^{y,y'}_{C,o}=
 \frac{(G^y_{y'})^{-1/2}B^{y,C}_{y',o}(G^y_{y'})^{-1/2}}{N_C}.
\]
The uniform replacement gives the lower bound, so the inverse square root is
bounded. In the reference experiment Bob can first apply the instrument with
operators $\sqrt{G^y_{y'}}$ and then measure $R^{y,y'}$. Indeed, suppressing
indices, we have $\sqrt G R_{C,o}\sqrt G=B^{y,C}_{y',o}/N_C$ even when
paired with any left outcome. Moreover, $\sum_o R_{C,o}\le 2^{2d}I/N_C$.

Let $B$ denote Bob's register just after the first instrument, including
$y,y'$. By \eqref{report}, $K$ is within $\ein$ of uniform in $\Delta$
given $F,B$ and any one allowed report.

For a fixed message $a$, we recover the actual experiment by multiplying
the probabilities of the second measurement outcomes by
\[
 w_K(C)=D_C\ind_{\{\Open(K,C)=a\}} .
\]
For each key this replaces the $N_C$ equiprobable ciphertexts by the $2^m$
equiprobable nonce choices. Both experiments have mass one, but the
individual weights can be large. Applying \eqref{report} directly to a
weighted test would multiply the error by its largest weight. We therefore
normalize the weighted effects first.

\subsection{Normalization and the unchanged inputs}\label{sec:normalization}

\begin{lemma}[Normalization of the weighted measurement]\label{lem:norm}
Let the second POVM, possibly with a dummy, have $C$ marginals bounded by
$K_0 I/N_C$. Write $H_K$ for its weighted total as in \eqref{eq:moment},
separately for each $y,y'$. Let $\mu$ have mass at most one, with $K,B$
marginal within trace norm $2\ein$ of $U_k\otimes\mu_B$. If weighting
changes the mass by at most $e$, then
\begin{equation}\label{eq:norm}
 \tr\mu(\sqrt{H_K}-I)^2\le u:=e+4\ein+2\lambda\sqrt{K_0}.
\end{equation}
There is a POVM in the same algebra whose event probabilities on $\mu$
differ from the weighted ones by at most $3\sqrt u$ when $u\le1$.
The event may also use classical labels carried by $\mu$.
\end{lemma}
\begin{proof}
The effect $(I-H_K)_+$ has expectation at most
$2\ein+\lambda\sqrt{K_0}$ by comparison to the product, Cauchy--Schwarz
and \eqref{eq:moment}. Now use
$(\sqrt x-1)^2\le |x-1|=x-1+2(1-x)_+$ to obtain \eqref{eq:norm}.

For $0\le M\le H_K$, the form $(\sqrt{H_K}v,\sqrt{H_K}w)\mapsto\ip{v}{Mw}$
is bounded in absolute value by $\norm{\sqrt{H_K}v}\norm{\sqrt{H_K}w}$
by Cauchy--Schwarz. It is well defined and extends to a positive contraction
$N$ on the range closure $\overline{\operatorname{ran}\sqrt{H_K}}$,
with $M=\sqrt{H_K}N\sqrt{H_K}$. Extended by zero it commutes with every
unitary of the commutant, hence belongs to the algebra. These effects sum
to $\supp H_K$ by the form identity. Assign the kernel to one outcome.
This agrees with $H_K^{-1/2}MH_K^{-1/2}$ on the support in matrices and
works even for an unbounded inverse.

For a blockwise amplitude $T$ of $\mu$, \eqref{eq:norm} gives
$\norm{\sqrt{H_K}T-T}_2\le\sqrt u$. The normalized test on $\sqrt{H_K}T$
has the weighted probability. Apply the square root of the effect and
factor the difference of squared norms. Replacing this amplitude by $T$
costs at most $(2+\sqrt u)\sqrt u\le3\sqrt u$ for $u\le1$, including
tests with extra labels since the total depends only on $K,B$.
\end{proof}

For uniform independent $K$, weighting preserves the mass of any input
on $B$, including a substate obtained by a preliminary contraction
independent of $K$, since $\E_K H_K=I$. We may then take $e=\ein=0$ in
\eqref{eq:norm}. Moreover, forgetting $K$ in the weighted experiment
recovers the unweighted measurement for every test independent of $K$,
since $\E_K w_K(C)=1$.

\paragraph{Unchanged inputs.}
For the full $R$ take $e=0$, $K_0=2^{2d}$ on the entire actual state.
Include $F=1$ in the event. Its decryption key is $K$, so discard Alice's
private labels. Normalize by \eqref{eq:norm}, use the constant report
in \eqref{report} at cost $2\ein$ and undo normalization with $e=\ein=0$
on the independent side, retaining the weight.

Before weighting, $K$ is now independent of $F,B$ and the continuation.
At $F=1,y,y',C,C'$ the weight therefore gives precisely the posterior
of Section~\ref{sec:posterior}. If $C'=C$, opening returns $a$.
Otherwise \eqref{eq:posterior} bounds false acceptance by $\beta$.
Averaging against the original branch mass gives the simulator rule
to this accuracy, without division by the mass of $F=1$.

Retaining $X$ would invalidate the comparison. For identity instruments
the test $K=\keymap(X,Y)$ succeeds with probability one for the actual
key and $2^{-k}$ for an independent key. Weighting preserves this gap
since the mean weight over uniform $C$ is one for every key.

\subsection{A signed split by returned base ciphertext}\label{sec:signed}

For fixed $y,y'$ and a returned base ciphertext $x'$, put
\[
 B_{x'}=\sum_{C,t'}R_{C,(x',t')},\qquad
 P_{x'}=\ind_{(2^{-r},\infty)}(B_{x'}),\qquad Q_{x'}=I-P_{x'}.
\]
Since $P_{x'}\le2^rB_{x'}$, we have $\sum_{x'}P_{x'}\le2^r I$.
For $o=(x',t')$ set
\[
 R^h_{C,o}=Q_{x'}R_{C,o}Q_{x'},\qquad B^h_o=\sum_C R^h_{C,o}.
\]
Each $Q_{x'}$ commutes with the corresponding base marginal. Consequently
$\sum_o B^h_o\le I$, and every base marginal of this submeasurement is
bounded by $2^{-r}I$. Complete it by assigning a dummy outcome $\dummy$ the
effect $(I-\sum_o B^h_o)/N_C$ at each $C$, where the sum runs over real
outcomes $o$. We also need a bound on the $C$ marginals of the completed
measurement. In Section~\ref{sec:normalization} we may take
\[
 K_0=\capH=1+2^{2d}(2+2^{r+1}).
\]
Indeed, $(I-P)A(I-P)\le2A+2PAP$ for $A\ge0$. At fixed $C$ the first
terms sum to at most $2\cdot2^{2d}I/N_C$. For the second terms, summing
over tags at a fixed base gives at most $2\cdot2^{2d}P_{x'}/N_C$. We
then use the bound on the sum of the projections. The dummy outcome
contributes at most $I/N_C$.

On real outputs the difference $R-R^h$ need not be positive. For
instance, if $P=\diag(1,0)$ and
$U=\tfrac14\left(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\right)$,
then $PU+UP-PUP$ has determinant $-1/16$. To compare the signed
contributions in the two experiments we use a bilinear consequence of
the incidence bound.

\paragraph{Bilinear estimate.}
Fix $y$. For Hilbert space vectors $a_X,b_C$,
independent uniform $X,C$ and $K=\keymap(X,y)$, we have
\begin{equation}\label{eq:bilinear}
 \abs{\E_X\E_C(w_K(C)-1)\ip{a_X}{b_C}}
 \le 2^{s/2}\lambda
 \bigl(\E_X\norm{a_X}^2\,\E_C\norm{b_C}^2\bigr)^{1/2}.
\end{equation}
Indeed, $\E_C[(w_K(C)-1)b_C]=(\Inc b)(K)-\E_C b_C$. Apply Cauchy--Schwarz
in $X$, then use \eqref{fiber} to bound the second moment by a multiple of
the uniform-key moment in \eqref{eq:incidence}.

Fix $y,y'$ and let $\psi=\sqrt{G^y_{y'}}T$ be the vector after the first
instrument. Consider a leaf with $F=0$ of the deterministic protocol for
$S'$, including the equality flags and a final message carrying $S'$.
Write $q_*$ for an upper bound on the communication cost. The leaf fixes
$S'$, and its consistency predicate factors into a left and a right
predicate. We include these predicates in the test so that $X$ in
\eqref{eq:bilinear} remains uniform. At this leaf the changed key is a
known function of $X'$.

Fix a set of accepted messages. Let $A^X_{x',t'}$ be the sum of the
left effects consistent with the leaf for which $o=(x',t')$ decrypts
into this set. Set the contribution to zero if the right predicate
fails. For each $x'$,
\[
 \sum_{t'} A^X_{x',t'}\le I,
\]
because for fixed changed key and base at most one tag vector is valid.

Put $U_{C,o}=N_C R_{C,o}$. At each real output the scaled signed
difference is $PU+UP-PUP$ with $P=P_{x'}$, $U=U_{C,o}$. For $PU$ use
the two stacked vectors
\[
 a_X=(A^X_{x',t'} P_{x'}\psi)_o,\qquad
 b_C=(U_{C,o}\psi)_o .
\]
The inner product of these vectors gives the required sum because the
laboratory actions commute. The first vector has squared norm at most
$2^r\norm{\psi}^2$ by $A^2\le A$, uniqueness of the valid tag vector and the
bound on the sum of projections. The second has squared norm at most
$2^{4d}\norm{\psi}^2$, since $\sum_o U_{C,o}\le2^{2d}I$ and
$U_{C,o}^2\le2^{2d}U_{C,o}$. The $UP$ contribution is the complex conjugate.
For $PUP$ replace $U_{C,o}$ in the second vector by $U_{C,o}P_{x'}$. Summing
first over tags at each base and then over the base projections bounds the
squared norm by $2^{4d+r}\norm{\psi}^2$. Thus \eqref{eq:bilinear} bounds the
error per leaf by $3\cdot2^{s/2+r+2d}\lambda\norm{\psi}^2$. There are at
most $2^{q_*}$ leaves, and $\sum_{y'}\norm{\psi}^2=1$ for each $y$. The
total error is at most $3\cdot2^{q_*+s/2+r+2d}\lambda=2^{-\Omega(m)}$.
Indeed $q_*\le d/2^{20}$ and $d=m/2^{14}$ in the spatial families, whereas
$q_*,d=o(m)$ in the tracial family. In both cases $s\le d$, $r=m/128$ and
$\lambda=2^{-m/6}$.

It remains to bound the change in mass for the completed $R^h$ on $F=0$, as
required by \eqref{eq:norm}. For fixed $y,y'$ the left effect for $F=0$ is a
contraction depending on $X$. At $C$ the right effects, including the dummy,
sum after scaling by $N_C$ to an operator of norm at most $\capH$. Apply
\eqref{eq:bilinear} to these two operators acting on $\psi$. Summing over $y'$
and averaging over $y$ bounds the mass discrepancy by $2^{s/2}\lambda\capH$.
We can therefore normalize on this branch. The dummy outcome contributes
nothing to any accepted event.

\section{Recovering a decoded event from short reports}\label{sec:comparison}

On $F=0$ let $\mu_{K,J}$ denote the blocks of the state on $B$ after the
first instrument, with their probabilities included. Put
\[
 \rho_J=\sum_K\mu_{K,J},\qquad \sigma_{K,J}=2^{-k}\rho_J .
\]
Both families have total mass at most one. For any allowed report $f$,
the states obtained by grouping the blocks by $K,f(J)$ in $\mu,\sigma$
are within trace norm $2\ein$ by \eqref{report}. Let $N_{K,o}$ denote the
normalized weighted measurement for the completed $R^h$ after we forget
$C$. Let $B_o$ denote its unweighted counterpart, including the dummy.
For each real base we have
\begin{equation}\label{eq:smallbase}
 \sum_{t'}B_{(x',t')}\le2^{-r}I.
\end{equation}
For uniform independent $K$ and any event independent of $K$, measuring
$N_{K,o}$ and forgetting $K$ gives a probability that differs from the
one under $B_o$ by at most $\eout=3\sqrt{2\lambda\sqrt{\capH}}$ on a
normalized input, by Section~\ref{sec:normalization}. By homogeneity the
same bound applies to the sum over any family of substates of total mass
at most one. In particular, we can first apply an instrument independent
of $K$ and sum over its outcomes.

\begin{proposition}[Comparison of decoded events]\label{prop:event}
Consider all indicators $H(J,o)$ that vanish on the dummy outcome
and on invalid key--ciphertext pairs. For the given message and
strategy let $\Eevent$ be the least number for which each such
indicator satisfies
\begin{equation}\label{eq:event}
 \left|\sum_{K,J,o} H(J,o)\tr(N_{K,o}\mu_{K,J})
  -\sum_{J,o}H(J,o)\tr(B_o\rho_J)\right|\le\Eevent .
\end{equation}
Uniformly in the message and strategy,
\[
 \Eevent\le
 \begin{cases}
  2^{-\Omega(\min(p,b))} & \text{for either spatial construction},\\
  2^{-\Omega_\xi(P)} & \text{for the tracial construction}.
 \end{cases}
\]
\end{proposition}
For instance, $H$ may ask whether the entire key decrypts a real outcome
into a prescribed set. We use the ordered decomposition from
Section~\ref{sec:whyreport}. Four estimates give a finite bound in
Lemma~\ref{lem:comparison}. Sections~\ref{sec:blocks} and~\ref{sec:schedules}
supply its parameters, and Section~\ref{sec:limit} proves both exponents.
\subsection{One equation in a tracial corner}\label{sec:corner}

Fix a nonzero projection $U$ in the algebra of $B$. Equip the corner with
the normalized trace $\tau_U=\tr(\,\cdot\,)/\tr U$ and identity $U$, and
compress the effects $B_o$ to this corner. Suppose the blocks $D_{z,c}$
have total $\tau_U$-mass at most one, where $z$ is an $m$-bit seed and $c$
is a $b$-bit mask. Assume that $\sum_c D_{z,c}\le 2^{-m+\gamma m}U$. We
claim that the mass of real outcomes satisfying $t'_i=c+E(x',z)$ is at most
\begin{equation}\label{eq:tag}
 \etag=2^{-b}+2^{\gamma m}
 \sqrt{2^b\bigl(2^{b-r}+2n\,2^{-m/2}\bigr)}
 \le 2^{-\Omega(b)}.
\end{equation}

To allow arbitrary dependence between seed and mask, we realize the
ensemble by a measurement on the opposite algebra. Start with the unit
vector $U$ in the tracial $L^2$ space of the corner. For each $z$, right
multiplication by the operators $2^{m-\gamma m}D_{z,c}$ defines a sub-POVM.
Measure the compressed $B_o$ by left multiplication, discard the dummy
outcome and keep $x'$ and $t=t'_i$. The corresponding blocks on the
opposite algebra have symbols
\[
 M_{x',t}=\sum_{o:\,\text{base }x',\,t'_i=t}UB_oU .
\]
Indeed, a left effect $M$ and right symbol $D$ have joint weight
$\tau_U(MD)$, since the right action is $J_{\tau_U}L_{D^*}J_{\tau_U}$. There
is no modular correction for the tracial vector. By \eqref{eq:smallbase},
$M_{x',t}\le2^{-r}U$. Taking the density with tag blocks $2^{-b}U$ as a
witness gives min-entropy at least $r-b$ for $x'$ given the opposite algebra
and $t$. In applying \eqref{eq:hash} we use the actual marginal at $t$,
namely $\sum_{x'}M_{x',t}$.

Apply \eqref{eq:hash} with an independent uniform $z$ and the map $E$. Then
apply the right sub-POVM for $z$ and multiply the probabilities by
$2^{\gamma m}$. This recovers the original ensemble weights since
$2^{-m}2^{\gamma m}2^{m-\gamma m}=1$. The real outcomes have total rescaled
mass at most one before we test the equation. Replacing the extracted bits
by uniform bits preserves this mass and bounds the mass passing the test by
$2^{-b}$. The rescaled error in \eqref{eq:hash} contributes at most the
second term of \eqref{eq:tag}.

\subsection{Normalizing spectral bands}\label{sec:bands}

We include the shift of $J$ in every report used below, so we may append
it as a classical register to $B$ on both sides of \eqref{eq:event}. The
measurements ignore this register. Put $\Rtot=\sum_J\rho_J$ in the
enlarged algebra. In each shift summand decompose the support of this
density into spectral bands $(2^{-i-1},2^{-i}]$ for $i\in\mathbb Z$. We
need negative indices because a density relative to a probability trace
can exceed one. Since every input block is dominated by $\Rtot$, we can
ignore the kernel of this sum.

For a nonzero band projection $U$ write $q=\tr U$ and $a=\tr(U\Rtot)$.
Then $q2^{-i-1}\le a\le q2^{-i}$. With respect to $\tau_U$ the normalized
ensemble in this band has densities
\begin{equation}\label{eq:corner}
 A_J=(q/a)U\rho_J U .
\end{equation}
They have total $\tau_U$-mass one, sum at most $2U$, and satisfy
$a\tau_U(A_JD)=\tr(U\rho_JUD)$ for every corner effect $D$.

\paragraph{Matrix convention.}
In dimension $q_0=q$, divide densities by $q_0$ for ordinary trace.
Thus $A_J$ becomes $U\rho_JU/a$, the total is at most $2I/q_0$ and
the seed cap becomes $2^{-m+\gamma m}I/q_0$. The corner vector is
maximally entangled. The opposite submeasurement has effects
$q_0 2^{m-\gamma m}(D^{\rm mat}_{z,c})^{\mathsf T}$, and the base
blocks at fixed tag are bounded by $2^{-r}I/q_0$ with witness
$U_b\otimes I/q_0$. In \eqref{eq:bands} the support bound becomes
$\norm{U_i A U_l}_1\le\rank(U_i)2^{-(i+l)/2}$.

\subsection{Recovery from a linear hash}\label{sec:recovery}
Let $(P_v)$ be projections in Bob's enlarged algebra, indexed by binary
words of a common length. Suppose they are block diagonal over the
spectral pieces and satisfy
\[
 \sum_v P_v\le 2^{1+\omega}I,\qquad \omega>0 .
\]
We take $\omega=\alpha R$ when recovering one spatial block and
$\omega=\alpha n$ when recovering the full tracial key. Choose a uniform
binary linear map $f$ with $h_0=\lceil4\omega\rceil$ output bits. Distinct
words collide with probability $2^{-h_0}$. This random choice is internal
to the proof. Given a hash value $z$, put
\begin{equation}\label{recover}
 S_z=\sum_{l:f(l)=z}P_l,\qquad \delta_0=2^{-\omega},\qquad
 F_l=\ind_{\{f(l)=z\}}P_l(S_z+\delta_0 I)^{-1/2}.
\end{equation}

The column with entries $F_l$ is a contraction into the direct sum of the labeled
output spaces. Its effect is $M_z=\sum_l F_l^*F_l=S_z(S_z+\delta_0 I)^{-1}$. All
these operators preserve the spectral pieces. Fix $v$ and set $z=f(v)$. For every
vector $e$ we claim that
\begin{equation}\label{eq:recover}
\begin{aligned}
 \E_f\sum_l\norm{F_l e-\ind_{\{l=v\}}P_v e}^2&\le\ehash\norm{e}^2,\\
 \E_f\norm{(M_z-P_v)e}^2&\le\ehash\norm{e}^2,
\end{aligned}
\end{equation}
where $c_1=2^{1+\omega-h_0}$ and $\ehash=4(\delta_0+c_1+c_1/\delta_0)$.

The collision probability gives $\E_f(S_z-P_v)\le c_1 I$. On the kernel
of $P_v$, the expected squared output norm is at most $c_1/\delta_0$
times the squared input norm, since $M_z\le S_z/\delta_0$. For a unit
vector $e$ in the range of $P_v$, the overlap with the desired labeled
output satisfies
\[
 \ip{e}{(S_z+\delta_0 I)^{-1/2}e}
 \ge \bigl(1+\delta_0+\ip{e}{(S_z-P_v)e}\bigr)^{-1/2}
\]
by Jensen's inequality for the scalar spectral measure. The expected
deficit from one is at most $(\delta_0+c_1)/2$. Since both columns
are contractions, the expected squared error on this subspace is at
most $\delta_0+c_1$.

For the second estimate, order reversal under inversion gives
$P_v/(1+\delta_0)\le M_z\le I$. On the range we use $(I-M_z)^2\le I-M_z$,
which bounds the squared error on unit vectors by $\delta_0$. On the
orthogonal complement we use $M_z^2\le M_z$. Decomposing an arbitrary
vector into its two components costs at most a factor of two in either
estimate. This proves \eqref{eq:recover} without any commutativity
assumption on the $P_l$.

\subsection{Restoring coherence across the bands}\label{sec:interference}

Fix $A=\mu_{K,J}$ or $A=\sigma_{K,J}$. The latter splits $\rho_J$ into
copies indexed by $K$. Use orthogonal summands for distinct $(K,J)$.
In the shift of $J$, let $U_i$ be the bands, $T_i$ corner contractions
and $V$ the final event effect. The coherent amplitude is
\[
 \sum_{i\in\mathbb Z}\sqrt V\,T_i U_i\sqrt A .
\]
Before $\sqrt V$ the left supports are orthogonal and the squared norms
sum to at most $\tr A$, giving $L^2$ convergence. In a finite partial
sum the diagonal terms $\tr(V T_i U_i A U_i T_i^*)$ give the measured
mass. The cross term for $i,l$ pairs $U_i A U_l$
with the contraction $T_l^*VT_i$.

Put $a_i=\tr(U_i\Rtot)$ in this shift. For $i<l$,
\begin{equation}\label{eq:bands}
 \norm{U_i A U_l}_1
 \le \tr(U_i)\,2^{-(i+l)/2}
 \le 2a_i\,2^{-(l-i)/2}.
\end{equation}
Indeed, $A\le\Rtot$ gives $\norm{U_i\sqrt A}^2\le2^{-i}$ and the
analogous bound at $l$. The left support of the product is dominated by
$U_i$. Since the two support projections in its polar decomposition have
equal trace, its $L^1$ norm is at most $\tr(U_i)$ times its operator
norm. Finally, $\tr(U_i)2^{-i}\le2a_i$. This estimate holds for every
integer band index.

For $\abs{i-l}\le12n$ apply $2xy\le x^2+y^2$ to the two vector norms.
Counting the diagonal, each squared norm occurs at most $24n+1$ times.
Summing over key labels therefore gives the same factor times the
total measured mass.

For $l-i>12n$, the bound \eqref{eq:bands} uses $\Rtot$ in place of the
individual block $A$, so we must count the labels. For each pair $(K,J)$
the two orders of the cross terms contribute in absolute value at most
\[
 4\sum_i a_i \sum_{j>12n}2^{-j/2}
 \le 4\sum_{j>12n}2^{-j/2},
\]
since the band masses sum to at most one even across all shifts. There are
at most $2^{2k}$ ordered pairs, with $k\le n$. The shift is determined by
$J$ and contributes no further factor. Thus the total contribution from
distant bands is at most
\[
 4\cdot 2^{2k}\sum_{j>12n}2^{-j/2}
 \le 2^{2n}\cdot32\cdot2^{-6n}
 =32\cdot2^{-4n}.
\]
Only the distant terms incur the factor for the number of labels. Both
estimates are uniform in the endpoints of the partial sum and pass to the
$L^2$ limit. They apply also when $V=I$.

Thus if $T_*$ bounds the sum of the squared norms obtained by measuring
the pieces and summing over all labels for one term, the squared norm of
the corresponding coherent term is at most
\begin{equation}\label{eq:coherent}
 (24n+1)T_*+32\cdot2^{-4n}.
\end{equation}

\subsection{A finite bound for the event comparison}\label{sec:finiteevent}

\begin{lemma}[Measured tests and coherent recovery]\label{lem:comparison}
For each $J$, split the identity on its supported bands into one retained
contraction and $r_{\rm rem}$ removed contractions, all in Bob's enlarged
algebra and preserving the pieces. Use the two families $\mu,\sigma$ of
\eqref{eq:event}, with measurements $N_{K,o},B_o$, respectively.
Assume the following for each event $H$ of Proposition~\ref{prop:event}.
\begin{itemize}
\item For each removed term measure the pieces first. In each piece a test
on $J,o$ dominates $H$, and the total reference mass passing these tests
after this term is at most $a_{\rm ref}$. Partition the pieces into at most
$N_{\rm sch}$ classes. In each class one allowed report suffices to
approximate the term and perform the dominating test.
\item One allowed report suffices to approximate the retained contraction
with the label $J$ appended coherently, so that $H$ can be evaluated on
the recovered label.
\end{itemize}
The approximations are contractions. For fixed auxiliary hashes, the
preliminary maps and the decision given $o$ use only the report and Bob's
system, independently of $K$. Fix each report on the whole key space
before observing outcomes. For each term on each side assume root mean
square amplitude error at most $g$, averaging over hashes and summing
squares over all input labels and, for a measured term, the whole partition.
Then, with $d_{\rm rep}=2\ein+\eout$,
\begin{equation}\label{eq:finiteevent}
\begin{aligned}
 T_*&=a_{\rm ref}+N_{\rm sch}d_{\rm rep}+4g,\\
 v&=r_{\rm rem}\sqrt{(24n+1)T_*+32\cdot2^{-4n}},&
 \Eevent&\le 4v+4g+d_{\rm rep}.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Fix the hashes and one class for a removed term. Pull the approximate
test back to each input piece of that class and use zero elsewhere.
The pieces are orthogonal, so even a countable strong sum is one effect
on $K$, the report and $B$. Using $N$, \eqref{report} costs $2\ein$
from $\mu$ to $\sigma$. On $\sigma$ the preliminary maps and test
are independent of $K$. Undo normalization by Lemma~\ref{lem:norm}
and average out $K$ to obtain $B_o$ at cost $\eout$. Sum these costs
over classes, without conditioning on a class or a piece.

Restore the exact maps at cost $2g$ per side. In the direct sum over
labels and pieces with the hash probability measure, both tested
vectors have norm at most one and their difference has norm at most
$g$. Factor the difference of squared norms and use Cauchy--Schwarz.
The exact probabilities do not depend on hashes. Thus only $d_{\rm rep}$
is multiplied by the class count, and domination bounds the measured
mass of $H$ on either side by $T_*$.

Apply \eqref{eq:coherent} to each removal and add norms to get $v$ after
the event test. Both the full and retained maps are contractions, so
discarding the sum costs at most $2v$ per side. For the retained term
keep the bands coherent. Appending the true $J$ leaves the exact test
unchanged on each input block. Testing $H$ on the recovered label
again costs $2g$ per side by the difference of squares. The intervening
comparison uses one report at cost $d_{\rm rep}$. Adding proves
\eqref{eq:finiteevent}.
\end{proof}

\paragraph{Ordered cuts in a corner.}\label{par:cuts}
Both applications select a row from the current ensemble in a fixed
piece, with the shift fixed. Write $Q_z$ for the spectral projection
of its seed-bin sum onto values at most $2^{-m+\gamma m}$ in normalized
trace. Split each amplitude in bin $z$ by $Q_z$ and $U-Q_z$ and continue
on the latter. Each projection commutes with its bin sum, so the total
density decreases in operator order. Compression preserves each scalar
word cap because the bin is determined by the word. Individual blocks
need not commute. On the removed part the sum over masks at $z$ is the
light spectral part itself. Thus \eqref{eq:tag} bounds the squared norm
passing the selected equation by $\etag$.

Each difference of successive amplitudes is the removed term in its
original order. A light fraction at least $\delta$ per cut leaves mass
at most $(1-\delta)^h$ after $h$ cuts from mass at most one, unless
we stop below the specified threshold earlier. In returning from a
piece we multiply its estimate by $a$ in \eqref{eq:corner}. These
masses sum to at most one.

\section{The spatial comparison, one block at a time}\label{sec:blocks}

Use ordinary trace and the length $R$ of Section~\ref{sec:outer}. Reporting
one block with the masks and shift lets us test all its equations.

\subsection{Removing a diffuse block}\label{sec:diffuse}
Fix a shift and a band of dimension $q_0$. Consider a substate indexed by an
$R$-bit block $v$ and arbitrary additional labels, including masks. Suppose
its trace is at most one, its total density is bounded by $2I/q_0$, and the
sum of the densities for each $v$ is bounded by $2^{-\alpha R}I/q_0$. While
the mass is at least $2^{-m/2^{80}}$, we can apply Lemma~\ref{lem:list} since
$d_0 R_0\le\alpha R$. The shift translates the selected row by a fixed string.

Use the ordered cuts of Section~\ref{sec:finiteevent} with light fraction
$\eta^{J_0+1}$. Stop below the stated mass or after
$H_*=\lceil m\eta^{-J_0-1}\rceil$ cuts. The remaining mass is at most
$2^{-m/2^{80}}$ since $(1-x)^{H_*}\le\exp(-xH_*)$. Passing all the
block equations implies passing each selected equation. Apply the
square root of this joint success effect to the telescoping sum and
use the triangle inequality. Under $B_o$ the success probability is at most
\[
 \eblock=\big(H_*\sqrt{\etag}+2^{-m/2^{81}}\big)^2 .
\]
Here $\log H_*=O(\log n+u^2)=o(b)$. The report need not specify the sequence of rows.

\subsection{Spectral bands and block projections}
Start in each piece of Section~\ref{sec:bands} with $a_0=\tr(U\Rtot)>0$
and $A_J=U\rho_JU/a_0$.

Write $v_j(J)$ for block $j$ of $w$, and set $\Mblk=\lceil(\ell+5m)/R\rceil$.
Process the blocks in order. In each piece, let $P_{j,v}$ be the spectral
projection above $2^{-\alpha R}I/q_0$ of the sum of the current densities
with $v_j=v$. Remove the component selected by $I-P_{j,v_j}$ and continue
with $P_{j,v_j}$. The total density again decreases in the operator order.
Bounding each projection by the corresponding sum divided by the threshold
and taking the direct sum over pieces gives
\begin{equation}\label{psum}
 \sum_v P_{j,v}\le 2^{1+\alpha R} I .
\end{equation}
The substate removed at this step satisfies the hypotheses of
Section~\ref{sec:diffuse} for block $j$. For fixed $J$, set $W_0=I$ on
the supported bands and write
\begin{equation}\label{telescope}
 W_j=P_{j,v_j}W_{j-1},\quad L_j=(I-P_{j,v_j})W_{j-1},\qquad
 I=\sum_{j=1}^\Mblk L_j+W_\Mblk .
\end{equation}
Indeed, $L_j=W_{j-1}-W_j$, with the order of all factors preserved. Testing the
equations of a given block requires only that block, its masks and the shift.

\subsection{Recovering a prefix coherently}
By \eqref{psum} use \eqref{recover} with $P_v=P_{j,v}$, $\omega=\alpha R$
and independent hashes. The exact step appends $|v_j\rangle$ and applies
$P_{j,v_j}$, preserving earlier labels. Telescope the product difference
with exact steps before each replacement and contractions afterwards.
The input is independent of the current hash. By \eqref{eq:recover} and
the triangle inequality in mean square the error through step $j$ is at
most $j\sqrt{\ehash}$ times the input norm, with or without measuring bands.

For step $j$ we use one function on the entire alphabet of $J$. It reports
the shift, all masks, all $\Mblk$ block hashes and the exact block $v_j$. For
the retained term $W_\Mblk$ we omit the last field. The longer report satisfies
\begin{equation}\label{budget}
 2m+Db+\Mblk\lceil4\alpha R\rceil+R\le Q.
\end{equation}
Indeed, $\Mblk R\le n+R$, $R\le Q/8$, $Db\le\alpha n/64$, $\alpha n\le2^{-29}Q$
and $\Mblk=o(Q)$. Once the hashes are fixed, the report specifies the local
operations on $B$ used below.

\subsection{Transferring one removed amplitude}
For $L_j$ measure the piece, simulate the first $j-1$ labeled steps,
apply $I-P_{j,v_j}$ using the reported block and discard the prefix
labels. Test the equations of this block on real outcomes. They are
necessary for $H$, and Section~\ref{sec:diffuse} bounds their exact
reference mass by $\eblock$ after summing with the original weights
$a_0$. One report covers all pieces. Hence \eqref{eq:finiteevent} uses
\begin{equation}\label{piece}
 T_*=\eblock+d_{\rm rep}+4\Mblk\sqrt{\ehash}.
\end{equation}

\subsection{The retained spatial amplitude}
Recover all $\Mblk$ blocks coherently. Together with the shift and masks
they specify a candidate $J$. Assign test value zero to invalid padding.
This uses the shorter report and the same error $g=\Mblk\sqrt{\ehash}$.
Lemma~\ref{lem:comparison} with $r_{\rm rem}=\Mblk$ and
$v_0=\Mblk\sqrt{(24n+1)T_*+32\cdot2^{-4n}}$ gives
\begin{equation}\label{eq:spatialevent}
 \Eevent\le4v_0+4\Mblk\sqrt{\ehash}+2\ein+\eout.
\end{equation}

\section{The tracial comparison by scheduled equations}\label{sec:schedules}

Reporting the entire changed key can exceed the budget near rate one half.
In each normalized corner of \eqref{eq:corner} the ensemble selects a
schedule of equations. We report the corresponding seeds and masks.

\subsection{Successive cuts in a corner}
Fix a nonzero piece $U$ with normalized densities $A_J$. We first
set aside the part on which we can recover the entire label. Let
$P_J=\ind_{(2^{-\alpha n},\infty)}(A_J)$ in this piece. Then
$\sum_J P_J\le 2^{1+\alpha n}U$, and each remaining block
$(U-P_J)A_J(U-P_J)$ is bounded by $2^{-\alpha n}U$. We use the same
notation $P_J$ for the orthogonal sum over pieces, extended by zero
outside the support and the relevant shift.

While the remaining mass is at least $2^{-P}$, sum over the $Db$ mask
bits at each fixed base word $w$. Its density is bounded by
$2^{Db-\alpha n}U\le2^{-d_0 n_0}U$ by \eqref{eq:size}, and the total
by $2U$. Use Lemma~\ref{lem:tree} and the ordered cuts in
Section~\ref{sec:finiteevent}, with light fraction $\eta_0^{\Ht+1}$.
The padded base word determines every bin at this shift.
After at most $P$ stages, padding with zero removals after stopping,
the remaining mass is at most
\begin{equation}\label{eq:tail}
 \etail=2^{-P}+(1-\eta_0^{\Ht+1})^P=2^{-\Omega(P)} .
\end{equation}
The sequence of rows is fixed by $\rho$ for the whole piece,
independently of $J$. With a stop symbol there are at most $(D+1)^P$
schedules. Set $Q_j=0$ at padded stages.

Fix a label in the piece and write $Q_j$ for its seed projection
at stage $j$. Put $L_0=U-P_J$ and $L_j=(U-Q_j)L_{j-1}$. Iterating
$L_{j-1}=Q_jL_{j-1}+L_j$ gives
\begin{equation}\label{eq:telescope}
 U=P_J+\sum_{j=1}^P Q_j L_{j-1}+L_P .
\end{equation}
Keep this order of factors when applying Lemma~\ref{lem:comparison}.
The bound on $\sum_J P_J$ permits \eqref{eq:recover} with $v=J$,
$\omega=\alpha n$ and a single hash of length $h_0=\lceil4\alpha n\rceil$.

\subsection{Transferring the removed terms}\label{sec:removed}

Fix a linear hash $h$ and a schedule $\pi$ before observing any outcomes.
Apply \eqref{report} separately to each $f_{h,\pi}$ on the full key alphabet.
It returns $\shift,h(J)$ and the seeds and masks in $\pi$, padding after a
stop. Its length satisfies
\[
 2m+h_0+P(m+b)\le\lfloor\xi n\rfloor
\]
since $P(m+b)+2m=o(n)$ and $4\alpha<\xi$.

Fix a removal stage. Measure the spectral pieces of $B$ in
\eqref{eq:corner}, keep the outcome locally and accept contributions only
from pieces with the prescribed schedule. In \eqref{eq:telescope} replace
$U-P_J$ by the compression of $I-M_{h(J)}$ to the piece. The report and the
piece determine all subsequent contractions in this term. On a real outcome
test only the equation for the current stage. For the final remainder use
the entire squared norm.

A selected equation dominates $H$ on real outcomes and the dummy
never passes. In \eqref{eq:finiteevent} take $r_{\rm rem}=P+1$ and
$a_{\rm ref}=\max(\etag,\etail)$ by the corner estimates with weights
$a$. Group the pieces by schedule, giving
$\esched=(D+1)^P d_{\rm rep}$. For every term the second inequality of
\eqref{eq:recover} on the projected inputs gives $g=\sqrt{\ehash}$,
since their squared norms sum to at most one and all later maps
are contractions. Thus the measured bound for each active stage is
\begin{equation}\label{eq:removed}
 \etag+\esched+4\sqrt{\ehash}.
\end{equation}
Use $\etail$ in place of $\etag$ for the remainder.

\paragraph{Coherent bound for the removed terms.}
The uniform measured bound and the norm bound in Lemma~\ref{lem:comparison} are
\[
 T_*=\max(\etag,\etail)+\esched+4\sqrt{\ehash},\qquad
 v=(P+1)\sqrt{(24n+1)T_*+32\cdot2^{-4n}} .
\]

\subsection{Comparing the retained term}\label{sec:retained}
For $P_J$ use only $J\mapsto(\shift,h(J))$. The first inequality in
\eqref{eq:recover} supplies the coherent labeled column $(F_l)_l$
with the same $g$ on the full input. Evaluating $H(l,o)$ on its output
requires no schedule. This verifies the last hypothesis of
Lemma~\ref{lem:comparison} and gives
\begin{equation}\label{eq:trevent}
 \Eevent\le 4v+4\sqrt{\ehash}+2\ein+\eout .
\end{equation}

\section{Uniform error and passage to the limit}\label{sec:limit}

\subsection{Combining the two branches}\label{sec:error}

All comparisons are information-theoretic. Fix $a$ and
$\mathcal E\subseteq\msg$. On $F=0$ use
$H(J,o)=\ind_{\{o\ne\dummy,\ \Open(J,o)\in\mathcal E\}}$,
zero at the dummy. Put $\zeta=2^{-d}$, $\beta=(2n+1)2^{-m}$,
$\lambda=2^{-m/6}$, $r=m/128$ and
\[
\begin{aligned}
 \capH&=1+2^{2d}(2+2^{r+1}), & \eout&=3\sqrt{2\lambda\sqrt{\capH}},\\
 u_0&=2^{s/2}\lambda\capH+4\ein+2\lambda\sqrt{\capH},&
 d_{\rm rep}&=2\ein+\eout .
\end{aligned}
\]
Here $u_0$ bounds \eqref{eq:norm} for the full actual state and for
the completed measurement on changed inputs. In the uniform bound
below use the right side of \eqref{eq:finiteevent} for $\Eevent$.
The last two nonzero rows give its two contributions.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{.20\linewidth}p{.49\linewidth}l@{}}
\toprule
Hybrid step & Available information and operation & Error bound\\
\midrule
Mix once & Keep the mixture in $\Sim$ throughout. & $\zeta$\\
Sample $Y'$ & Use $\sqrt G$, then $R$ and the exact weight $w_K(C)$. & $0$\\
$F=1$ test & Normalize on the full state, discard private labels,
compare the constant report, undo at independent $K$. & $3\sqrt{u_0}+d_{\rm rep}$\\
Posterior & Copy for $C'=C$, charge false acceptance otherwise. & $\beta$\\
$F=0$ signed split & Subtract $PU+UP-PUP$ on real outputs.
Use both rectangle predicates at every leaf. & $3\cdot2^{q_*+s/2+r+2d}\lambda$\\
Normalize $R^h$ & Include the dummy in the mass estimate for $u_0$. & $3\sqrt{u_0}$\\
Removed terms & Compare one report per class before restoring coherence. & $4v$\\
Retained term & Recover labels coherently, compare one report,
undo at independent $K$ and restore the exact map. & $4g+d_{\rm rep}$\\
Recombine & Restore the signed terms, take complements and pass to the limit. & $0$ additional\\
\bottomrule
\end{tabular}
\end{center}
Use $v=v_0$ in \eqref{eq:spatialevent} or $v$ from \eqref{eq:trevent}.
The constant and retained reports concern different branches. Summing gives
\begin{equation}\label{eq:total}
 \varepsilon_n=\zeta+\beta+6\sqrt{u_0}+2\ein+\eout
           +3\cdot 2^{q_*+s/2+r+2d}\lambda+\Eevent .
\end{equation}
The worst-case cost $q_*$ counts even rare leaves. Complements cover
rejection, so the bound holds in total variation without an alphabet
factor, simultaneously for every $a$ with the same $\Sim(\tablaw)$.
\subsection{Spatial error and finite approximation}\label{sec:spatiallimit}
To evaluate \eqref{eq:spatialevent} we use Section~\ref{sec:outer} and
Proposition~\ref{prop:report}. Set $L_*=\min(p,b)$. Since $q_*+s\le d/2^{19}$,
$r=m/128$, $d=m/2^{14}$ and $\lambda=2^{-m/6}$, the signed term is
exponentially small in $m$. For sufficiently large block lengths we also have
$\eout\le2^{-m/16}$ and $u_0=O(2^{-p/4})$. After rescaling the square root
in~\eqref{eq:tag}, the two exponents are bounded by $\gamma m+b-r/2$ and
$\gamma m+b/2-m/4+\tfrac12\log(2n)$. Both fall below $-b$ by an amount linear
in $m$. Hence $\etag\le2\cdot2^{-b}$ and $\eblock\le2^{-b/2}$ eventually,
since $\log H_*=o(b)$ and $b\le\alpha m/2^{12}$. Also $\alpha R\ge m$ and
$\ehash=O(2^{-\alpha R})$. It follows that $T_*=O(2^{-L_*/4})$ and the total
error is $O((1+\Mblk)\sqrt n\,2^{-L_*/8})\le 2^{-L_*/16}$ for sufficiently large
lengths. This proves the spatial assertion of Proposition~\ref{prop:event}
and, by \eqref{lengths}, gives \eqref{uniform} with absolute constants.

For fixed local operations $\Sim$ is linear in the state, so average over
shared coins by convexity. Compress each local space by a channel sending
discarded mass to a fixed extra vector and restrict the output POVMs.
Finite sums of product vectors approximate a purification, so the embedded
states can converge in trace norm. Contractivity gives simultaneous table
convergence at fixed $n$. Apply \eqref{eq:tablelimit} to obtain
Theorem~\ref{thm:uniform}.

\begin{proof}[Conclusion of Theorem~\ref{thm:bounded}]
Use the encoder of Section~\ref{sec:algorithm} with \eqref{sixkey}
and the comparison in Sections~\ref{sec:sim}--\ref{sec:blocks}.
Let $D_*$ be a constant upper bound on $D$ from~\eqref{lengths}.
Since $p=m/2^{126}$ and dyadic rounding loses at most a factor of
two, we have
\[
 \min(p,b)\ge\delta_* n,\qquad
 \delta_*=\min\left\{\frac{\kappa_*}{2^{126}},
 \frac{\alpha\kappa_*}{2^{13}},\frac{\alpha}{128D_*}\right\}>0 .
\]
Thus $e_A=\delta_*/16$ suffices by the estimate for $L_*=\min(p,b)$.
The local compression channels preserve~\eqref{dom} when we apply
them also to the separable witness. For a Schmidt number bound we may
instead approximate by admissible finite mixtures. Apply
\eqref{eq:tablelimit} in either case and mix the simulators for shared
coins. The exponent is independent of local dimensions and marginal ranks.
\end{proof}

\subsection{Error in tracial standard form}\label{sec:trerror}
We use $q_*=O(ps)$ together with \eqref{eq:trevent}. Recall that
$r=m/128$, $\lambda=2^{-m/6}$, $\log\capH=r+o(m)$ and $q_*+s/2+2d=o(m)$.
In \eqref{eq:tag} both $\gamma m+b-r/2$ and
$\gamma m+b/2-m/4+\tfrac12\log(2n)$ are negative by a fixed
multiple of $m$ for large $n$. The hash error is $2^{-\Omega(\alpha n)}$.
Since $P\log(D+1)=O(P\log n)=o(P^3)$, summing over schedules still gives
$\esched=2^{-\Omega(P^3)}$.

The slowest decay comes from the remaining mass in \eqref{eq:tail}.
For each fixed $\xi$ we have $\eta_0^{\Ht+1}>0$. Taking square
roots and multiplying by polynomial factors in $n$ preserves the
bound $\varepsilon_n=2^{-\Omega(P)}$ because $P\ge n^{1/\nuexp}$. This
gives \eqref{eq:event} and, for all sufficiently large inputs,
$\varepsilon_n\le2^{-n^{1/(2\nuexp)}}$.

This proves the tracial estimate in Proposition~\ref{prop:event}.
The spatial estimate was obtained in Section~\ref{sec:spatiallimit}.
All bounds are independent of both approximation indices in
Proposition~\ref{prop:lin}.

\subsection{One simulator for an arbitrary commuting table}\label{sec:compactness}
Fix such an $n$ and $\tablaw\in\cqc$.
For the averaged table $\tablaw_j$ and its multiplier truncation
$\tablaw_{M,j}$ of Section~\ref{sec:reduction}, the alphabets are finite.
Entrywise convergence gives
\[
 \lim_{M\to\infty}d_{\mathrm{tab}}(\tablaw_{M,j},\tablaw_j)=0\quad
 \text{for each }j,\qquad
 \lim_{j\to\infty}d_{\mathrm{tab}}(\tablaw_j,\tablaw)=0.
\]

Apply \eqref{eq:tablelimit} with $\tablaw_*=\tablaw_{M,j}$ and the
uniform bound \eqref{eq:total}. Let $M\to\infty$ at fixed $j$, then
let $j\to\infty$. The law $S_{\tablaw}=\Sim(\tablaw)$ was fixed before we took the maximum over
messages. This argument requires no rate of operator convergence
uniform over strategies. Together with perfect correctness, the rate
$\ell/(2n)\ge1/2-\xi$ and the choice $c=1/(2\nuexp)$, this proves
Theorem~\ref{thm:main}.

\part{Limits of the spatial arguments}\label{part:limits}
Two questions about the spatial proofs remain. Could the full
logarithm replace clipped conditional information? Could rank
certificates alone bound the unrestricted guessing probability in
the six-address construction? We examine specific inequalities and
certificates that would support these arguments. The obstructions
below concern these proof methods and give no lower bound on the
error of a code.

\section{Two limits of the uniform argument}\label{sec:operator}

\subsection{A logarithmic operator comparison}
One might hope to dispense with the hashes in Lemma~\ref{lem:chain} by bounding
the squared distance between the full logarithmic vectors by a constant times
the drop in a single second moment. We show why such a comparison fails for
general operators. In this subsection we use natural logarithms and put
\[
 f_1(x)=\ln(1+x),\qquad
 f_2(x)=\int_0^\infty\frac{2rx}{x+\exp r}\,dr=-2\Li_2(-x)
 \qquad (x\ge0).
\]
For the last identity, differentiate under the integral and integrate by
parts to get $f_2'(x)=2\ln(1+x)/x$, with $f_2(0)=0$.

\begin{proposition}\label{prop:operator}
For isometries $T$ and positive semidefinite $D,D'$ with
$T^*D'T\le D$ the ratio
\[
 \mathcal R=
 \frac{\norm{Tf_1(D)v-f_1(D')Tv}^2}
 {\ip v{f_2(D)v}-\ip{Tv}{f_2(D')Tv}}
\]
is unbounded on examples with positive denominator. This holds
separately for $T=I$ and for exact compression $T^*D'T=D$.
In the order problem a pair in dimension $16$ has $\mathcal R>11.8652$.
\end{proposition}
\begin{proof}
Rotations collect contributions from widely separated eigenvalues
in one coordinate. For $J\ge1$, $b_*\ge4$, take
$a_j=128b_*^{j-1}$, $x_j=2^{a_j}$ and $t_j=a_j\ln2$ for $1\le j\le J$.
Set $x_0=0$, $z=1/(16J)$, $c=(1-z^2)/(1+z^2)$ and $s=2z/(1+z^2)$.
Use $D=\diag(x_1,\ldots,x_J)$, $D'=\diag(x_0,\ldots,x_J)$.
From $h_{J+1}=0$ rotate in decreasing index order,
\[
 y_j=cv_j-sh_{j+1},\qquad h_j=sv_j+ch_{j+1},\qquad y_0=h_1,\quad Tv=y .
\]
Each rotation preserves the sum of squares. Hence $T$ is an isometry and
$\sum_{i\ge j}(|v_i|^2-|y_i|^2)=|h_j|^2$ for $j\ge1$. For any increasing
$f$ with $f(0)=0$, summation by parts gives
\begin{equation}\label{rotation}
 \ip v{f(D)v}-\ip{Tv}{f(D')Tv}
 =\sum_{j=1}^J(f(x_j)-f(x_{j-1}))|h_j|^2 .
\end{equation}
Taking $f(x)=x$ proves the required operator inequality.

Now set $v_j=1/(s t_j)$. The geometric growth of the scales gives
$h_j\le4/(3t_j)$. The zeroth coordinate of $Tf_1(D)v$ is
$\sum_j c^{j-1} f_1(x_j)/t_j\ge J c^J\ge127J/128$ since $1-c\le1/(128J^2)$. The
same coordinate of $f_1(D')Tv$ vanishes. For $x\ge1$, differentiation and the
alternating inverse-square series at one give $f_2(x)+f_2(1/x)=\ln^2 x+\pi^2/3$.
Applying this identity in~\eqref{rotation} shows that the denominator is positive
and at most $(16/9)\sum_j(1+4/t_j^2)<2J$. Consequently $\mathcal R>0.49J$.

For the rectangular $15$-to-$16$ isometry at $J=15$, rescaling the vector
to $v_j=b_*^{1-j}$ gives the rational enclosures
\[
 \begin{array}{c|r|c}
 b_*&\log_2 x_{15}&\mathcal R\\ \hline
 4&34\,359\,738\,368&9.32989985<\mathcal R<9.33\\
 8&562\,949\,953\,421\,312&11.8652<\mathcal R<11.8653
 \end{array}
\]
These interval bounds reproduce the calculation. For
$\ln2$ use $2\sum_{i=0}^{95}3^{-(2i+1)}/(2i+1)$ with remainder between zero
and $3\cdot3^{-193}$. Use $16\arctan(1/5)-4\arctan(1/239)$ for $\pi$ and
bound the error of each $64$-term alternating sum by the magnitude of the
next term. For $a=a_j$ set $u=2^{-\min(a,384)}$ and take $w=2^{-a}$ if
$a\le384$, and zero otherwise. Bound $f_1(2^a)-a\ln2$ between $w-w^2/2$ and
$u$, and $f_2(2^a)-(a\ln2)^2-\pi^2/3$ between $-2u$ and $-2w+w^2/2$. Apply
the rotations to the basis vectors to obtain $T$. Square the coordinate
intervals for the numerator and use~\eqref{rotation} for the denominator.
The companion program carries out these operations in rational arithmetic.

To obtain the order example on a single space, adjoin one input coordinate
of eigenvalue $x_J$ and initialize $h_{J+1}$ with that coordinate. The
resulting map is unitary. Each input tail now includes the extra coordinate,
so the same calculation proves the order inequality. Set the extra entry of
$v$ to zero and conjugate $D'$ by the unitary. This gives $T=I$ in dimension
$J+1$ with the same ratio. If strict positivity is desired, add the same
small positive multiple of $I$ to both operators and use continuity.

For exact compression, start again with a fixed rectangular example. For $0<b<1$ put
\[
 Sv=(\sqrt{1-b}\,Tv,\sqrt b\,v),\qquad
 B=D'\oplus\bigl((D-(1-b)T^*D'T)/b\bigr).
\]
Then $S^*S=I$ and $S^*BS=D$. The added block lies between zero and
$\norm D_{\rm op}I/b$. Its contributions to the numerator and denominator
vanish because $b(1+\ln^2(1+\norm D_{\rm op}/b))\to0$. The ratio thus
converges to that of the rectangular example. At $J=15$ the construction
gives a $15$-to-$31$ compression.
\end{proof}
The example leaves open the comparison for relative operators arising from
cq states. In particular, it gives no converse for codes.

\subsection{What the pool schedule costs}
In the auxiliary protocol for the uniform construction, Bob sends
$1+\log(8p)$ honest pools of $256s$
bits each, where $s=4096p$. Even if we allow $n$ bits for these pools
alone, we must have $2^{20}p(1+\log(8p))\le n$. The additive collision
term $2n\,2^{-p}$ requires $p\ge t+\log(2n)$ to certify error $2^{-t}$.
Together these inequalities rule out $t=\Omega(n)$ under this accounting.

Shortening the initial seeds does not resolve the problem if we continue to
sum the individual worst-case errors. Fix any value of an $a$-bit seed. Some
value of the first output bit occurs on at least half the inputs. The uniform
distribution on this fiber has entropy deficit at most one, yet testing the
chosen seed and bit gives strong error at least $2^{-a-1}$. Thus each seed
whose error is counted separately must have $a\ge t-1$. A linear communication
budget then permits only bounded depth for linear $t$. Moreover, if $Q/n$ is
fixed and $s=o(n)$, the suffix cost $256Qk_0$ eventually exceeds $n$. These
restrictions concern the schedule and its analysis.

\paragraph{An elementary alternative to expansion.}
To quantify the role of the bounded list in~\eqref{expander}, replace it by a
logarithmic list of cyclic shifts. On $M\ge2$ positions let $T$ be the cyclic
shift and put $B_j=(T^j+T^{-j})/2$. Start with the identity on the orthogonal
complement of the constants and multiply successively by $I+B_j/2$, choosing
at each step the first $j$ that minimizes the new trace. The factors are
positive and commute. The trace cannot increase, since the average of $B_j$ on
this subspace vanishes. After $k=16\lceil\log M\rceil$ steps the denominators
divide $M4^k$ when we subtract the projection onto the constants.

On a nonconstant Fourier mode the factors have the form $1+x_i/2$. If the
mean of the $x_i\in[-1,1]$ were at least $1/2$, bounding the logarithm
below by the chord through the endpoints would give a product at least
$((3/2)^3/2)^{k/4}>M$, larger than the trace. Thus the mean cosine is
below $1/2$ on each such mode. By Parseval, the mean shift energy is at
least the total squared deviation.

Splitting each shift where it wraps around gives two increasing partial
matchings. Choose the identity with probability $1/2$. Otherwise choose a
shift and one of its two parts uniformly. The path argument in~\eqref{group}
bounds the variance of the packet means by $24D_{\rm id}$ plus $48$ times
the mean deviation for a partial matching, so we may take $c_0=2^{-12}$. For
$M=1$ use the identity. The number of plans per node increases to
$O(1+\log n)^{J_0}$. We obtain $n/b\le2^{O(u(1+\log L))}$ and still have
$\log H_*=o(b)$. At $A=L$ this gives error $2^{-n/2^{O((\log\log n)^2)}}$.
The fixed power in~\eqref{uniform} uses the bounded list.

\section{Rank tests for unrestricted guessing}\label{sec:obstruction}
How much of the dependence on the shared state can we remove by using ranks alone?
The factor in~\eqref{dom} can be sharp. The projection onto a maximally entangled
state of Schmidt rank $d$ has expectation at most $1/d$ in every separable state,
by Cauchy--Schwarz on product vectors and convexity. Domination therefore requires
a factor of at least $d$, which dephasing in the Schmidt basis attains.

Suppose Alice's measurements are classical postprocessings of a single parent
POVM. Its outcome prepares a state at Bob independent of $x$. Give Bob this
outcome and condition on it to recover the product-state argument
for~\eqref{sep}. Such a parent need not exist. Consider the projections onto
$(1,0)$ and $(3/5,4/5)$ together with their complements. Each joint effect would
have range in the intersection of two distinct lines and would therefore vanish.

A second difficulty is that deleting an intermediate measurement can decrease
the norm of a product. For $P,Q,R$ projecting onto $(1,0),(3/5,4/5),(0,1)$
respectively, we have $PR=0$ but $\norm{PQR}_{\rm op}=12/25$.

\subsection{Ordered products}
Fix an ordered pair of advice labels and allow general binary linear answer
maps in the guessing game. The honest and changed queries range over the
\emph{same} alphabet of size $N$. A vertex $i=(t,u)$ records the pair of
queries. For a word $I$ of vertices, let $R(I),R'(I)$ be the ranks of the
stacked honest and changed maps, allowing repetitions. We call the word
deficient if $R(I)>R'(I)$. The direction of this inequality matters.

Write $D_{x,x'}$ for Bob's density blocks after Alice's operation. For each
$x$ the sum over $x'$ is a density $D$ independent of $x$ by no-signalling.
Add ancillas in a fixed pure state so that the first instrument at each $t$
has orthogonal output projections for $u$. Extend the implementing isometry
to a unitary and pull both the output projections and the subsequent effects
back through it. The enlarged initial state is then common to all $t$.

Let $P_i(a|b)$ denote the effect of obtaining $u$ and then guessing $a$
when supplied with $b$. For fixed $b$ the sum over $a$ is bounded by the
corresponding first projection. In each $(x,x')$ block substitute the
honest answer and the supplied word to define $P_i$ on the direct sum. Form
$w$ by stacking the columns of $\sqrt{D_{x,x'}}$ with the square roots of
the uniform weights on $x$. The effects act separately on each column. If
the fixed strategy succeeds with probability $p_0$, then
\[
 \norm w=1,\quad 0\le P_i\le I,\quad \sum_u P_{t,u}\le I,\qquad
 A=N^{-1}\sum_i P_i,\quad p_0=\ip w{Aw}.
\]
For $I=(i_1,\dots,i_l)$ put $P_I=P_{i_1}\cdots P_{i_l}$. We have
\begin{equation}\label{prod}
 \norm{P_I w}^2\le\min(1,2^{R'(I)-R(I)}).
\end{equation}
Group the values of $x'$ by the tuple of supplied words, separately for each
$x$. Each bin sum is bounded by $D$, and there are at most $2^{R'(I)}$ bins.
After this domination we can sum over the original uniform $x$, under which
each honest tuple has probability at most $2^{-R(I)}$. It remains to sum
$Q_l(a_l)\cdots Q_2(a_2)Q_1(a_1)^2Q_2(a_2)\cdots Q_l(a_l)$ over guesses, where
$Q_j$ is the effect for the fixed vertex and supplied word at that position.
Summing from the inside out uses only $\sum_a Q_j(a)^2\le I$ and congruence.
The argument allows repetitions and preserves the order of the factors.

A deficient suffix suffices for a norm bound since we may drop the preceding
contractions. Taking adjoints shows that a deficient prefix bounds the absolute inner
product with $w$. Adjacent contradictory outcomes for the same honest query multiply to
zero. None of these arguments permits us to select an arbitrary internal subsequence.

\paragraph{Positive Gram pairing.}\label{par:gram}
Let vectors $v_a$ have pairwise inner products bounded in absolute value
by $\omega$ on a symmetric set $\mathcal F$ of ordered off-diagonal pairs.
For a real $T\succeq0$ with $T_{aa}\le K-1$ and $T_{ab}=-1$ elsewhere
off the diagonal, add its nonnegative pairing with the Gram matrix to
the squared norm of the sum. The entries outside $\mathcal F$ off the diagonal cancel and
$|T_{ab}|\le K-1$ by positivity. Thus
\[
 \norm{\sum_a v_a}^2\le K\sum_a\norm{v_a}^2+K|\mathcal F|\omega .
\]

\subsection{Two-query certificates and a conditional implication}
Form a graph by joining distinct vertices with the same honest query and all
pairs with $R(i,j)-R'(i,j)\ge B$ for a fixed $B>0$. Suppose a real symmetric
positive semidefinite matrix $H_0$ indexed by the vertices satisfies
$(H_0)_{ii}\le K-1$ and $(H_0)_{ij}=-1$ on distinct nonedges. We claim that
\begin{equation}\label{two}
 p_0^2\le(K/N)p_0+KN^2\,2^{-B/2}.
\end{equation}
Indeed, for $v_i=P_iw$, $\sum_i\norm{v_i}^2\le Np_0$ by $P_i^2\le P_i$
and $\norm{\sum_i v_i}^2\ge(Np_0)^2$ by testing on $w$. For the ordered
word $(i,j)$ an edge gives zero or overlap at most $2^{-B/2}$ by
\eqref{prod}. Apply the Gram pairing to $H_0$ with at most $N^4$
ordered edges and divide by $N^2$.

A large independent set can make this bound vacuous. If both families have equal
output lengths and full two-query rank on distinct queries, the vertices $(t,t)$
form an independent set. Testing the matrix on its indicator gives $K\ge N$. For a
fixed changed query and two honest maps of joint rank $2h$ with $h$-bit outputs, the
overlap bound is $2^{-h/2}$ even for arbitrary changed maps with $h$-bit outputs.

\paragraph{A plane with varying ranks.}
Take the $N=q^2$ points of an affine plane over a field of characteristic two. For
each advice label choose $l$ directions, $1\le l\le q$. For each direction choose a
linear form with that kernel and allocate a disjoint pair of $h$-bit field elements
$a_i,b_i$. The corresponding output is $a_i+b_i\iota(\mathrm{form}_i(t))$, where
$\iota$ is an injection into the output field. A repeated query has rank $lh$. For
distinct points the rank is $(2l-1)h$ if their difference lies in a chosen
direction and $2lh$ otherwise. Let $A,C$ be the adjacency matrices for these two
classes of distinct pairs. Their degrees are $d=l(q-1)$ and $e=N-1-d$,
respectively. Use primes for the other advice label. Then
\[
 M_0=I\otimes I+A\otimes A'/d+C\otimes C'/e
\]
has diagonal one and row sum $N$, and vanishes on every edge for $B>0$. To see
that it is positive semidefinite, diagonalize the adjacency matrices in the
additive character basis. The eigenvalue pairs are $(d,e),(q-l,-1-q+l),(-l,l-1)$
since a nontrivial character is trivial on exactly one direction. On product
characters the eigenvalue $1+aa'/d+cc'/e$ is positive for equal types and zero
for different types, using $e=(q-1)(q+1-l)$. Pairing with the certificate gives
$0\le\tr(H_0 M_0)\le N^2 K-N^3$. Hence again $K\ge N$.

\paragraph{A sufficient condition on the maps.}
Suppose a single uniform polynomial-time family works for every
sufficiently large dyadic $s$, with $p=s/4096$. Its binary linear maps
take $2^{18}s$ input bits, produce $2^{14}s$ output bits and use
$4p$-bit advice. At each such length suppose the family admits a
matrix as above for \emph{every ordered pair} of distinct advice strings, with
\[
 N=2^{256s},\qquad B=2^{12}s,\qquad K\le N2^{-32s}.
\]
We do not construct such a family. Under this hypothesis, \eqref{two}
implies $p_0\le2^{-31s}$. Indeed, for any larger $p_0$, dividing the two
terms on the right by $p_0^2$ gives a sum strictly less than one. Only the
maps would be needed to run the code.

To see the implication for the parameters, take $G=(A+C_0)^2$, $s=d/2^{48}$ and
$p=s/4096$ in the fixed-$A$ calculation. Set $k_0=\max(0,\lceil\log(8Q/s)\rceil)$.
Then $k_0\le10J_0+40u+80$, so the same suffix fits. All seven lengths $Q,R,m,d,s,p,b$
are linear in $n$ for fixed $A$. Take the next $256s$ bits of $Y$ as the query and the
first $2^{18}s$ bits of $X$ as the input, and use the map's answer in~\eqref{sixkey}.
The postulated guessing bound would give~\eqref{entropy} by the same duality argument.
Counting the two queries, the supplied word and the other messages gives a deficit
below $2^{16}s$ before the report. After filtering and transferring the seeds, the
calculation in Section~\ref{sec:error} would give a linear error exponent for
unrestricted states. Theorem~\ref{thm:bounded} is independent of this hypothesis.

\subsection{Four queries and a stronger test}
For the addresses in~\eqref{addr} we have $N=q^3$. A directed rank gap can first
appear on a word of length four. For example, in $\F_2[X]/(X^4+X+1)$ represent
field elements by integers with the low bit as the constant coefficient. Take
$c=2,c'=6$ in disjoint squaring orbits and consider the following queries.
\[
 \begin{array}{c|c}
 t&u\\ \hline
 (4,1,3)&(12,12,4)\\
 (8,2,3)&(10,11,4)\\
 (12,3,3)&(13,13,5)\\
 (3,4,3)&(11,10,5)
 \end{array}
\]
On the honest side only the third address repeats. On the changed side
positions three, four and five give the three distinct perfect matchings of
the four rows. In units of $H$ the honest rank loss on a pair is $8$, and the
changed loss is $8,4$ or $2$. The losses on triples are $16,14$ respectively.
On all four rows the losses are $24,28$, giving a directed rank gap of $4H$.

This example suggests using a Gram matrix indexed by ordered pairs of vertices
$a=(i,j)$, with vectors $v_a=P_iP_jw$. For distinct indices $a,b=(k,l)$,
declare the pair forbidden if $(j,i,k,l)$ has a deficient prefix or suffix,
possibly the entire word, or contains adjacent contradictory outcomes. The
condition is symmetric under reversal. By~\eqref{prod} and~\eqref{rank},
\begin{equation}\label{four}
 \begin{aligned}
 |\ip{v_a}{v_b}|&\le2^{-H/2}\quad\text{on forbidden pairs},\\
 \sum_a\norm{v_a}^2&\le N^2p_0,\qquad
 \norm{\sum_a v_a}^2=N^4\ip w{A^4w}\ge N^4p_0^4 .
 \end{aligned}
\end{equation}
The norm estimates follow by using $\sum_iP_i^2\le NI$ twice and applying
Jensen's inequality to the spectral measure of $A$. Consider a real
symmetric certificate satisfying
\begin{equation}\label{cert}
 T\succeq0,\quad T_{aa}\le K-1,\quad
 T_{ab}=-1\ \text{on distinct nonforbidden pairs},\quad
 K\le N^2 2^{-128s}.
\end{equation}
Apply the same Gram pairing to the ordered products in \eqref{four},
with $\omega=2^{-H/2}$ and at most $N^8$ ordered forbidden pairs. This gives
\begin{equation}\label{fourbound}
 p_0^4\le(K/N^2)p_0+KN^4 2^{-H/2}
 \le2^{-128s}p_0+q^{-14}.
\end{equation}
Here we used $N^6=q^{18}$ and $H=64\Maddr$. If $p_0\ge2^{-31s}$, dividing by
$p_0^4$ gives a contradiction. We now show that no such certificate exists.

\subsection{A positive witness for the six addresses}
\paragraph{A common kernel on single vertices.}\label{par:kernel}
On a fixed set of positions let $a_S(t)$ denote the honest $S$-tuple and
$E(u,w)$ the positions of changed agreement. Choose positive weights
$D_S$. If an honest $T$-tuple extends to at most $n_{T,S}$ feasible
$S$-tuples, require $\sum_{T\subsetneq S}D_T n_{T,S}<D_S$. Then
\[
 C_S(a,b)=\sum_{T\subseteq S}(-1)^{|S|-|T|}D_T\ind[a_T=b_T]
\]
is positive definite on feasible honest $S$-tuples. Its leading term
$D_S I$ dominates the absolute row sums of the rest, also for empty $S$.
With $E=E(u,w)$, inclusion--exclusion gives
\begin{equation}\label{kernel}
 M_{(t,u),(v,w)}=\sum_{S\subseteq E} C_S(a_S(t),a_S(v))
       =D_E\ind[a_E(t)=a_E(v)].
\end{equation}
Each summand grouped by changed $S$-tuple is a block sum of pullbacks
of $C_S$. Thus $M$ is positive semidefinite and entrywise nonnegative.
At fixed $t$ add the graph Laplacian on the changed queries with edge
weights $D_{E(u,w)}$ for $u\ne w$. Its form is a sum of weighted
squared differences. It cancels exactly the contradictions and adds
the weighted degrees to the diagonal. Write $W$ for the result.
For $t\ne v$ and no changed agreement the entry remains $D_\varnothing$.

\begin{proposition}\label{prop:sixob}
Assume only the first three conditions of \eqref{cert} on the real
symmetric matrix $T$. Impose no upper bound on $K$.
Then $K\ge c_*'N^2$ for an absolute $c_*'>0$ and
all sufficiently large fields. This holds for every pair of the
specified labels even if any deficient subword or any contradictory
pair anywhere makes an entry forbidden.
\end{proposition}
\begin{proof}
Work with the enlarged forbidden set, which relaxes the certificate.
We construct a witness on single vertices and take a tensor product.
For regular queries define
\[
 B_*=\{1,2,4,5\},\qquad
 d(S)=\min(3,\min(2,|S\cap B_*|)+|S\setminus B_*|).
\]
If $T\subseteq S$, each prescribed $T$-tuple extends to at most
\begin{equation}\label{extension}
 q^{d(S)-d(T)}\quad\text{feasible $S$-tuples}.
\end{equation}
Indeed, the four forms indexed by $B_*$ are pairwise nonproportional in $i,j$.
Within a given set of positions, call a maximal subset of size at most three with
at most two positions from $B_*$ a basis. Three such entries determine the query.
Two from $B_*$ recover $i,j$, and the remaining entry gives $\kappa$ either
directly or by using $j\ne0$. With one entry from $B_*$ and both positions $3,6$,
we know $\kappa$, and regularity makes the two remaining directions distinct.

A basis chosen this way for $T$ extends to one for $S$ by adding positions
subject to the two size constraints. Once the added entries are specified,
the other entries are determined. In particular, every $S$-tuple has at
most $q^{3-d(S)}$ preimages on either side.

Use \eqref{kernel} on regular vertices with $D_S=16^{|S|}q^{d(S)}$.
By \eqref{extension} the proper-subset row sum divided by $D_S$ is at
most $(1+1/16)^{|S|}-1<1$. Here $D_\varnothing=1$, and counting changed
fibers bounds the diagonal of $W$ by
\begin{equation}\label{diag}
 16^6N+\sum_S D_S q^{3-d(S)}\le2\cdot17^6N.
\end{equation}

We next arrange that changed addresses cannot coincide across tensor factors.
Color each changed (position, value) pair independently and uniformly with one of
two colors. Let $U_i$ consist of the regular changed queries all of whose entries
have color $i$. The expected value of $|U_1||U_2|$ is $2^{-12}$ times the number
of ordered pairs of regular changed queries with no coincident address.
By~\eqref{extension} there are at least $q(q-1)(q-3)(q(q-1)(q-3)-6q^2)$ such
pairs. Thus some coloring gives each class size at least a positive constant
times $N$. Split the regular honest queries into disjoint parts $V_1,V_2$ of
comparable sizes. For the principal submatrices $W_i$ on $V_i\times U_i$ we have
\[
 \sum_{a,b}(W_i)_{ab}\ge
 |V_i|(|V_i|-1)|U_i|(|U_i|-6q^2),\qquad
 \tr W_i\le2\cdot17^6 N |V_i||U_i|.
\]
For each factor the ratio of the sum of the entries to the trace is therefore
at least a constant times $N$. Extend $J_*=W_1\otimes W_2$ by zero to all
ordered pairs. The ratios multiply, giving a lower bound of $c_*'N^2$.

Consider any nonzero entry. The disjoint honest parts exclude contradictions across
slots, and the Laplacians exclude them within slots. Any changed coincidence must
occur within one color class, where it implies an honest coincidence
by~\eqref{kernel}. Thus on every subword the honest distinct count at each position
is at most the changed count. No subword is deficient. Pairing with the certificate
now gives $0\le\tr(TJ_*)\le K\tr J_*-\sum_{a,b}(J_*)_{ab}$, as claimed.
\end{proof}
For words of any fixed length $h$ use $h$ colors and $h$ disjoint honest parts. Only
$O_h(N^h/q)$ regular tuples have a changed coincidence. Each remaining tuple receives
its prescribed colors with probability $h^{-6h}$, giving a lower bound of $c_hN^h$.
The support argument still applies since truncation at four in~\eqref{rank} is
monotone. This witness need not be the moment matrix of any family of quantum effects.

\subsection{A directed obstruction for a growing number of addresses}
We now allow the number of address positions to grow. In this subsection $d$
denotes that number and $L$ denotes a counting factor. All logarithms are binary.
\begin{proposition}[Directed certificate obstruction]\label{prop:general}
Let every advice label index $d\ge1$ address functions on $N$ queries
with arbitrary finite alphabets. Fix $h\ge1$. For each length up to
$2h$ suppose rank is a common coordinatewise nondecreasing function
of the $d$ distinct-value counts. For an ordered pair of advice labels
index $T\succeq0$ by ordered words of $h$ vertices. Require
$T_{aa}\le K-1$ and $T_{ab}=-1$ for distinct $a,b$ unless in the
concatenation of the reverse of $a$ with $b$ some subword $I$ has
$R(I)>R'(I)$ or some honest query has contradictory changed outcomes.
Put
\[
 m_0=1+\lfloor\log N\rfloor,\quad P=m_0^{2^d},\quad B=4h^2d,\quad
 D=8d,\quad L=PB^d(2h)^d .
\]
If there are more than $2^dP$ labels and $N/L$ is sufficiently large
in terms of $h$, there are two different labels such that for the
\emph{same selected pair in both orientations} every such matrix satisfies
\begin{equation}\label{general}
 K\ge\left(\frac{c_h N}{(1+D)^d L^2}\right)^h,\qquad
 c_h=\frac1{12h}.
\end{equation}
In particular, when $\log N=\Theta(n)$ and the number of labels is
$2^{\Omega(n)}$, this excludes an exponential saving from $N^h$
for $d\le(1-\epsilon)\log n$ for any fixed $\epsilon>0$.
\end{proposition}
\begin{proof}
For each label, group queries by the sizes of their $S$-fibers on the
\emph{full} domain, rounded down to powers of two $b_S$ for all $S$.
There are at most $P$ records. Keep a largest class of size at least $N/P$.
If any remaining position takes one value on more than a $1/B$ fraction,
restrict to it and freeze that position. After at most $d$ steps the size
is at least $N/(PB^d)$. Two labels share both the record and the frozen
positions by pigeonholing. Frozen values need only be constant within each
class. Either label may now be honest.

On unfrozen positions a retained honest $T_0$-tuple, $T_0\subseteq S$, has
at most $2b_{T_0}/b_S$ feasible extensions. Their disjoint full fibers have
size at least $b_S$ and lie in one full fiber of size below $2b_{T_0}$.
Each changed $S$-tuple likewise has fewer than $2b_S$ preimages by
the common record.

Use \eqref{kernel} on the unfrozen positions with $D_S=D^{|S|}N/b_S$.
The proper-subset row sum divided by $D_S$ is at most
$2((1+1/D)^d-1)<1$. Changed fibers bound the Laplacian degrees by
$2N(1+D)^d$, hence the diagonal of $W$ by $3N(1+D)^d$ since
$b_S\ge1$. Also $D_\varnothing\ge1$.

Let $a,b$ denote the sizes of the final honest and changed classes.
Partition the honest class into $h$ parts of sizes $v_j$ differing by at
most one. Color each unfrozen changed (position, value) pair independently
and uniformly with one of $2h$ colors. Let $u_i$ count the changed queries
whose unfrozen entries all have color $i$. If every position is frozen,
set $u_i=b$ and use the entire changed class in each slot.

Sample $2h$ changed queries independently and uniformly from the retained
class. The probability of a repeat at an unfrozen position is at most
$d(2h)(2h-1)/(2B)<1/2$ by the stopping rule. In the absence of repeats the
prescribed colors occur with probability at least $(2h)^{-2hd}$. Hence some
coloring satisfies $\prod_i u_i\ge\tfrac12(2h)^{-2hd}b^{2h}$. In slot $j$ use
the union of color classes $2j-1,2j$ if any position is unfrozen. The trace of
this restriction is at most $3N(1+D)^d v_j b$. Counting distinct honest queries
and opposite colors gives an entry sum of at least $v_j(v_j-1)u_{2j-1}u_{2j}$.
If all positions are frozen, counting every changed pair gives the same bounds.

Take the tensor product over slots. Since $v_j-1\ge a/(2h)$ under the size
hypothesis, the ratio of the entry sum to the trace is at least
\[
 \tfrac12\left(\frac{ab}{6hN(1+D)^d(2h)^{2d}}\right)^h.
\]
On the support of this product, a changed coincidence either occurs at a frozen
position or lies within a single slot. In both cases the honest entries coincide as
well. The honest parts are disjoint, and the Laplacians have canceled contradictions
within each slot. Thus every subword satisfies $R(I)\le R'(I)$ by monotonicity.
Pairing with the certificate and using $a,b\ge N/(PB^d)$ proves~\eqref{general}.
Interchanging the two selected labels preserves the argument. Finally,
$\log P=2^d\log m_0=o(n)$ and $d\log(d+1)=o(n)$ in the stated range.
\end{proof}

For fixed $d$ the loss in~\eqref{general} is only polynomial in $n$ in this regime.
The proposition concerns certificates with the stated zero pattern and a common rank
function of the distinct counts. It leaves open the use of ranks that detect relations
among distinct addresses or of further identities between measurement products. In
particular, the witness gives no strategy with high guessing probability.

\section{Scope of the finite verification}\label{sec:checks}

The companion program \texttt{verify.py} compares numerical formulas with
the source, checks parameter margins and runs forty groups of finite tests
using integers, fractions and rational enclosures. The security theorems,
limits and general combinatorial and operator bounds are analytic.

\paragraph{Encryption and conditioning.}
With two prescribed parity rows the program enumerates $1\,048\,576$
encryptions and independently decodes all $16\,777\,216$ pairs, including
rejections. The posterior maximum $112/256=7/16$ concerns other base
ciphertexts. It bounds acceptance for a distinct full ciphertext because
the two extra tags fix the masks at each shift, leaving the base posterior
unchanged. Changing only those tags forces rejection.

Exact elimination checks eight centered Gram blocks. Other tests cover a
$3/25$ overlap after coarsening, a weighted integral, binary collisions,
incompatible projections, the signed split and retention of a private
label on the unchanged branch.

\paragraph{Spatial schedules, operators and ranks.}
For the eight-leaf spatial tree the program checks $896$ designated leaf,
$1\,856$ left-child and $832$ right-child traces. Each rejects a transmission
moved ahead of a required step. This tests local availability and order.
Seed privacy and the serial tracial schedule are proved analytically.

The program checks both rational intervals and the dimension-$16$ unitary
completion in Proposition~\ref{prop:operator}. The compression limit is analytic.
Small fields test fibers, ranks, the four-query gap, injections and Frobenius
orbits. Other tests cover \eqref{prod}, \eqref{kernel}, \eqref{extension},
\eqref{diag} and the counts in \eqref{general}. Length tests use trial
expansion constants. Two-query arithmetic presupposes the certificates.

\paragraph{Tracial calculations.}
Cyclic clocks of orders $4,8,16,32$ test the two translation coordinates and
their joint probability law. Finite matrix examples check the reversal of
right products, cyclic compression, rectangular alignment with squared cost
$1/7$, a return step on the actual array, spectral smoothing for noncommuting
operators, normalization with a kernel, both estimates in \eqref{eq:recover}
and interference across spectral bands, including negative indices and widely
separated bands. These examples do not establish finite-dimensional
approximation for general commuting strategies.

The corner test uses a two-bit input, a two-bit seed and a one-bit hash.
For scalar tag marginals $I/2$, the success probability is $107/200$ and
the weighted quadratic form is $1/4$. For the nonscalar example in
Section~\ref{sec:hash}, let $D_{ztv}$ denote the bin for seed $z$, tag
$t$ and value $v$, centered by $G_t/2$. In terms of the ordinary matrix
trace, the form is
\[
 \mathcal Q=\tfrac18\sum_{z,t,v}
 \operatorname{Tr}_{\rm mat}\bigl(
 D_{ztv}G_t^{-1/2}D_{ztv}G_t^{-1/2}\bigr).
\]
The factor $1/8$ accounts for the uniform seed and the normalized matrix
trace. With $s_0=\sqrt{4627/20000}$, the two inverse square roots enter the
quadratic form through coefficients in $\mathbb Q(s_0)$. The success
probability is $6377/10000$. Comparing rational coefficients gives
$\mathcal Q\le1/2$ and $(6377/10000-1/2)^2\le2\mathcal Q$. The program
constructs neither the full asymptotic encoder nor the Bourgain--Yehudayoff
expander family.

\section*{Author contributions and use of AI}
\addcontentsline{toc}{section}{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the framework and proof strategy, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}